%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{5209cdba181b0019202aa9ec67eed8fc86cdea88232cdd61ea99210a834a8b52}
\newcommand{\revB}{cf9b18ab7e6c7993fd9a92135e4628d349d6873f1a84e9cbe7c8770d2801c910}
\newcommand{\revC}{3c43c66f29dff35b37a223de2e2b41aef9fc343641935880e9acccecde7e0be6}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Rext}{[0,\infty]}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\ind}[1]{[\,#1\,]}

\DeclareMathOperator{\ofReal}{ofReal}
\DeclareMathOperator{\GF}{GF}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\dimH}{dim_H}

\DeclareMathOperator{\Ends}{ends}
\DeclareMathOperator{\cp}{cap}
\DeclareMathOperator{\src}{src}
\DeclareMathOperator{\snk}{snk}
\DeclareMathOperator{\degr}{deg}
\DeclareMathOperator{\dist}{dist}
\newcommand{\aug}[1]{#1^{+}}
\newcommand{\ug}[1]{G_{#1}}
\DeclareMathOperator{\term}{term}
\DeclareMathOperator{\cut}{cut}
\DeclareMathOperator{\sep}{sep}
\DeclareMathOperator{\out}{out}
\newcommand{\flowrate}[1]{R(#1)}
\newcommand{\certrate}[2]{C_{#1}(#2)}
\newcommand{\codecap}[2]{A_{#1}(#2)}
\newcommand{\kap}[1]{\kappa_{#1}}
\DeclareMathOperator{\Slot}{Slot}
\DeclareMathOperator{\View}{View}
\DeclareMathOperator{\view}{view}
\DeclareMathOperator{\Chk}{Check}
\DeclareMathOperator{\snd}{snd}
\DeclareMathOperator{\rcv}{rcv}
\DeclareMathOperator{\Know}{Know}

\DeclareMathOperator{\cnt}{count}
\DeclareMathOperator{\rad}{rad}
\newcommand{\Ex}[2]{\mathbb E_{#1}\bigl[#2\bigr]}

\DeclareMathOperator{\dvg}{div}
\DeclareMathOperator{\owner}{owner}
\DeclareMathOperator{\edge}{edge}
\newcommand{\Nstar}{N_{\star}}

\newcommand{\Tr}[2]{T_{#1}(#2)}
\DeclareMathOperator{\coef}{coeff}
\newcommand{\Cf}[1]{C_{#1}}
\newcommand{\Gam}{\Gamma}
\newcommand{\Kr}{\Delta}
\newcommand{\lev}{\lambda}
\newcommand{\Up}{U}
\newcommand{\Lo}{L}
\newcommand{\RowG}{\mathcal R}
\newcommand{\ColG}{\mathcal L}
\newcommand{\tann}{\mathcal T}
\DeclareMathOperator{\RS}{RS}
\newcommand{\trunc}[1]{\operatorname{trunc}_{#1}}

\DeclareMathOperator{\cay}{Cay}
\DeclareMathOperator{\trn}{Tr}
\newcommand{\Fr}[1]{F_{#1}}
\newcommand{\Pairs}{\mathcal P}
\DeclareMathOperator{\types}{types}
\newcommand{\comm}[2]{c(#1,#2)}

\newcommand{\Ten}[2]{\mathrm{Ten}_{#1}(#2)}
\newcommand{\resle}{\trianglelefteq}
\newcommand{\unitT}[1]{\langle #1\rangle}
\newcommand{\pairU}[3]{E_{#1}(#2,#3)}
\DeclareMathOperator{\sdist}{sd}
\newcommand{\Scone}[1]{\mathcal S(#1)}
\newcommand{\Wcone}[1]{\mathcal S_{\mathrm w}(#1)}

\DeclareMathOperator{\wdist}{\delta}
\newcommand{\mgd}{\rho}
\newcommand{\Lw}[1]{L_{#1}}
\newcommand{\Cdist}[1]{C_{#1}}
\newcommand{\Ball}{B}

\title{Local linear certificates, characteristic separation and the Strassen distortion of CAT(0) spaces}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Local linear certificates and Strassen distortion}

\hypersetup{
  pdftitle={Local linear certificates, characteristic separation and the Strassen distortion of CAT(0) spaces},
  pdfauthor={Yifeng Li},
  pdfsubject={There are c\_0 > 0 and, for every sufficiently large M, a compact CAT(0) space X of Hausdorff dimension two with distinct points x\_0, ..., x\_(M-1) such that L >= c\_0 log M whenever a member d of the closed cone generated by Strassen metrics over arbitrary fields satisfies d\_X <= d <= L d\_X on distinct pairs; X is a finite union of isometric copies of compact convex planar sets with nonempty interior. The proof converts a linear local certificate for multiple unicast into a tensor restriction over every field. For every prime p, connected networks of bounded degree and arbitrarily many vertices carry scalar certificates over a finite field of characteristic p while their routing rate and their certificate rates in characteristic zero are O\_p(1/log|V|); the separation also holds for translation demands on a residual chain of finite p-groups. For t terminals every certificate rate is at most 20(1+floor(log\_2 t)) times the routing rate, an order attained within a prescribed number of vertices.},
  pdfkeywords={network coding, locally verifiable certificates, multicommodity flow, asymptotic spectrum of tensors, Strassen metrics, CAT(0) spaces, metric embeddings, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
There are a constant $c_0>0$ and, for every sufficiently large integer $M$, a compact CAT(0) space $X$
of Hausdorff dimension two with distinct points $x_0,\dots,x_{M-1}$ such that $L\ge c_0\log M$ whenever
a member $d$ of the closed cone generated by Strassen metrics over arbitrary fields satisfies
$d_X(x_i,x_j)\le d(i,j)\le L\,d_X(x_i,x_j)$ for all $i\ne j$; the space is a finite union of isometric
copies of compact convex planar sets with nonempty interior. The proof converts a linear local certificate for multiple
unicast into a tensor restriction over every field. We construct such certificates by polynomial
interpolation on cosets of two unipotent subgroups over truncated polynomial rings. For every prime
$p$, connected networks of bounded degree and arbitrarily many vertices carry scalar certificates over a finite field of
characteristic $p$, while their fractional routing rate and their certificate rates over every field
of characteristic zero are $O_p(1/\log\card V)$. The separation also holds for translation demands on
a residual chain of finite $p$-groups. For $t$ terminals, a cut argument bounds every certificate rate
by $20(1+\fl{\log_2t})$ times the routing rate, and this logarithmic order is attained within a
prescribed number of vertices. Every numbered statement of this paper is formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Local checks and rates}\label{sec:defs}

\input{sections/defs}

\section{From unique completions to Strassen metrics}\label{sec:tensor}

\input{sections/tensor}

\section{A two-dimensional CAT(0) ball}\label{sec:cone}

\input{sections/cone}

\section{Distortion of a network ball}\label{sec:dist}

\input{sections/dist}

\section{A coset graph of large augmented girth}\label{sec:tanner}

\input{sections/tanner}

\section{Interpolation on two families of cosets}\label{sec:interp}

\input{sections/interp}

\section{Matrix circulations and weighted girth}\label{sec:girth}

\input{sections/girth}

\section{Routing, cuts and the terminal factor}\label{sec:compare}

\input{sections/compare}

\section{Characteristic separation and terminal budgets}\label{sec:rates}

\input{sections/rates}

\section{Translation demands on a residual chain}\label{sec:cayley}

\input{sections/cayley}

\section{The 166 sessions of the incidence network}\label{sec:example}

\input{sections/example}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item What is the least real number $c$ such that $\certrate KN\le c\,(1+\fl{\log_2t(N)})\,\flowrate N$
for every network $N$ with $t(N)$ terminals and every field $K$?
\item Let $p$ be a prime. Are there networks $N_j$, $j\in\N$, with the properties of
\cref{thm:separation} for this $p$ such that, for every $j$, the network $N_j$ achieves $(F,1,1)$ in
the sense of \cref{def:certificate} for some field $F$ of characteristic $p$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:distortion}, \cref{thm:separation} and \cref{thm:weighted-girth} they
are declarations of batch \texttt{B0082} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}} and of the Lake project \texttt{papers/P0036/lean} of \cite{li2026math}.
For \cref{thm:cayley}, \cref{thm:comparison}, \cref{prop:distortion-explicit} and
\cref{prop:separation-explicit} they are declarations of batch \texttt{B0128} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}} and of the Lake project
\texttt{papers/P0036/lean-cayley} of \cite{li2026math}, together with, in the row of
\cref{prop:distortion-explicit}, declarations of batch \texttt{B0082}. For \cref{thm:incidence} they are
declarations of batch \texttt{B0143} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\revC}{8}}
and of the Lake project \texttt{papers/P0036/lean-incidence} of \cite{li2026math}, together with
declarations of batch \texttt{B0082} and of the copies of batch \texttt{B0073} described below. For every other
numbered statement the prefix of each path in its row names the batch or the Lake project, as
follows.

A path such as \texttt{B0082/Statements/Main.lean} denotes the file
\path{batches/B0082/B0082/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0082}, and the names in it are relative to the namespace \texttt{B0082}. A path such as
\texttt{B0128/Statements/Main.lean} denotes the file \path{batches/B0128/B0128/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the
tag \texttt{B0128}, and the names in it are relative to the namespace \texttt{B0128}. A path such as
\texttt{B0143/Statements/Main.lean} denotes the file \path{batches/B0143/B0143/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}, the commit of the
tag \texttt{B0143}, and the names in it are relative to the namespace \texttt{B0143}. A path such as
\texttt{B0073/Statements/Main.lean} denotes the file \path{batches/B0082/B0073/Statements/Main.lean}
of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}}, an unchanged copy of the file of the
same name of batch \texttt{B0073} that batch \texttt{B0082} imports, and the names in it are relative
to the namespace \texttt{B0073}; a path such as \texttt{B0073/BravermanHe/Facts.lean}, in the
directory \texttt{BravermanHe}, which only batch \texttt{B0143} ships, denotes the file
\path{batches/B0143/B0073/BravermanHe/Facts.lean} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\revC}{8}}, likewise an unchanged copy. Batch \texttt{B0128} contains, in its directories
\path{batches/B0128/B0073} and \path{batches/B0128/B0082}, unchanged copies of the files of batches
\texttt{B0073} and \texttt{B0082} that it imports, and batch \texttt{B0143} contains, in
\path{batches/B0143/B0073} and \path{batches/B0143/B0082}, unchanged copies of the files of these two
batches that it and its copies import; these copies are not listed separately. Batch \texttt{B0143}
contains no file of batch \texttt{B0128}. In each batch, the type \texttt{Network} is an abbreviation
of \texttt{B0073.Network}.

A path such as \texttt{P0036/Theorems.lean} denotes the file
\path{papers/P0036/lean/P0036/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0036}; this Lake project requires Mathlib and batch \texttt{B0082}. A path
such as \texttt{P0036Cayley/Theorems.lean} denotes the file
\path{papers/P0036/lean-cayley/P0036Cayley/Theorems.lean} of \cite{li2026math}, and the names in it
are relative to the namespace \texttt{P0036Cayley}; this Lake project requires Mathlib and batch
\texttt{B0128}. A path such as \texttt{P0036Incidence/Theorems.lean} denotes the file
\path{papers/P0036/lean-incidence/P0036Incidence/Theorems.lean} of \cite{li2026math}, and the names
in it are relative to the namespace \texttt{P0036Incidence}; this Lake project requires Mathlib and
batch \texttt{B0143}. Each of \cref{thm:distortion}, \cref{thm:separation},
\cref{thm:cayley}, \cref{thm:comparison}, \cref{prop:distortion-explicit},
\cref{prop:separation-explicit}, \cref{thm:weighted-girth} and \cref{thm:incidence} is the type of
the theorem \texttt{R0186}, \texttt{R0185}, \texttt{R0310}, \texttt{R0309}, \texttt{R0312},
\texttt{R0311}, \texttt{R0184} and \texttt{R0351} of its batch, respectively, a proposition of the
namespace \texttt{Statements} at a fixed universe level \texttt{u}, and is restated in the file
\texttt{Theorems.lean} of the corresponding Lake project.

\input{leanmap}

\end{document}

%% file: sections/intro.tex
\subsection{A distortion test for Strassen metrics}

The asymptotic spectrum of tensors consists of the spectral points, the real functions that are
monotone under restriction, additive on direct sums, multiplicative on tensor products and equal to $n$
on the unit tensor $\unitT n$. Let $P$ be a finite set of legs. For distinct legs $x,y$ let $\pairU2xy$
be the binary identity tensor between them, the $2\times2$ identity matrix placed between the legs $x$
and $y$. A spectral point $\varphi$ over a field $F$ and a scale $c>0$ give the \emph{Strassen metric}
$d$ with zero diagonal and $d(x,y)=c\log_2\varphi(\pairU2xy)$ for $x\ne y$; distinct legs may be at
distance zero, and $d\ge0$ since $\varphi(\pairU2xy)\ge1$. The Strassen cone $\Scone P$ is the closure
of the finite nonnegative combinations of Strassen metrics over all fields
(\cref{def:tensor,def:strassen}).
Points $x_0,\dots,x_{M-1}$ of a metric space $(X,d_X)$ are close to this cone if some
$d\in\Scone{\nset M}$ satisfies $d_X(x_i,x_j)\le d(i,j)\le L\,d_X(x_i,x_j)$ for all $i\ne j$ with $L$
small. OpenAI state that on every finite subset of positive diameter of a real Hilbert space one
spectral point over any given field realises prices proportional to the distances
\cite[Theorem~1.1, p.~2]{OpenAI2026euclidean}. Korten states that some finite subset of a compact
finite-dimensional CAT(0) space is a Strassen metric over no field \cite[Theorem~1, p.~1]{Korten2026};
the bound below concerns approximation by every member of the closed cone, with a distortion that
grows with the number of points. Grenfell's Theorem~1 gives the limit $1/\sqrt2$ of a normalised
CAT(0) edge mean along regular graph sequences of girth tending to infinity with normalised spectral
radius tending to zero \cite[Theorem~1, p.~1]{Grenfell2026}; under the hypotheses of his Section~19,
his Proposition~27 bounds the base-two logarithm of the asymptotic rank of the binary graph tensor per
edge by $1/\sqrt2-\varepsilon$ for regular graphs with normalised spectral radius at most
$1/3+10^{-8}$ \cite[Proposition~27, p.~38]{Grenfell2026}.

We show that the cone can be logarithmically far from a two-dimensional CAT(0) space. For $d$ in the
cone, the price of a pair of legs is its value under $d$. Let $N$ be a network in which no edge and no
session is a loop and which has a linear local certificate with parameters $(k,n)$ over a finite field
(\cref{def:certificate}). For every injection $\iota$ of its vertices into $P$ and every $d\in\Scone P$,
\[
\textstyle k\sum_{i\in S}d(\iota\src i,\iota\snk i)\le n\sum_{e\in E}\cp(e)\,d(\iota e_1,\iota e_2)
\]
by the price inequality (\cref{thm:cone-inequality}(b)): with the weights $k$ and $n\cp(e)$, the sum of
the prices of the session pairs is at most the sum of the physical-edge prices. Let now $k=n=1$ and
$\cp(e)=1$ for every edge, let $\ug N$ be connected and $S\ne\emptyset$, and let every cycle of $\ug N$
have length at least $m$ and the ends of every session be at distance at least $r$ in $\ug N$, where
$0<\ell<\pi$, $\ell m\ge2\pi$ and $\ell r\ge\pi$. Place the vertices at radius one in the closed unit
ball $X$ of the Euclidean cone over the metric graph of $\ug N$ with edge length $\ell$. If
$d_X\le d\le L\,d_X$ on distinct points, an edge costs at most $L\ell$, while the ends of a session lie
at angle $\pi$, hence at distance $2$, and cost at least $2$; so $2\card S\le L\ell\card E$
(\cref{lem:network-distortion}). If every cycle of the augmented graph $\aug N$ has length at least
$m\ge3$, both conditions hold with $\ell=2\pi/m$ and $r=m-1$. For every $m\ge3$ the construction gives such
networks with a certificate with parameters $(1,1)$ over a finite field $F$ and with
$\card V\le4\card F^{4m}$ (\cref{prop:family}).

\begin{theorem}\label{thm:distortion}
There are a real number $c_0>0$ and $M_0\in\N$ such that for every $M\in\N$ with $M\ge M_0$ there are a
compact metric space $X$ and an injective map $x\colon\nset M\to X$ such that $X$ is CAT(0)
(\cref{sec:cone}), $\dimH X=2$, $X$ is a finite union of isometric copies of compact convex planar sets
with nonempty interior, and $c_0\log M\le L$ for every $d\in\Scone{\nset M}$ and every $L\in\R$ with
$d_X(x_i,x_j)\le d(i,j)\le L\,d_X(x_i,x_j)$ for all $i\ne j$ in $\nset M$.
\end{theorem}

The space $X$ depends on $M$, and $M$ prescribes the number of marked points, not the size of $X$ or of
the network behind it. For a prime $p$ let $c=\cl{\log_p5}$ be the least $c$ with
$p^c\ge5$, $h=p^c$,
\[
q=h^2=p^{2c}\qquad\text{and}\qquad s=(q-1)^2-1 .
\]
For every prime $p$ and every $M\ge4q^{12}$, \cref{prop:distortion-explicit} gives such a space for
$m=\fl{\log_{q^4}\fl{M/4}}$, namely a unit cone ball of $(\ug N,2\pi/m)$ (\cref{sec:cone}) for a network
$N$ with a certificate with parameters $(1,1)$ over a field of $q$ elements,
together with $L\ge\log M/(6\pi(q^2+1)\log q)$; this conclusion also holds with $\Scone{\nset M}$
replaced by the larger closed cone $\Wcone{\nset M}$ generated by the Strassen metrics of weak spectral
points, which are only required to be monotone, multiplicative and equal to one at $\unitT1$.
Since $x$ is injective, for $M\ge2$ the two-sided bound forces $L\ge1$, so the conclusion of
\cref{thm:distortion} says something only when $c_0\log M>1$.

\subsection{Certificates against routing}

In an undirected network with unicast sessions, each session $i$ carries messages from $\src i$ to
$\snk i$ over edges of shared capacity. Li and Li proposed that coding gives no advantage over fractional
routing in this setting \cite[Proposition~3.1, p.~6]{LiLi2004}, and Harvey, Kleinberg and Lehman
conjectured that the largest common coding rate equals the fractional multicommodity flow rate
\cite[Conjecture~1, p.~12]{HarveyKleinbergLehman2004}. Braverman and He state a strict coding
advantage and, through amplification, a gap $\Omega((\log n)^\varepsilon)$ for some $\varepsilon>0$
\cite[Theorem~1.1 and Corollary~1.2, p.~2]{BravermanHe2026}. In the same paper they pose a
nondeterministic variant: every vertex sees the symbols on its edges, its own inputs and the outputs it
claims, every input must extend to an assignment accepted everywhere, and every assignment accepted
everywhere must have correct outputs \cite[Section~1, p.~3]{BravermanHe2026}. Their Section~3 gives, on
the incidence graph of $\mathrm{PG}(2,9)$, such a certificate over $\GF(3^2)$ with $166$ sessions and
one symbol per edge, against a flow rate of at most $372/415$ \cite[Section~3,
pp.~5--9]{BravermanHe2026}.

We study the linear form of this model: a \emph{linear local certificate} with parameters $(k,n)$ over a
field $F$ gives every vertex a subspace of the vectors it sees, $k$ symbols per session and
$n\cp(e)$ shared slots per edge, and its rate $\certrate FN$ is compared with the flow rate
$\flowrate N$ (\cref{def:certificate}); a linear network code gives a certificate of the same
parameters (\cref{prop:causal}). \Cref{thm:separation} separates characteristic $p$ from characteristic zero
by a factor of order $\log\card V$ on networks of bounded degree.

\begin{theorem}\label{thm:separation}
Let $p$ be a prime. There are a real number $C$ and networks $N_j$, $j\in\N$, such that for every $j$
the network $N_j$ is simple, has a connected underlying graph, $\cp(e)=1$ for every edge $e$, leaf
terminals, $\degr v\le q$ for every vertex $v$ and $j+3\le\card{V(N_j)}$, certifies $(F,1,1)$ for some
finite field $F$ of characteristic $p$, and satisfies
\[
\flowrate{N_j}\le\ofReal\Bigl(\frac{C}{\log\card{V(N_j)}}\Bigr),\qquad
\certrate K{N_j}\le\ofReal\Bigl(\frac{C}{\log\card{V(N_j)}}\Bigr)
\]
for every field $K$ of characteristic zero.
\end{theorem}

For the networks of \cref{prop:separation-explicit}, $C=2(q^2+1)(3+4\log q)$ and
$\certrate{\GF(p^{2c})}N=1$: routing and characteristic-zero certificate rates are
$O_p(1/\log\card V)$, whereas the prescribed characteristic-$p$ certificate rate is exactly one.

The same separation holds on Cayley networks of $p$-groups. For a finite group $Q$, elements
$h_1,\dots,h_s$ and $g$, the Cayley network has vertex set $Q$, one edge of capacity one from $x$ to
$xh_i$ for every $x$ and $i$, and one session from $x$ to $xg$ for every $x$; displacements act by
right multiplication. For a homomorphism $\varphi$ from the free group $\Fr{s+1}$ on
$e_0,e_1,\dots,e_s$ to $Q$, the translation network $\trn(\varphi)$ uses $h_i=\varphi(e_i)$ and
$g=\varphi(e_0)$ (\cref{def:translation-network}).

\begin{theorem}\label{thm:cayley}
Let $p$ be a prime. There are finite groups $Q_j$ and homomorphisms $\varphi_j\colon\Fr{s+1}\to Q_j$,
$j\in\N$, such that every $\varphi_j$ is surjective, $\card{Q_j}$ is a power of $p$,
$\ker\varphi_{j+1}\subseteq\ker\varphi_j$ for every $j$, and $w=1$ whenever $\varphi_j(w)=1$ for every
$j$, and such that for every $j$, with $N_j=\trn(\varphi_j)$:
\begin{enumerate}[label=(\roman*)]
\item $\varphi_j(e_1),\dots,\varphi_j(e_s)$ generate $Q_j$, and $j+3\le\card{Q_j}\le q^{32(j+3)}$;
\item $N_j$ is simple, $\ug{N_j}$ is connected, $\degr v=2s$ for every vertex $v$, and every cycle of
$\aug{N_j}$ has length at least $j+3$;
\item $N_j$ certifies $(F,1,1)$ for some finite field $F$ with $\card F=q$;
\item $\flowrate{N_j}$ and $\certrate K{N_j}$, for every field $K$ of characteristic zero, are at most
$\ofReal(s/(j+2))$ and at most $\ofReal(64s\log q/\log\card{Q_j})$.
\end{enumerate}
\end{theorem}

The next theorem shows that no network separates two fields, or a field from routing, by more than a
logarithmic factor in the number of terminals, and that this order is attained within a prescribed
vertex budget.

\begin{theorem}\label{thm:comparison}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every network $N$ and all fields $K,K'$, with $t(N)=\card{\term(N)}$ and
$\kap{t(N)}=20(1+\fl{\log_2t(N)})$,
\[
\flowrate N\le\certrate KN,\qquad\certrate KN\le\kap{t(N)}\,\flowrate N,\qquad
\certrate KN\le\kap{t(N)}\,\certrate{K'}N.
\]
\item For every prime $p$ and every $M\in\N$ with $M\ge4q^{16}$ there are a network $N$ and a finite
field $F$ with $\card F=q$ such that $N$ certifies $(F,1,1)$, $N$ is simple, $\ug N$ is connected,
$\cp(e)=1$ for every $e$, $N$ has leaf terminals, $\degr v\le q$ for every $v$, $\card V\le M$, and
\[
\flowrate N\le\ofReal\Bigl(\frac{8(q^2+1)\log q}{\log M}\Bigr),\qquad
\certrate KN\le\ofReal\Bigl(\frac{8(q^2+1)\log q}{\log M}\Bigr)
\]
for every field $K$ of characteristic zero.
\end{enumerate}
\end{theorem}

Products in (a) are taken in $\Rext$. If $\src i=\snk i$ for every $i\in S$, in particular if
$S=\emptyset$, then $\flowrate N=\infty$ and $\certrate KN=\infty$ for every field $K$. A network with leaf terminals, unit capacities and a session has both rates at
most $1$ by (a) and the cut sandwich of \cref{sec:compare}, and the networks of \cref{thm:separation}
and of (b) have sessions, their flow rates being finite; so the rate bounds of \cref{thm:separation}
and of (b) say something only when $\log\card{V(N_j)}>C$ and $\log M>8(q^2+1)\log q$, respectively.
The network of (b) can be chosen with $\certrate FN=1$.

\subsection{Relation to earlier work}

For the certificate question of Braverman and He, restricted to linear checks, \cref{thm:incidence}
bounds every characteristic-zero certificate rate of their network $\Nstar$ by $372/415$, the bound
they state for routing; the certificate, its test assignments and its orthogonality identity are theirs.
Li \cite[p.~7, paragraph Certificates]{Li2026Girth} reports \cref{thm:weighted-girth} and
\cref{thm:separation} as the results \texttt{R0184} and \texttt{R0185} of batch \texttt{B0082}.
\Cref{thm:separation,thm:comparison} give the logarithmic order of the gap, both between certificates
and routing and between characteristic $p$ and characteristic zero.

For network codes, Braverman, Garg and Schvartzman state that the coding rate is at most the sparsity
and that the sparsity divided by $O(\log\card G)$ is at most the multicommodity flow rate, without a
numerical factor \cite[arXiv v1, Section~1, pp.~2--3, equations~(1)--(3)]{BravermanGargSchvartzman2017}.
\Cref{thm:comparison}(a) is the corresponding comparison for certificates with the explicit factor
$\kap{t(N)}$; its cut and flow-cut ingredients have direct predecessors, credited in \cref{sec:compare}.
For causal linear coding Cao states that for every sufficiently large $k$ some network with $2k$ leaf
terminals has linear capacity one over $\mathbb F_{4096}$ and flow rate at most $A/\log k$, so that the
worst ratio is of order $\log k$ \cite[Theorem~2.1 and Corollary~2.2, p.~3]{Cao2026}, and asks whether
the degree can be bounded independently of $k$ \cite[Section~9, p.~15]{Cao2026}. The matrix inputs of
\cref{thm:weighted-girth}, the shears of \cref{sec:tanner}, the change of alphabet and the graph cone
are credited where they are used (\cref{sec:girth,sec:tanner,sec:tensor,sec:cone}).
\Cref{sec:open} states two questions that remain open.

\subsection{Ideas of the proofs}

An assignment accepted by a certificate is used in three ways. Fixing the information coordinates
leaves a unique accepted assignment (\cref{lem:unique-completion}); the indicator of local acceptance
then realises the session tensor as a restriction of the slot tensor over any target field
(\cref{prop:restriction}), which gives the price inequality (\cref{thm:cone-inequality}(b)).
\Cref{sec:cone} shows that the unit ball of the cone over a metric graph of girth at least $2\pi$ is a
compact two-dimensional CAT(0) space covered by planar sectors, and \cref{sec:dist} compares the prices
of edges and sessions there (\cref{lem:network-distortion}). Dualising, a functional that vanishes on
accepted assignments decomposes over vertices into a matrix circulation on the augmented multigraph
(\cref{prop:matrix-characterization}); in characteristic zero a rank inequality on every cycle gives
the weighted girth bound \cref{thm:weighted-girth} (\cref{sec:girth}). Splicing an accepted assignment
with zero along a vertex set charges the inputs of separated sessions to the slots of crossing edges
over every field (\cref{lem:cut-bound}); with a flow-cut estimate whose constant $20$ comes from random
subsets at dyadic scales and a threshold (\cref{prop:flow-cut-gap}), this proves
\cref{thm:comparison}(a) in \cref{sec:compare}.

All constructions other than $\Nstar$ use one family. In a congruence group of $2\times2$ matrices over
truncated polynomials, the cosets of two root subgroups form a Tanner graph in which a cycle of the
augmented graph, after suppressing the subdivisions at its terminal leaves, gives a nonempty
alternating product of shears, whose degree bounds its length (\cref{sec:tanner}). Over
$\GF(p^{2c})$, with the twist $a\mapsto a^h$ and $h^2=q$, interpolation on the two families of cosets
with prescribed values on the common kernel (\cref{thm:interpolation}) gives a scalar certificate
(\cref{sec:interp}). Restricting to a component and converting girth into rate and distortion bounds
proves \cref{thm:separation}, \cref{thm:comparison}(b) and \cref{thm:distortion} (\cref{prop:family},
\cref{sec:rates}). Contracting the Tanner network onto a Cayley network of the kernel, and using
soundness at the identity to place the demand generator in the subgroup generated by the physical
moves, proves \cref{thm:cayley} and its analogue of \cref{thm:distortion} for one orbit
(\cref{cor:single-orbit}) in \cref{sec:cayley}. The unweighted form of \cref{thm:weighted-girth} with
augmented girth six gives the bound of \cref{thm:incidence} (\cref{sec:example}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0082}{\texttt{B0082}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}),
\href{https://github.com/clareLab/math/tree/\revB/batches/B0128}{\texttt{B0128}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revC/batches/B0143}{\texttt{B0143}} (commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:distortion}, \cref{thm:separation}
and \cref{thm:weighted-girth} are the results \texttt{R0186}, \texttt{R0185} and \texttt{R0184} of
\texttt{B0082}, \cref{thm:cayley}, \cref{thm:comparison}, \cref{prop:distortion-explicit} and
\cref{prop:separation-explicit} are the results \texttt{R0310}, \texttt{R0309}, \texttt{R0312} and
\texttt{R0311} of \texttt{B0128}, and \cref{thm:incidence} is the result \texttt{R0351} of
\texttt{B0143}; and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0036/lean}{\texttt{papers/P0036/lean}},
\href{https://github.com/yifen9/math/tree/main/papers/P0036/lean-cayley}{\texttt{papers/P0036/lean-cayley}}
and \href{https://github.com/yifen9/math/tree/main/papers/P0036/lean-incidence}{\texttt{papers/P0036/lean-incidence}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

%% file: sections/defs.tex
The natural numbers $\N$ contain $0$, $\nset n=\{0,1,\dots,n-1\}$, $a\tm b=\max(a-b,0)$ is truncated
subtraction and $\fl{a/b}$ the quotient in $\N$, with $\fl{a/0}=0$. For integers $b\ge2$ and $n\ge1$,
$\fl{\log_bn}$ is the largest $e\in\N$ with $b^e\le n$, and $\fl{\log_b0}=0$. Otherwise $\log$ is the
natural logarithm. Rates take values in $\Rext$, where $0/0=0$, $a/0=\infty$ for $a>0$ and $a/\infty=0$,
and $\ofReal(x)=\max(x,0)$ for real $x$. All fields over which a statement quantifies belong to one
fixed universe, except the finite fields over which \cref{prop:restriction}, \cref{thm:cone-inequality}(b)
and \cref{cor:cone-metric}(c) quantify; these fields, the vertex, edge and session sets of networks, the
sets of legs of tensors, the groups of Cayley networks, and the finite sets and finite fields we
construct belong to the lowest universe.

\begin{definition}\label{def:network}
Let $V$ and $A$ be sets and $\varepsilon\colon A\to V\times V$. For $m\in\N$, a \emph{cycle of length
$m+1$} of $\varepsilon$ is a pair of injective maps $c\colon\nset{m+1}\to A$ and $v\colon\nset{m+1}\to V$
with $\varepsilon(c_i)\in\{(v_i,v_{i+1}),(v_{i+1},v_i)\}$ for every $i$, indices modulo $m+1$.
\begin{enumerate}[label=(\alph*)]
\item A \emph{network} $N=(V,E,S,\Ends,\cp,\src,\snk)$ consists of finite sets $V$ of \emph{vertices},
$E$ of \emph{edges} and $S$ of \emph{sessions}, a map $\Ends\colon E\to V\times V$, written
$\Ends(e)=(e_1,e_2)$, \emph{capacities} $\cp\colon E\to\N$, and \emph{terminals}
$\src,\snk\colon S\to V$.
\item The \emph{augmented multigraph} $\aug N$ is the map $E\sqcup S\to V\times V$ given by $\Ends$ on
$E$ and by $i\mapsto(\src i,\snk i)$ on $S$; $\aug N$ has \emph{girth at least $g\in\N$} if every
cycle of $\aug N$ has length at least $g$. The \emph{underlying graph} $\ug N$ is the simple graph on
$V$ in which $u\ne w$ are adjacent if $\Ends(e)\in\{(u,w),(w,u)\}$ for some $e\in E$, and $\dist$ is its
graph distance, with $\dist(u,w)=0$ if no walk joins $u$ and $w$.
\item $\degr v=\card{\{e\in E:e_1=v\text{ or }e_2=v\}}$, and $v$ is a \emph{leaf} if $\degr v=1$. $N$ is
\emph{simple} if $e_1\ne e_2$ for every $e$, and $e=f$ whenever $\Ends(e)=\Ends(f)$ or
$\Ends(e)=(f_2,f_1)$. $N$ has \emph{leaf terminals} if $\src$ and $\snk$ are injective, $\src i\ne\snk j$
for all $i,j\in S$, and $\src i$ and $\snk i$ are leaves for every $i$.
\item $\term(N)=\src(S)\cup\snk(S)$ and $t(N)=\card{\term(N)}$. For $A\subseteq V$, $\cut(A)$ is the
sum of $\cp(e)$ over the edges $e$ with exactly one of $e_1,e_2$ in $A$, and $\sep(A)$ the number of
sessions $i$ with exactly one of $\src i,\snk i$ in $A$.
\end{enumerate}
\end{definition}

Edges are undirected, with $e_1,e_2$ a labelling; loops, parallel edges and sessions with
$\src i=\snk i$ are allowed. A loop is a cycle of length one of $\aug N$ and counts once in the
degree, and an edge and a session joining the same two distinct vertices form a cycle of length two.
Graph distance is used as a metric only when $\ug N$ is connected.

\begin{definition}\label{def:certificate}
Let $N$ be a network, $F$ a field and $k,n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $f\colon E\times\{\mathrm{true},\mathrm{false}\}\to\R$ and $v\in V$ let
$\out_f(v)=\sum_{e\in E}\bigl(f(e,\mathrm{true})-f(e,\mathrm{false})\bigr)\bigl(\ind{e_1=v}-\ind{e_2=v}\bigr)$.
For $r\in\R$, a \emph{multicommodity flow of rate $r$} is a family $(f_i)_{i\in S}$ of such maps with
$f_i\ge0$, $\sum_{i\in S}\bigl(f_i(e,\mathrm{true})+f_i(e,\mathrm{false})\bigr)\le\cp(e)$ for every $e$,
and $\out_{f_i}(v)=r\ind{v=\src i}-r\ind{v=\snk i}$ for all $i$ and $v$. The \emph{fractional
multicommodity flow rate} is $\flowrate N=\sup\{\ofReal(r):r\ge0$ and a flow of rate $r$ exists$\}$.
\item The \emph{slots} are $\Slot_n=\{(e,r):e\in E,\ r\in\nset{\cp(e)n}\}$. The \emph{view}
$\View_{k,n}(v)$ of $v\in V$ is the disjoint union of the slots $(e,r)$ with $v\in\{e_1,e_2\}$, the
pairs $(i,\tau)\in S\times\nset k$ with $\src i=v$, and a second copy of the pairs $(i,\tau)$ with
$\snk i=v$. For $x\in F^{\Slot_n}$ and $a,c\in F^{S\times\nset k}$, $\view_v(x,a,c)\in F^{\View_{k,n}(v)}$
takes the value $x_{(e,r)}$ on a slot, $a_{i,\tau}$ on the first copy and $c_{i,\tau}$ on the second.
A \emph{linear certificate} over $F$ with parameters $(k,n)$ is a family of linear subspaces
$\Chk_v\subseteq F^{\View_{k,n}(v)}$, $v\in V$, such that for every $a$ there is $x$ with
$\view_v(x,a,a)\in\Chk_v$ for every $v$ (\emph{completeness}), and $c=a$ whenever
$\view_v(x,a,c)\in\Chk_v$ for every $v$ (\emph{soundness}). $N$ \emph{certifies} $(F,k,n)$ if such a
certificate exists, and the \emph{certificate rate} is
$\certrate FN=\sup\{k/n:k,n\in\N,\ n>0,\ N\text{ certifies }(F,k,n)\}$.
\item Let $J$ be a finite set and $\owner\colon J\to S$. A \emph{transmission} $t=(e,b,g)$ consists of
an edge, a direction $b\in\{\mathrm{true},\mathrm{false}\}$ and a coding vector $g\in F^J$; it is sent
by $\snd t=e_1$ and received by $\rcv t=e_2$ if $b=\mathrm{true}$, and the other way round otherwise.
For a list $\ell$ of transmissions, the \emph{knowledge} $\Know_\ell(v)$ is the span of the unit
vectors $\mathbf e_j$ with $\src(\owner j)=v$ and of the coding vectors of the transmissions in $\ell$
received by $v$. A list $C$ is a \emph{linear code} if the coding vector of $t$ lies in
$\Know_\ell(\snd t)$ whenever $C=\ell\,t\,\ell'$, and $\mathbf e_j\in\Know_C(\snk(\owner j))$ for every
$j$. $N$ \emph{achieves} $(F,k,n)$ if some linear code $C$ for $J=S\times\nset k$ and the first
projection $j=(j_1,j_2)\mapsto j_1$ has at most $\cp(e)n$ transmissions on each edge $e$, and
$\codecap FN=\sup\{k/n:n>0,\ N\text{ achieves }(F,k,n)\}$.
\end{enumerate}
All suprema are taken in $\Rext$, where the supremum of the empty set is $0$.
\end{definition}

A certificate with $k=n=1$ is \emph{scalar}. A certificate is checked locally. For $k=n=1$, let $e$ be
an edge with $\Ends(e)=(u,w)$ and $\cp(e)=1$, and $i$ a session with $\src i=u$ and $\snk i=w$: the
checks $x_{(e,0)}=a_i$ at $u$ and $c_i=x_{(e,0)}$ at $w$ accept exactly the triples with
$x_{(e,0)}=c_i=a_i$. A session $j$ with $\src j=\snk j=u$ places both $a_j$ and $c_j$ in the view of
$u$, which may check $c_j=a_j$ directly.

\paragraph{Restriction.} Let $Q\subseteq V$ satisfy $e_1\in Q\iff e_2\in Q$ for every $e\in E$ and
$\src i\in Q\iff\snk i\in Q$ for every $i\in S$, and let $N|_Q$ be the network with vertex set $Q$, edge
set $\{e:e_1\in Q\}$, session set $\{i:\src i\in Q\}$ and the restrictions of $\Ends,\cp,\src,\snk$.
Then $\card Q\le\card V$; $N|_Q$ is simple if $N$ is, and has leaf terminals if $N$ has; every $v\in Q$
has the same degree in $N|_Q$ and in $N$; every cycle of $\aug{(N|_Q)}$, read in $E\sqcup S$ and $V$,
is a cycle of $\aug N$; and if $N$ certifies $(K,k,n)$ for a field $K$, so does $N|_Q$. Indeed, the
edges at $v\in Q$ are the same in $N|_Q$ and in $N$, which with the injective inclusions gives the
graph properties, and the views of $v\in Q$ are the same in both networks. Keep $\Chk_v$ for $v\in Q$.
Completeness follows by extending an input by zero and restricting an accepted assignment of $N$;
soundness by extending an accepted triple of $N|_Q$ by zero, since the views at $w\notin Q$ then
vanish and lie in $\Chk_w$.

\begin{proposition}\label{prop:causal}
Let $N$ be a network, $F$ a field and $k,n\in\N$. If $N$ achieves $(F,k,n)$, then $N$ certifies
$(F,k,n)$. Consequently $\codecap FN\le\certrate FN$.
\end{proposition}

\begin{proof}
Let $C=(t_1,\dots,t_L)$ be a linear code with at most $\cp(e)n$ transmissions on each edge $e$, let
$g_l$ be the coding vector of $t_l$, give the transmissions on each edge distinct slots $\sigma(l)$ of
that edge, and write $g\cdot a=\sum_jg(j)a_j$. Fix an expression of each $g_l$ as a linear combination
of vectors $\mathbf e_j$ with $\src j_1=\snd t_l$ and $g_{l'}$ with $l'<l$ and $\rcv t_{l'}=\snd t_l$,
and of each $\mathbf e_j$ by vectors $\mathbf e_{j'}$ with $\src j'_1=\snk j_1$ and $g_{l'}$ with
$\rcv t_{l'}=\snk j_1$. Let $\Chk_v$ be cut out by the equations obtained from the expressions of the
$g_l$ with $\snd t_l=v$ and of the $\mathbf e_j$ with $\snk j_1=v$ by substituting $x_{\sigma(l)}$ for
$g_l$, $a_j$ for $\mathbf e_j$ on the right and $c_j$ for $\mathbf e_j$ on the left; all their
coordinates lie in the view of $v$. Completeness holds with $x_{\sigma(l)}=g_l\cdot a$ and $x=0$
elsewhere, and for soundness induction on $l$ gives $x_{\sigma(l)}=g_l\cdot a$, hence $c_j=a_j$; the
inequality follows by taking suprema.
\end{proof}

Certificates also pass to contractions.

\begin{proposition}\label{prop:relabelling}
Let $N,N'$ be networks, $K$ a field and $k,n\in\N$. Let $\beta\colon V(N)\to V(N')$, let
$\iota\colon E(N')\to E(N)$ be injective and $\sigma\colon S(N)\to S(N')$ a bijection, such that
\begin{enumerate}[label=(\roman*)]
\item $\beta(\iota(e')_1)=e'_1$, $\beta(\iota(e')_2)=e'_2$ and $\cp(\iota(e'))=\cp(e')$ for every
$e'\in E(N')$;
\item $\beta(e_1)=\beta(e_2)$ for every $e\in E(N)$ outside the image of $\iota$;
\item $\src(\sigma i)=\beta(\src i)$ and $\snk(\sigma i)=\beta(\snk i)$ for every $i\in S(N)$.
\end{enumerate}
If $N$ certifies $(K,k,n)$, then $N'$ certifies $(K,k,n)$.
\end{proposition}

\begin{proof}
Let $(\Chk_v)_v$ be a certificate of $N$. By (i), $(e',r)\mapsto(\iota(e'),r)$ injects the slots
$\Slot'_n$ of $N'$ into $\Slot_n$, with image the slots on edges in the image of $\iota$. Let $Z$ be the
disjoint union of $\Slot'_n$, two copies of $S(N')\times\nset k$ (inputs and outputs) and a copy of
$\Slot_n$ (hidden slots). For $v\in V(N)$ let $\eta_v\colon\View_{k,n}(v)\to Z$ send a slot in the
image to its preimage, any other slot to its hidden copy, and a source (sink) coordinate $(i,\tau)$ to
the input (output) $(\sigma i,\tau)$; for $v'\in V(N')$ let $\eta'_{v'}\colon\View_{k,n}(v')\to Z$ be the
inclusion. Put
\[
W(v')=\{z\in K^Z:z\circ\eta_v\in\Chk_v\text{ for every }v\text{ with }\beta(v)=v'\},\qquad
\Chk'_{v'}=\{z\circ\eta'_{v'}:z\in W(v')\}.
\]
For completeness, given $a'$, let $a(i,\tau)=a'(\sigma i,\tau)$, choose $x$ with
$\view_v(x,a,a)\in\Chk_v$ for all $v$, and let $z$ be $x$ on slots (through the injection) and on
hidden slots and $a'$ on inputs and outputs; then $z\circ\eta_v=\view_v(x,a,a)$, so $z\in W(v')$ for
every $v'$, and $z\circ\eta'_{v'}=\view_{v'}(x',a',a')$ for the restriction $x'$ of $z$ to $\Slot'_n$.
For soundness, let $z_{v'}\in W(v')$ with $z_{v'}\circ\eta'_{v'}=\view_{v'}(x',a',c')$ for every $v'$.
Define $x$ by $x'(s')$ on the image of a slot $s'$ and by $z_{\beta(e_1)}$ at the hidden copy of any
other slot $s$ on an edge $e$, and put $a(i,\tau)=a'(\sigma i,\tau)$, $c(i,\tau)=c'(\sigma i,\tau)$.
Then $\view_v(x,a,c)=z_{\beta(v)}\circ\eta_v\in\Chk_v$ for every $v$: a slot at $v$ in the image of
$s'$ lies on $\iota(e')$, so by (i) $\beta(v)$ is an end of $e'$ and sees $s'$; any other slot at $v$
lies on an edge outside the image of $\iota$, as capacities agree, and there $\beta(v)=\beta(e_1)$ by (ii); and by (iii) the
input or output $(\sigma i,\tau)$ of a source or sink coordinate at $v$ is seen by $\beta(v)$.
Soundness of $N$ gives $c=a$, and since $\sigma$ is surjective, $c'=a'$.
\end{proof}

%% file: sections/tensor.tex
This section turns a certificate into an inequality for the closed cone of Strassen metrics. In the
example of \cref{sec:defs}, put copies of the session symbol at both terminals and of the slot symbol
at both ends, and let the matrix at $u$ indicate that the check at $u$ accepts. In the sum defining a
restriction (\cref{def:tensor}) only the tuple whose slot copies carry the accepted value survives,
with coefficient one in every field, provided that value is unique (\cref{lem:unique-completion}).

\begin{definition}\label{def:tensor}
Let $P$ be a finite set and $F$ a field.
\begin{enumerate}[label=(\alph*)]
\item A \emph{tensor} $T$ over $F$ with legs $P$ consists of finite sets $I_p(T)$, $p\in P$, and an
entry function $T\colon\prod_{p\in P}I_p(T)\to F$; they form the class $\Ten FP$.
\item $S\in\Ten FP$ is a \emph{restriction} of $T$, written $S\resle T$, if there are maps
$A_p\colon I_p(S)\times I_p(T)\to F$ with $S(b)=\sum_a\bigl(\prod_pA_p(b_p,a_p)\bigr)T(a)$ for every $b$.
\item $S\oplus T$ has $I_p(S)\sqcup I_p(T)$ at $p$. Its entry at a tuple is the entry of $S$ if every
coordinate belongs to the first summand; otherwise it is the entry of $T$ if every coordinate belongs
to the second summand, and $0$ in the remaining cases. $S\otimes T$ has
$I_p(S)\times I_p(T)$ at $p$ and entry $S(b)T(a)$ at $((b_p,a_p))_p$. For finitely many $T_c$, $c\in C$,
$\bigotimes_cT_c$ has $\prod_{c\in C}I_p(T_c)$ at $p$ and entry $\prod_cT_c((a_p(c))_p)$ at $a$.
\item The \emph{unit tensor} $\unitT n$, $n\in\N$, has $\nset n$ at every leg and entry $1$ if all
coordinates are equal and $0$ otherwise. For $q\in\N$ and $x,y\in P$ the \emph{pair unit}
$\pairU qxy$ has $\nset q$ at the legs $x,y$, $\nset1$ at every other leg, and entry $\ind{b_x=b_y}$.
\end{enumerate}
\end{definition}

For $x\ne y$ the pair unit is the $q\times q$ identity matrix between the legs $x$ and $y$. Spectral
points form the asymptotic spectrum of tensors of Strassen~\cite{Strassen1988}.

\begin{definition}\label{def:strassen}
Let $P$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item For a field $F$, a map $\varphi\colon\Ten FP\to\R$ is a \emph{spectral point} if $\varphi(S)\le\varphi(T)$ whenever
$S\resle T$, $\varphi(S\oplus T)=\varphi(S)+\varphi(T)$, $\varphi(S\otimes T)=\varphi(S)\varphi(T)$ and
$\varphi(\unitT n)=n$ for every $n\in\N$.
\item For a spectral point $\varphi$ and $c\in\R$ the \emph{Strassen distance} is
$\sdist_{\varphi,c}(x,x)=0$ and $\sdist_{\varphi,c}(x,y)=c\log_2\varphi(\pairU2xy)$ for $x\ne y$.
\item $d\colon P\times P\to\R$ is a \emph{Strassen metric} if $d=\sdist_{\varphi,c}$ for a field $F$, a
spectral point $\varphi$ on $\Ten FP$ and a real $c>0$.
\item The \emph{Strassen cone} $\Scone P$ is the closure in $\R^{P\times P}$ of the set of finite sums
$\sum_kw_kd_k$ with $w_k\ge0$ and Strassen metrics $d_k$.
\end{enumerate}
\end{definition}

A Strassen metric vanishes on the diagonal; the definition does not ask $d(x,y)>0$ for $x\ne y$. A
\emph{weak spectral point} satisfies the conditions of (a) except additivity, with the normalisation
$\varphi(\unitT1)=1$ only. Replacing spectral points by weak ones in (c) and (d) gives the
\emph{weak Strassen metrics} and the \emph{weak Strassen cone} $\Wcone P$, and $\Scone P\subseteq\Wcone P$.

For a linear certificate $(\Chk_v)$ over a field $K$ call $x\in K^{\Slot_n}$ \emph{accepted} with input
$a$ and claim $c$ if $\view_v(x,a,c)\in\Chk_v$ for every $v$; as $\view_v$ is linear, the accepted
triples form a subspace. The next lemma removes the freedom in the accepted completions by fixing an
information set of the space of completions accepted with input and claim zero.

\begin{lemma}\label{lem:unique-completion}
Let $N$ be a network, $K$ a field, $k,n\in\N$ and $(\Chk_v)_{v\in V}$ a linear certificate over $K$
with parameters $(k,n)$. Then there is a linear certificate $(\Chk'_v)_{v\in V}$ over $K$ with
parameters $(k,n)$ such that for every $a\in K^{S\times\nset k}$ there is exactly one
$x\in K^{\Slot_n}$ with $\view_v(x,a,a)\in\Chk'_v$ for every $v\in V$.
\end{lemma}

\begin{proof}
Let $W_0$ be the space of $w$ accepted with input and claim $0$. Call $Z\subseteq\Slot_n$
\emph{surjective} if every $t\in K^{\Slot_n}$ agrees on $Z$ with some $w\in W_0$; $\emptyset$ is, so
choose a surjective $Z$ of maximal cardinality. If $w\in W_0$, $w|_Z=0$ and $w(s)\ne0$, then $s\notin Z$
and $Z\cup\{s\}$ is surjective, contradicting maximality: for $t$ take $w'\in W_0$ agreeing with $t$ on
$Z$; then $w'+\bigl((t(s)-w'(s))/w(s)\bigr)w\in W_0$ agrees with $t$ on $Z\cup\{s\}$. Hence $w\in W_0$
and $w|_Z=0$ imply $w=0$, and $Z$ is an information set of $W_0$.

Put $\Chk'_v=\Chk_v\cap\{y:y_s=0$ for every $s=(e,r)\in Z$ with $e_1=v\}$, a condition on the view of
$v$. As every slot has a first end, $x$ is accepted by $(\Chk'_v)$ with $(a,c)$ if and only if it is
accepted by $(\Chk_v)$ and $x|_Z=0$; soundness is inherited.
Given $a$, completeness of $(\Chk_v)$ gives $x$ accepted with $(a,a)$, and surjectivity gives $w\in W_0$
with $w|_Z=x|_Z$; then $x-w$ is accepted by $(\Chk'_v)$ with $(a,a)$. If $y$ is another such element,
then $y-(x-w)\in W_0$ vanishes on $Z$ and hence is $0$.
\end{proof}

\subsection{Restriction}

Let $\varphi$ be a spectral point on $\Ten FP$ and $x,y\in P$. Bijections $e_p\colon I_p(S)\to I_p(T)$ with
$S(b)=T(e(b))$ give $S\resle T$ and $T\resle S$ through the matrices $\ind{a_p=e_p(b_p)}$, so
$\varphi(S)=\varphi(T)$; a tensor with one-element index sets and entry $1$, such as the empty family
product, therefore has value $\varphi(\unitT1)=1$. Splitting off one factor at a time and using
multiplicativity, $\varphi(\bigotimes_cT_c)=\prod_c\varphi(T_c)$ for every finite family, and
$\varphi\bigl(\bigotimes_{(e,j):\,j<m(e)}T_e\bigr)=\prod_e\varphi(T_e)^{m(e)}$ for $m\colon E\to\N$ on a
finite set $E$. For $q\ge1$ the matrices $\ind{a_p=0}$ select the zero tuple, where $\pairU qxy$ has
entry $1$, so $\unitT1\resle\pairU qxy$ and $\varphi(\pairU qxy)\ge1$. Finally, for $a\ge1$,
\[
\log_2\varphi(\pairU axy)=\log_2a\cdot\log_2\varphi(\pairU2xy).
\]
For $a=1$ the pair unit is the unit tensor $\unitT1$ and both sides vanish, so let $a\ge2$. Maps $f_p$
with $S(b)=T(f(b))$ give $S\resle T$ through $\ind{a_p=f_p(b_p)}$; with the inclusions
$\nset a\subseteq\nset{a'}$ this gives $\varphi(\pairU axy)\le\varphi(\pairU{a'}xy)$ for $a\le a'$, and
base-$a$ digits identify $\pairU{a^r}xy$ with $\bigotimes_{j\in\nset r}\pairU axy$, so
$\varphi(\pairU{a^r}xy)=\varphi(\pairU axy)^r$. Put $u=\log_2\varphi(\pairU2xy)\ge0$,
$w=\log_2\varphi(\pairU axy)$ and $\tau=\log_2a$. For $M\ge1$ and $e=\fl{M\tau}$ we have
$2^e\le a^M<2^{e+1}$, hence $eu\le Mw\le(e+1)u$, and with $e\le M\tau<e+1$ this gives
$\abs{w-\tau u}\le u/M$ for every $M\ge1$, so $w=\tau u$. For distinct legs this is
\cite[arXiv v3, Lemma~2.29, p.~35]{Zhou2026}: the value of $\varphi$ at the identity tensor of dimension
$q$ between two legs is the $\log_2q$-th power of its value at dimension two.

For a network $N$, a finite set $P$, a map $\iota\colon V\to P$, a field $F$ and $q,k,n\in\N$ put
\[
T_S=\bigotimes_{(i,\tau)\in S\times\nset k}\pairU q{\iota\src i}{\iota\snk i},\qquad
T_{\Slot}=\bigotimes_{(e,r)\in\Slot_n}\pairU q{\iota e_1}{\iota e_2}\qquad\text{in }\Ten FP.
\]
An index of $T_S$ at $p$ is a function $b_p$ on $S\times\nset k$ with $b_p(j)\in\nset q$ if
$p\in\{\iota\src j_1,\iota\snk j_1\}$ and $b_p(j)=0$ otherwise; the entry at $b$ is
$\ind{b_{\iota\src j_1}(j)=b_{\iota\snk j_1}(j)\text{ for all }j}$, and similarly for $T_{\Slot}$.

\begin{proposition}\label{prop:restriction}
Let $N$ be a network, $K$ a finite field with $q$ elements, $k,n\in\N$ and $(\Chk_v)$ a linear
certificate over $K$ with parameters $(k,n)$ such that for every $a$ there is exactly one $x$ with
$\view_v(x,a,a)\in\Chk_v$ for every $v$. Let $P$ be a finite set, $\iota\colon V\to P$ a map and $F$ a
field. Then $T_S\resle T_{\Slot}$ in $\Ten FP$.
\end{proposition}

\begin{proof}
Fix a bijection $\chi\colon K\to\nset q$ and put $\operatorname{dec}(u)=\chi^{-1}(u\bmod q)$ for
$u\in\N$, which is injective on $\nset q$. Let $\mathcal P(b)$ and $\mathcal Q(a)$ be the conditions for the
entries of $T_S$ at $b$ and of $T_{\Slot}$ at $a$ to be $1$ rather than $0$. Let $R_p(b_p,a_p)$ mean
$\view_v(\operatorname{dec}\circ a_p,\operatorname{dec}\circ b_p,\operatorname{dec}\circ b_p)\in\Chk_v$
for every $v$ with $\iota v=p$: the leg $p$ reads the slots from its copy $a_p$ and the inputs and claims
from its copy $b_p$. For a tuple $b$ let $\alpha(b)_j=\operatorname{dec}(b_{\iota\src j_1}(j))$, let
$x^b$ be the unique accepted completion of $\alpha(b)$, and let $f(b)_p(s)=\chi(x^b_s)$ if
$p\in\{\iota e_1,\iota e_2\}$ for $s=(e,r)$, and $f(b)_p(s)=0$ otherwise. With $A_p=\ind{R_p}$ the
summand at $a$ is $1$ if $\mathcal Q(a)$ and $R_p(b_p,a_p)$ for all $p$, and $0$ otherwise. We show:
(i) $\mathcal P(b)$ implies $\mathcal Q(f(b))$ and $R_p(b_p,f(b)_p)$ for all $p$; (ii) $\mathcal Q(a)$
and $R_p(b_p,a_p)$ for all $p$ imply $\mathcal P(b)$ and $a=f(b)$. Then the sum is $1=T_S(b)$, from
the single summand $a=f(b)$, if $\mathcal P(b)$ holds, and $0=T_S(b)$ otherwise. Only the values $0$
and $1$ occur, so this holds in every field $F$.

For (i), $\mathcal Q(f(b))$ holds by definition. Let $\iota v=p$. A slot
$s$ in the view of $v$ has $v$ as an end, so $\operatorname{dec}(f(b)_p(s))=x^b_s$. An input $j$ with
$\src j_1=v$ reads $\operatorname{dec}(b_p(j))=\alpha(b)_j$, and a claim $j$ with $\snk j_1=v$ reads
$\operatorname{dec}(b_{\iota\snk j_1}(j))=\alpha(b)_j$ by $\mathcal P(b)$. Thus the view at $v$ is
$\view_v(x^b,\alpha(b),\alpha(b))\in\Chk_v$.

For (ii) put
$x_s=\operatorname{dec}(a_{\iota e_1}(s))$ and $\gamma_j=\operatorname{dec}(b_{\iota\snk j_1}(j))$. For
every $v$, $\view_v(x,\alpha(b),\gamma)$ coincides with the view read at the leg $\iota v$: a slot $s$
with $e_1=v$ directly, one with $e_2=v$ by $\mathcal Q(a)$, and the inputs and claims at $v$ because
their legs are $\iota v$. Hence $x$ is accepted with input $\alpha(b)$ and claim $\gamma$, and soundness
gives $\gamma=\alpha(b)$. Since both $b_{\iota\src j_1}(j)$ and $b_{\iota\snk j_1}(j)$ lie in $\nset q$,
injectivity of $\operatorname{dec}$ there gives $\mathcal P(b)$. Now $x$ is accepted with
$(\alpha(b),\alpha(b))$, so $x=x^b$ by uniqueness. Finally, for a slot $s=(e,r)$ and a leg
$p\in\{\iota e_1,\iota e_2\}$ we have $a_p(s)=a_{\iota e_1}(s)=\chi(x_s)=f(b)_p(s)$, using $\mathcal Q(a)$
if $p=\iota e_2$; for any other $p$ both coordinates lie in $\nset1$. Hence $a=f(b)$.
\end{proof}

\subsection{The price inequality}

For $d\in\Scone P$ and a map $\iota\colon V\to P$ the \emph{price} of a pair $(u,v)$ of vertices is
$d(\iota u,\iota v)$. Part (b) of the next theorem, the price inequality, says that $k$ times the sum
of the prices of the session pairs is at most $n$ times the sum of the physical-edge prices weighted
by capacities.

\begin{theorem}\label{thm:cone-inequality}
Let $P$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item Let $F$ be a field, $\varphi$ a spectral point on $\Ten FP$, $a\in\N$ with $a\ge2$ and $c\in\R$.
The map $\delta$ with $\delta(x,x)=0$ and $\delta(x,y)=c\log_2\varphi(\pairU axy)$ for $x\ne y$ equals
$\sdist_{\varphi,c\log_2a}$, and it is a Strassen metric if $c>0$.
\item Let $N$ be a network, $K$ a finite field and $k,n\in\N$ such that $N$ certifies $(K,k,n)$,
$e_1\ne e_2$ for every $e\in E$ and $\src i\ne\snk i$ for every $i\in S$, and let $\iota\colon V\to P$
be injective. Then every $d\in\Scone P$ satisfies
\[
k\sum_{i\in S}d(\iota\src i,\iota\snk i)\le n\sum_{e\in E}\cp(e)\,d(\iota e_1,\iota e_2).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $x\ne y$ the identity of the restriction paragraph gives
$c\log_2\varphi(\pairU axy)=(c\log_2a)\log_2\varphi(\pairU2xy)$, and both maps vanish on the diagonal;
$c\log_2a>0$ if $c>0$, since $a\ge2$.

(b) First let $k=n=1$ and $\cp\equiv1$. By \cref{lem:unique-completion} there is a certificate with
parameters $(1,1)$ and unique completions. Let $q=\card K\ge2$, let $\varphi$ be a spectral point over a
field $F$ and $c>0$. By \cref{prop:restriction}, $\varphi(T_S)\le\varphi(T_{\Slot})$; by the product
rules of the restriction paragraph these are the products of the values
$\varphi(\pairU q{\iota\src i}{\iota\snk i})$ over $i\in S$ and $\varphi(\pairU q{\iota e_1}{\iota e_2})$
over $e\in E$, all at least $1$. Taking $\log_2$,
\[
\sum_{i\in S}\log_2\varphi(\pairU q{\iota\src i}{\iota\snk i})
\le\sum_{e\in E}\log_2\varphi(\pairU q{\iota e_1}{\iota e_2}).
\]
By (a) every term is $\log_2q>0$ times the term with $\pairU2{\cdot}{\cdot}$; divide by $\log_2q$. As
$\iota$ is injective, $\iota\src i\ne\iota\snk i$ and $\iota e_1\ne\iota e_2$, so every term is
$\sdist_{\varphi,c}/c$; multiply by $c$. The inequality passes to nonnegative combinations
$\sum_kw_kd_k$, and, both sides being finite sums of coordinates, the set of $d\in\R^{P\times P}$
satisfying it is closed, so it contains $\Scone P$.

In general let $N'$ have vertices $V$, edges $\Slot_n$ with $\Ends'(e,r)=\Ends(e)$ and $\cp'\equiv1$,
and sessions $S\times\nset k$ with the terminals of $i$ at $(i,\tau)$. The map $s\mapsto(s,0)$,
$j\mapsto(j,0)$ is a bijection from the view indices of $v$ in $N$ for $(k,n)$ onto those of $v$ in $N'$
for $(1,1)$, as $\nset1=\{0\}$. It pulls a vector in the new view back to a vector in the old view;
let the check of $N'$ at $v$ consist of the vectors whose pullback lies in $\Chk_v$. Completeness and
soundness carry over, so $N'$ certifies $(K,1,1)$, and $N'$ has no loops and no session with equal
terminals. The case just proved for $N'$ gives the claim after grouping the sessions $(i,\tau)$ by $i$
and the slots $(e,r)$, $r<\cp(e)n$, by $e$.
\end{proof}

\begin{corollary}\label{cor:cone-metric}
Let $P$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item Every $d\in\Scone P$ satisfies $d(x,x)=0$, $d(x,y)\ge0$ and $d(x,z)\le d(x,y)+d(y,z)$ for all
$x,y,z\in P$.
\item If $\card P\le1$, then no map $\Ten FP\to\R$ is a spectral point, for every field $F$, and
$\Scone P=\{0\}$.
\item Under the hypotheses of \cref{thm:cone-inequality}(b), the inequality there holds for every
$d\in\Wcone P$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The first two properties hold for every Strassen metric, by definition and as
$\varphi(\pairU2xy)\ge1$, and pass to nonnegative combinations and to the closure. For the triangle
inequality we may assume $x,y,z$ distinct. The path with vertices $0,1,2$, edges $(0,1)$ and $(1,2)$
of capacity one and one session from $0$ to $2$ certifies $(\GF(2),1,1)$ by routing along the path,
and \cref{thm:cone-inequality}(b) with $\iota=(x,y,z)$ is the claim.

(b) If $\card P\le1$, then every entry of $\unitT n$ equals $1$ and $\unitT1$ has a single index
tuple, so the matrices with all entries $1$ give $\unitT2\resle\unitT1$, and a spectral point would
satisfy $2\le1$. Hence $\Scone P$ is the closure of $\{0\}$.

(c) The proof of \cref{thm:cone-inequality}(b) uses of $\varphi$ only that it is monotone under
restriction, multiplicative and equal to one at $\unitT1$, so it applies to weak spectral points.
\end{proof}

%% file: sections/cone.tex

Let $G$ be a simple graph on a finite set $V$ and $w\colon V\times V\to\R$ with $w(u,v)>0$ and
$w(u,v)=w(v,u)$ whenever $u\sim v$. A \emph{dart} is an ordered pair $d=(d^-,d^+)$ of adjacent vertices,
$\bar d=(d^+,d^-)$ and $\ell(d)=w(d^-,d^+)$. The \emph{length} $\Lw w(W)$ of a walk $W$ is the sum of $\ell$
over its darts, and $\wdist(u,v)$ is the infimum in $\R$ of $\Lw w(W)$ over the walks from $u$ to $v$
($0$ if there is none). A \emph{cycle} is a nonempty closed trail whose only repeated vertex is the
common initial and final vertex. If $G$ is connected, every $\wdist(u,v)$ is the length of a path.
A \emph{point} of the metric graph is a pair $p=(d,s)$ of a dart and $s\in[0,1]$, with ends $p_0=d^-$,
$p_1=d^+$ at distances $e_p(0)=\ell(d)s$ and $e_p(1)=\ell(d)(1-s)$. The distance $\mgd(p,q)$ of two
points is the minimum of the route lengths
$e_p(b)+\wdist(p_b,q_c)+e_q(c)$, $b,c\in\{0,1\}$, together with $\ell(d)\abs{s-t}$ if $q=(d,t)$ and
$\ell(d)\abs{s-(1-t)}$ if $q=(\bar d,t)$.

For a function $\delta$ on a set $Y$ the \emph{Euclidean cone distance} on $\R_{\ge0}\times Y$ is
\[
\Cdist\delta\bigl((r,p),(r',q)\bigr)=\sqrt{r^2+r'^2-2rr'\cos\min(\pi,\delta(p,q))},
\]
and $\Ball=\{(r,p):r\le1\}$ is the unit ball. A metric space $X$ is a \emph{unit cone ball} of $(G,\ell)$
for a real $\ell$ if some surjection $\phi$ from $\{(r,(d,t)):0\le r\le1\}$ onto $X$ satisfies
$d_X(\phi a,\phi b)=\Cdist{\mgd}(a,b)$, where $\mgd$ is taken with every edge of length $\ell$. A function
$d\colon X\times X\to\R$ is \emph{CAT(0)} if it vanishes on the diagonal, is symmetric and satisfies
the triangle inequality, if any two points $x,y$ are joined by a geodesic path, a map
$\gamma\colon\R\to X$ with $\gamma(0)=x$, $\gamma(1)=y$ and $d(\gamma(s),\gamma(t))=\abs{s-t}d(x,y)$ for
$s,t\in[0,1]$, and if for geodesic paths $\gamma$ from $x$ to $y$ and $\eta$ from $x$ to $z$ and all
$s,t\in[0,1]$
\[
d(\gamma(s),\eta(t))^2\le s^2d(x,y)^2+t^2d(x,z)^2-st\bigl(d(x,y)^2+d(x,z)^2-d(y,z)^2\bigr).
\]
$X$ is a \emph{finite union of planar convex sets} if there are finitely many compact convex sets
$K_i\subseteq\R^2$ with nonempty interior and maps $f_i\colon\R^2\to X$, isometric on $K_i$, with
$X=\bigcup_if_i(K_i)$. We write $\dimH X$ for the Hausdorff dimension of $X$.

The Euclidean cone over a CAT(1) space is CAT(0), a theorem of Berestovskii
\cite[Theorem~II.3.14]{BridsonHaefliger1999}. Mendel and Naor~\cite[arXiv v2, Lemma~3.9, p.~22]{MendelNaor2015}
use a cone over graph complexes rescaled by $2\pi$ divided by the girth, which they state to be a
Hadamard space into which each complex embeds with distortion at most $\pi(R+1)/2$, $R$ bounding the
ratio of diameter to girth. Korten's proof \cite[proof of Theorem~1, p.~2]{Korten2026} also uses the
closed unit ball of a Euclidean cone over a metric graph of large girth, there glued to a round sphere,
which is a union of a Euclidean ball and finitely many compact sectors.

\begin{proposition}\label{prop:cone-ball}
Let $V$ be a finite nonempty set, $G$ a connected simple graph on $V$ and $w\colon V\times V\to\R$ with
$0<w(u,v)=w(v,u)$ whenever $u\sim v$. Assume that $\Lw w(c)\ge2\pi$ for every cycle $c$ of $G$, that
$\ell(d)\le\wdist(d^-,d^+)$ and $\ell(d)<\pi$ for every dart $d$, and that every vertex is the tail of a
dart. Then there are a compact metric space $X$ and a map $x\colon V\times\R_{\ge0}\to X$ such that
$X$ is CAT(0), $\dimH X=2$, $X$ is a finite union of planar convex sets, there is a surjection $f$
from $\Ball=\{(r,(d,t)):r\le1\}$ onto $X$ with $d_X(f(a),f(b))=\Cdist{\mgd}(a,b)$ for all $a,b\in\Ball$, and
\[
d_X\bigl(x(u,r),x(v,s)\bigr)=\sqrt{r^2+s^2-2rs\cos\min\bigl(\pi,\wdist(u,v)\bigr)}
\qquad(u,v\in V,\ 0\le r,s\le1).
\]
\end{proposition}

\begin{proof}
\emph{Step 1 (the cone is CAT(0)).} The function $\mgd$ is a pseudometric. By a criterion proved in batch
\texttt{B0082} of \cite{clarelab2026math}, $\Cdist\delta$ is CAT(0) for every pseudometric $\delta$ on $Y$ with
(I) for all $p,r$ and $0\le\theta\le\delta(p,r)$ some $z$ has $\delta(p,z)=\theta$ and
$\delta(z,r)=\delta(p,r)-\theta$, and (T) whenever $\delta(p_1,x)+\delta(x,p_2)=\delta(p_1,p_2)$ and
$\delta(o,p_1)+\delta(o,p_2)+\delta(p_1,p_2)<2\pi$, then $\delta(o,x)+\delta(x,p_1)\le\delta(o,p_1)$ or
$\delta(o,x)+\delta(x,p_2)\le\delta(o,p_2)$. For $\mgd$, (I) holds by walking along a minimising route or
along the common dart. At vertices (T) holds because shortest paths from $o$ to $p_1$ and $p_2$ and from
$p_1$ to $x$ and $x$ to $p_2$ span a forest: a cycle in their union has length at least $2\pi$ and at most
the perimeter, which is less than $2\pi$; so $x$ lies on one of the first two paths. General points
become vertices by subdivision: replace the edge of a dart $d_0$ by edges of weights $\sigma\ell(d_0)$
and $(1-\sigma)\ell(d_0)$, $0<\sigma<1$, through a new vertex $\ast$; positivity, symmetry,
connectedness and the cycle bound persist, as a cycle through $\ast$ contracts to a cycle of $G$. Let $\Psi$ rescale $(d_0,t)$ onto $d_0^-\ast$ for $t\le\sigma$
and onto $\ast d_0^+$ otherwise, and let $\mathrm{pr}$ act on the new darts by $u\mapsto\sigma u$ and
$u\mapsto\sigma+(1-\sigma)u$, with reversal on the opposite darts; it inverts $\Psi$ only up to distance
zero. As $\mgd$ is the largest symmetric function $\tau$ on points with the triangle inequality,
$\tau((d,s),(d,t))\le\ell(d)\abs{s-t}$, $\tau((d,s),(\bar d,1-s))=0$ and $\tau((d,0),(d',0))=0$ if
$d^-=d'^-$, and the pullbacks of both distances along $\Psi$ and $\mathrm{pr}$ have these properties (the
dart bound is an equality on each subinterval and follows across $\ast$ by splitting there), we get
inequalities in both directions; with $\mgd(\mathrm{pr}\,\Psi p,p)=0$, $\Psi$ preserves $\mgd$. Four
subdivisions put $o,p_1,p_2,x$ at distance zero from vertex points, where
$\mgd((d,0),(d',0))=\wdist(d^-,d'^-)$, and the vertex case gives (T).

\emph{Step 2 (the ball and its quotient).} Comparing a geodesic path between two points of $\Ball$ with
one to the apex bounds the squared radius of its points by
$(1-t)r_1^2+tr_2^2-t(1-t)\Cdist{\mgd}(y,z)^2\le1$, so $\Ball$ with $\Cdist{\mgd}$ is CAT(0). Let $X$ be
its metric quotient and $f$ the quotient map, which is surjective and preserves distances; geodesic
paths project, any two geodesic paths of $X$ lift through one fixed section of $f$, and the comparison
inequality descends.

\emph{Step 3 (compactness, sectors and dimension).} For every dart the chart $(r,s)\mapsto(r,(d,s))$ on
$[0,1]^2$ is $(1+\ell(d))$-Lipschitz, so $\Ball$ is covered by finitely many compact images and $X$ is
compact. For $0<\ell(d)<\pi$ and with $\arg0=0$, the sector $\{\zeta\in\C:\abs\zeta\le1,\ 0\le\arg\zeta\le\ell(d)\}$ is compact
and convex with nonempty interior, and $re^{i\ell(d)s}\mapsto(r,(d,s))$ preserves distances on it, since
$\mgd((d,s),(d,t))=\ell(d)\abs{s-t}$ by $\ell(d)\le\wdist(d^-,d^+)$ and angle differences are at most
$\ell(d)<\pi$. So $X$ is a finite union of planar convex sets, one per dart; a dart exists, as
$V\ne\emptyset$ and every vertex is a tail, and each piece has dimension $2$, so $\dimH X=2$.

Finally choose for every vertex $v$ a dart $d_v$ with tail $v$ and let $x(v,r)$ be the class of
$(\min(r,1),(d_v,0))$; for $r,s\le1$ the formula follows from $\mgd((d_u,0),(d_v,0))=\wdist(u,v)$.
\end{proof}

%% file: sections/dist.tex

The price inequality (\cref{thm:cone-inequality}(b)) with $k=n=1$ and unit capacities bounds the sum of
the prices of the session pairs by the sum of the physical-edge prices. We read it in the cone ball of \cref{prop:cone-ball} with every
edge of length $\ell$ and every vertex at radius one. Two such points whose vertices are at weighted
distance $\delta$ are at distance $\sqrt{2-2\cos\min(\pi,\delta)}$. An edge therefore costs at most
$\ell$, while a session whose terminals are at weighted distance at least $\pi$ costs $2$; cycles of
length at least $m$ allow $\ell=2\pi/m$. The indices not used by vertices go to one ray, at the distinct
radii $1/(i+2)\le1/2$, where they are separated from each other and from the vertex points and enter
no inequality.

\begin{lemma}\label{lem:network-distortion}
Let $N$ be a network with $S\ne\emptyset$, let $M\in\N$, $\iota\colon V\to\nset M$ injective,
$\ell\in\R$ with $0<\ell<\pi$ and $m,r\in\N$, such that $\ug N$ is connected, every cycle of $\ug N$ has
length at least $m$, $2\pi\le\ell m$, every walk of $\ug N$ from $\src i$ to $\snk i$ has length at
least $r$ for every $i$, $\pi\le\ell r$, $e_1\ne e_2$ for every $e\in E$, $\src i\ne\snk i$ for every
$i\in S$, and
\[
\textstyle\sum_{i\in S}d(\iota\src i,\iota\snk i)\le\sum_{e\in E}d(\iota e_1,\iota e_2)
\quad\text{for every }d\in\Scone{\nset M}.
\]
Then there are a compact metric space $X$ and an injective map $i\mapsto x_i$ from $\nset M$ to $X$
such that $X$ is CAT(0), $\dimH X=2$, $X$ is a unit cone ball of $(\ug N,\ell)$, $X$ is a finite union
of planar convex sets (\cref{sec:cone}), and $2\card S\le L\ell\card E$ for every $d\in\Scone{\nset M}$
and every real $L$ with $d_X(x_i,x_j)\le d(i,j)\le L\,d_X(x_i,x_j)$ for all $i\ne j$.
\end{lemma}

\begin{proof}
Fix $i_0\in S$, so that $V\ne\emptyset$. Every vertex $v$ is the tail of a dart: one of
$\src i_0,\snk i_0$ is a vertex $u\ne v$, and the first dart of a walk from $v$ to $u$ starts at $v$.
With the constant weight $\ell$ the length of a walk is $\ell$ times its number of darts, and the
infimum defining $\wdist_\ell$ runs over a nonempty set by connectedness; so $\wdist_\ell(u,v)\ge\ell n$
if every walk from $u$ to $v$ has at least $n$ darts. In particular $\wdist_\ell(u,v)\ge\ell$ for
$u\ne v$, every dart $d$ satisfies $\ell\le\wdist_\ell(d^-,d^+)$, and every cycle has weighted length
at least $\ell m\ge2\pi$. \Cref{prop:cone-ball} for $w\equiv\ell$ gives $X$, compact, CAT(0), of
dimension $2$ and a finite union of planar convex sets, a distance-preserving surjection from the unit
ball onto $X$, which makes $X$ a unit cone ball of $(\ug N,\ell)$, and points $y(v,a)$ with
\[
d_X\bigl(y(u,a),y(v,b)\bigr)=\sqrt{a^2+b^2-2ab\cos\theta(u,v)},\qquad
\theta(u,v)=\min\bigl(\pi,\wdist_\ell(u,v)\bigr)\qquad(0\le a,b\le1).
\]
In particular $\abs{a-b}\le d_X(y(u,a),y(v,b))$.

Let $v_0=\src i_0$, $\rho_i=1/(i+2)\le1/2$, $x_{\iota v}=y(v,1)$ for $v\in V$ and $x_i=y(v_0,\rho_i)$ for
$i\notin\iota(V)$. For a session $i$, $\wdist_\ell(\src i,\snk i)\ge\ell r\ge\pi$, so $\theta=\pi$ and
$d_X(x_{\iota\src i},x_{\iota\snk i})=2$. For an edge $e$, $0\le\theta(e_1,e_2)\le\ell$, and
$\cos\theta\ge1-\theta^2/2$ gives $d_X(x_{\iota e_1},x_{\iota e_2})\le\theta\le\ell$. The map $x$ is
injective: for $u\ne v$ we have $0<\theta(u,v)\le\pi$, so $d_X(y(u,1),y(v,1))>0$; a vertex point and a
ray point are at distance at least $1/2$; and two ray points at distance zero have equal radii.

Let $d$ and $L$ be as stated. The pair of session $i_0$ gives $2\le d(\iota\src i_0,\iota\snk i_0)\le2L$,
so $L\ge0$, and with the inequality assumed for $d$,
\[
2\card S=\sum_{i\in S}d_X(x_{\iota\src i},x_{\iota\snk i})\le\sum_{i\in S}d(\iota\src i,\iota\snk i)
\le\sum_{e\in E}d(\iota e_1,\iota e_2)\le\sum_{e\in E}L\,d_X(x_{\iota e_1},x_{\iota e_2})\le L\ell\card E.
\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:network-chord}
Assume the hypotheses of \cref{lem:network-distortion}.
\begin{enumerate}[label=(\alph*)]
\item There are $X$ and $x$ with all properties stated there except the last, such that
$\card S\le L\sin(\ell/2)\card E$ for every $d\in\Scone{\nset M}$ and every real $L$ with
$d_X(x_i,x_j)\le d(i,j)\le L\,d_X(x_i,x_j)$ for all $i\ne j$.
\item If $\ell=2\pi/m$, there are such $X$ and $x$ with $\card S/(\card E\sin(\pi/m))\le L$ for all
such $d$ and $L$.
\item If $\ell=2\pi/m$, $a>0$ and $\card E\le a\card S$, there are such $X$ and $x$ with
$m/(\pi a)\le L$ for all such $d$ and $L$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) In the proof of \cref{lem:network-distortion} replace the bound $\theta\le\ell$ for the edge pairs by
$d_X(x_{\iota e_1},x_{\iota e_2})=2\sin(\theta/2)\le2\sin(\ell/2)$, as $0\le\theta\le\ell<\pi$.
(b) With $\ell/2=\pi/m$, (a) gives $\card S\le L\card E\sin(\pi/m)$, and $\card S>0$ forces
$\card E\sin(\pi/m)>0$. (c) The lemma gives $2\card S\le L\ell\card E\le L\ell a\card S$ with $L\ge0$;
cancel $2\card S>0$ and insert $\ell=2\pi/m$.
\end{proof}

%% file: sections/tanner.tex
The networks used for \cref{thm:distortion,thm:separation} and \cref{thm:comparison}(b) are connected
components of the Tanner networks defined here, assembled in \cref{prop:family}; the translation
networks of \cref{thm:cayley} are obtained from the Tanner networks by contraction and restriction. An element $g$
of a group $\Gam$ is an edge from $g\RowG$ to $g\ColG$ for two subgroups $\RowG,\ColG$, except that for
$g$ in a subset $\Kr$ this edge is replaced by the path through $g\RowG$, $\src g$, $\snk g$, $g\ColG$,
whose middle edge is the session $g$. A cycle of the augmented graph spells a relation between
generators of $\RowG$ and $\ColG$, whose degree bounds its length (\cref{prop:tanner-girth}).

Cao \cite[Lemma~4.1, p.~5]{Cao2026} shows that his bipartite incidence graph over $\mathbb F_{4096}$,
built on an extension of degree $\ell$, has girth at least $4\ell$, and for $\ell\ge2$
\cite[Theorem~5.1]{Cao2026} bounds below the dimension of its space of edge assignments that are local
polynomial evaluations of degree less than $2048$ by $2048\cdot1984\cdot n-O(n^{2/3})$, where
$n=4096^\ell(4096^{2\ell}-1)$. Quintero
\cite[Section~4 and Appendix~A]{Quintero2026} works in the group of matrices of
$\mathrm{SL}_2(k[t]/(t^j))$ that are unipotent upper triangular modulo $t$, describes the edges of his
graph by the cosets of its upper and lower elementary subgroups, and excludes short closed walks
through the leading coefficient of $\operatorname{tr}M-2=-\det(M-I)$; the graphs $D(k,q)$ and their
components $CD(k,q)$ of Lazebnik, Ustimenko and Woldar have girth at least $k+5$ for odd $k$
\cite[Proposition~2.1 and Theorem~3.2]{LazebnikUstimenkoWoldar1995}.

\paragraph{Truncated rings.}
For a commutative ring $R$ and $m\in\N$ let $\Tr mR=R[X]/(X^m)$, and let $\coef_k(r)$ be the
coefficient of $X^k$ in any representative of $r$ if $k<m$, and $0$ if $k\ge m$; an element is
determined by its coefficients below $m$. Each $\coef_k$ is additive, $\coef_k(ar)=a\coef_k(r)$ for
constants $a$, and $\coef_k(rr')=\sum_{i+j=k}\coef_i(r)\coef_j(r')$ for $k<m$. A ring map $f$ induces
$\Tr mf$ with $\coef_k\circ\Tr mf=f\circ\coef_k$. For an ideal $I$ of $R$, the $r$ with $\coef_k(r)\in I$
for all $k$ form an ideal of $\Tr mR$.

\paragraph{Shears.}
Let $\mathrm{up}(a)$ and $\mathrm{lo}(a)$ be the upper and lower unitriangular matrices with
off-diagonal entry $a$; then $\mathrm{up}(a)\mathrm{up}(b)=\mathrm{up}(a+b)$, likewise for
$\mathrm{lo}$, and both commute with ring maps. For $h\in\N$ put $\Up(t)=\mathrm{up}(t^hX)$ and
$\Lo(t)=\mathrm{lo}(tX)$ in $\GL_2(\Tr mR)$. Over a field $F$ let $E_{ij}$ be the matrix units,
$\mathrm{row}(\mathrm{true})=\mathrm{col}(\mathrm{false})=0$,
$\mathrm{row}(\mathrm{false})=\mathrm{col}(\mathrm{true})=1$, and
$\phi(\tau,c)=I+cX\,E_{\mathrm{row}(\tau),\mathrm{col}(\tau)}\in\mathrm{Mat}_2(F[X])$ for
$\tau\in\{\mathrm{true},\mathrm{false}\}$ and $c\in F$. Then $\Up(t)$ and $\Lo(t)$ are the reductions
modulo $X^m$ of $\phi(\mathrm{true},t^h)$ and $\phi(\mathrm{false},t)$.

\paragraph{The congruence group.}
Let $F$ be a field and $m>1$, and let $\Cf k(A)$ be the matrix of $k$-th coefficients of
$A\in\mathrm{Mat}_2(\Tr mF)$. The convolution formula gives $\Cf0(AB)=\Cf0(A)\Cf0(B)$ and
$\Cf1(AB)=\Cf0(A)\Cf1(B)+\Cf1(A)\Cf0(B)$. Hence
\[
 \Gam=\{g\in\GL_2(\Tr mF):\Cf0(g)=I,\ \Cf1(g)_{00}=\Cf1(g)_{11}=0\}
\]
is a subgroup (for inverses apply both rules to $gg^{-1}=I$), $\Cf1(gg')=\Cf1(g)+\Cf1(g')$ on $\Gam$,
and $\Up(t),\Lo(t)\in\Gam$ with $\Cf1(\Up(t))=t^hE_{01}$ and $\Cf1(\Lo(t))=tE_{10}$. Let $\RowG$ and
$\ColG$ be the subgroups generated by all $\Up(t)$ and all $\Lo(t)$, and put
\[
 \lev(g)=\bigl((\Cf1(g)_{01})^h,\ \Cf1(g)_{10}\bigr)\in F^2,\qquad \Kr=\{g\in\Gam:\lev(g)=0\}.
\]
Call $h$ \emph{additive} if $(a+b)^h=a^h+b^h$ for all $a,b\in F$.

\paragraph{The level map.} Let $F$ be a field, $m>1$ and $h\in\N$. If $h$ is additive, then
$\lev(gg')=\lev(g)+\lev(g')$ on $\Gam$; if $h>0$, then $\lev(1)=0$; if both hold, then
$\lev(g^{-1})=-\lev(g)$. Always $\lev(\Up(t))=((t^h)^h,0)$, and $\lev(\Lo(t))=(0,t)$ if $h>0$; $\Lo$ is
a homomorphism from $(F,+)$, injective if $h>0$, and $\Up$ is one if $h$ is additive and $h>0$,
injective if $(a^h)^h=a$ for all $a\in F$. Then $\ColG=\{\Lo(t):t\in F\}$, and $\RowG=\{\Up(t):t\in F\}$
if $h$ is additive and $h>0$. In that case a row coset and a column coset meet in at most one element:
if $g\RowG=g'\RowG$ and $g\ColG=g'\ColG$, then $g^{-1}g'=\Up(a)=\Lo(b)$, applying $\lev$ gives
$((a^h)^h,0)=(0,b)$, so $g^{-1}g'=\Lo(0)=1$. These follow from the additivity of $\Cf1$ on $\Gam$ and of
$x\mapsto x^h$, from $0^h=0$ for $h>0$, the values of $\Cf1(\Up(t))$ and $\Cf1(\Lo(t))$ and the shear
identities. Finally, if $G$ is a finite group, $A$ a finite field, $e\colon A\to G$ injective with image
a subgroup $K$, and $\rho\mapsto\bar\rho\in\rho$ the choice of representatives fixed once for all
quotients of this paper, then $\sum_{g\in G}\varphi(g)=\sum_{\rho\in G/K}\sum_{t\in A}\varphi(\bar\rho\,e(t))$
for every map $\varphi$ to an additive commutative monoid, as $g\mapsto(gK,t)$ with
$\overline{gK}\,e(t)=g$ is a bijection onto $G/K\times A$.

\paragraph{The Tanner network.}
Let $F$ be a field, $m>1$ and $h\in\N$. Put
$V=\Gam/\RowG\sqcup\Gam/\ColG\sqcup\Kr\sqcup\Kr$ (left cosets) and $E=(\Gam\setminus\Kr)\sqcup\Kr\sqcup\Kr$,
write $\src\delta,\snk\delta$ for $\delta$ in the first and second copy of $\Kr$ in $V$, and let
$\Ends(g)=(g\RowG,g\ColG)$ for $g\notin\Kr$, $\Ends(\delta)=(\delta\RowG,\src\delta)$ on the first copy of
$\Kr$ in $E$ and $\Ends(\delta)=(\snk\delta,\delta\ColG)$ on the second. Each edge $e$ carries its
\emph{element} $\bar e\in\Gam$. For finite $F$ the \emph{Tanner network} $\tann=N(F,m,h)$ has vertices
$V$, edges $E$, sessions $S=\Kr$, capacities $1$ and terminals $\src,\snk$. An edge at a row vertex
$\rho$ has first end $\rho$ and $\bar e\in\rho$, an edge at a column vertex $\gamma$ has second end
$\gamma$ and $\bar e\in\gamma$, the only edge at $\src\delta$ ($\snk\delta$) is the first (second) copy
of $\delta$, and two edges with the same row first end, or the same column second end, and the same
element are equal. So $\tann$ has leaf terminals, and it is simple if $h$ is additive and $h>0$: the
ends of an edge lie in different summands, and parallel edges in $\Gam\setminus\Kr$ are equal as a row
coset and a column coset meet in at most one element.

\begin{proposition}\label{prop:tanner-counting}
Let $F$ be a field, $m>1$ and $h\in\N$; in (a), (c) and (d) let $F$ be finite and $\tann=N(F,m,h)$.
\begin{enumerate}[label=(\alph*)]
\item Every set of edges with an end at a fixed column vertex has at most $\card F$ elements. If $h$ is
additive and $h>0$, the same holds at a fixed row vertex, and $\degr v\le\card F$ for every $v\in V$.
\item Every vertex is an end of some edge.
\item If $h$ is additive, $h>0$ and $(a^h)^h=a$ for all $a\in F$, then
$\card\Gam\le\card F\cdot\card F\cdot\card\Kr$ and $\card E\le(\card F^2+1)\card S$.
\item $\card V\le4\card F^{4m}$, and $\card{\Tr kF}\le\card F^k$ for every $k\in\N$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) An edge $e$ at a column vertex $\gamma$ has $\bar e=\bar\gamma\,\Lo(t)$ for some $t$, as
$\ColG=\Lo(F)$, and $t$ determines $e$; rows likewise with $\Up$, and terminal vertices have degree
$1$. (b) $\rho$ and $\gamma$ are ends of edges with element $\bar\rho$, $\bar\gamma$. (c) The map
$\sigma(x)=\Up(x_1)\Lo(x_2)$ satisfies $\lev(\sigma(x))=x$, so
$g\mapsto(\lev(g),\sigma(\lev g)^{-1}g)\in F^2\times\Kr$ is injective, and $\card E=\card\Gam+\card\Kr$.
(d) $\Tr kF$ embeds in $F^k$ by coefficients, and $\card V=\card{\Gam/\RowG}+\card{\Gam/\ColG}+2\card\Kr$
with each summand at most $\card\Gam\le\card{\Tr mF}^4$.
\end{proof}

Let $F$ be any field, $m>1$, $h\in\N$, and $\varepsilon$ the map on $E\sqcup\Kr$ given by $\Ends$ on $E$
and $\delta\mapsto(\src\delta,\snk\delta)$ on $\Kr$; give $\delta\in\Kr$ the element $\delta$. For finite
$F$, $\varepsilon$ defines $\aug\tann$.

\begin{proposition}\label{prop:tanner-girth}
Let $F$ be a field, $m>1$ and $h>0$ with $(a+b)^h=a^h+b^h$ for all $a,b\in F$. Then every cycle of
$\varepsilon$ has length at least $m$. In particular, for finite $F$, $\aug{N(F,m,h)}$ has girth at
least $m$.
\end{proposition}

\begin{proof}
We first show a claim on products of transvections. Let $\tau\colon\N\to\{\mathrm{true},\mathrm{false}\}$,
$c\colon\N\to F$, $\Pi_0=I$, $\Pi_{n+1}=\Pi_n\,\phi(\tau_n,c_n)$ in $\mathrm{Mat}_2(F[X])$ and
$\nu(n)=\card{\{i<n:c_i\ne0\}}$, and let $N\in\N$ be such that $\tau_i\ne\tau_j$ whenever $i<j<N$,
$c_i\ne0\ne c_j$ and $c_k=0$ for $i<k<j$. \emph{Claim:} if $\nu(N)>0$ and the entries of $\Pi_N$ and $I$
have the same coefficients at $X^k$ for all $k<m$, then $m\le\nu(N)$. Write $W_{ab,k}$ for the
coefficient of $X^k$ in $W_{ab}$, so that
$(W\phi(\tau,c))_{ab,k+1}=W_{ab,k+1}+\ind{b=\mathrm{col}(\tau)}\,c\,W_{a\,\mathrm{row}(\tau),k}$. By
induction on $n\le N$: every entry of $\Pi_n$ has coefficient $0$ at $X^k$ for $k>\nu(n)$; $\Pi_n=I$ if
$\nu(n)=0$; and if $\nu(n)>0$ there are $i_0<n$ with $c_{i_0}\ne0$ and $c_k=0$ for $i_0<k<n$, $\kappa\ne0$
and $r\in\{0,1\}$ such that the coefficient of $X^{\nu(n)}$ in $(\Pi_n)_{ab}$ is
$\kappa\ind{a=r}\ind{b=\mathrm{col}(\tau_{i_0})}$. A factor with $c_n=0$ is $I$. If $c_n\ne0$, then $\nu$
rises by one, the displayed identity and the vanishing for $\Pi_n$ give the vanishing above
$\nu(n)+1$ for $\Pi_{n+1}$, and the coefficient of $X^{\nu(n)+1}$ in $(\Pi_{n+1})_{ab}$ is
$\ind{b=\mathrm{col}(\tau_n)}c_n(\Pi_n)_{a\,\mathrm{row}(\tau_n),\nu(n)}$; this is
$c_n\ind{a=\mathrm{row}(\tau_n)}\ind{b=\mathrm{col}(\tau_n)}$ if $\nu(n)=0$, and otherwise the hypothesis
gives $\tau_{i_0}\ne\tau_n$, so $\mathrm{row}(\tau_n)=\mathrm{col}(\tau_{i_0})$ and the coefficient is
$c_n\kappa\ind{a=r}\ind{b=\mathrm{col}(\tau_n)}$ with $c_n\kappa\ne0$ and new index $n$. If
$m>\nu(N)\ge1$, the coefficient $\kappa\ne0$ at $n=N$ would equal a coefficient of $I$ in positive
degree, which is $0$; this proves the claim.

Now let $(c,v)$ be a cycle of $\varepsilon$ of length $n+1$, indices modulo $n+1$; \emph{leaves} are the
$\src\delta,\snk\delta$. The two ends of every edge and every session lie in different summands of
$V$, so $n\ge1$, $c_k\ne c_{k+1}$ and $v_k\ne v_{k+1}$. Let $w_k=v_{k+1}$, the common vertex of $c_k$ and
$c_{k+1}$, let $g_k$ be the element of $c_k$, and call $c_k$ \emph{forward} if its second end is $w_k$.
The session $\delta$ has first end $\src\delta$ and second end $\snk\delta$ and meets no other vertex.

\emph{Step 1.} If $a\ne a'$ meet $w$, there are $\tau$ and $c'\in F$ such that $\bar a^{-1}\bar a'$ is the
reduction of $\phi(\tau,c')$, with $c'\ne0$ if and only if $w$ is not a leaf, and then
$\tau=\mathrm{true}$ if and only if $a$ is not forward at $w$. At a row vertex
$\bar a^{-1}\bar a'=\Up(t)$ as $\RowG=\Up(F)$, with $t\ne0$ since $a\ne a'$, and $\tau=\mathrm{true}$,
$c'=t^h$; $w$ is the first end of $a$. At a column vertex $\Lo(t)$, $\tau=\mathrm{false}$, $c'=t$, and $w$
is the second end of $a$. At a leaf $a,a'$ are a copy of $\delta$ and the session $\delta$, so
$\bar a=\bar a'$ and $\phi(\mathrm{true},0)=I$.

\emph{Step 2.} $c_{k+1}$ is forward if and only if ($w_k$ is a leaf if and only if $c_k$ is forward):
since $w_k\ne w_{k+1}$, $c_{k+1}$ is forward exactly when its first end is $w_k$; at a row vertex both
first ends are $w_k$, at a column vertex both second ends, and at a leaf the copy and the session meet
$w_k$ with opposite ends.

\emph{Step 3.} With $\tau_k,c'_k$ from Step~1 for $c_k,c_{k+1}$, induction shows that $\Pi_k$ for these
sequences reduces to the matrix of $g_0^{-1}g_k$; as $g_{n+1}=g_0$, $\Pi_{n+1}$ and $I$ agree below
degree $m$.

\emph{Step 4.} If $i<j\le n$, $c'_i\ne0\ne c'_j$ and $c'_k=0$ in between, then $w_i,w_j$ are not leaves
and the $w_k$ between are; by Step~2 the orientation flips at $w_i$ and is kept up to $c_j$, so $c_j$
is forward if and only if $c_i$ is not, and Step~1 gives $\tau_i\ne\tau_j$.

\emph{Step 5.} If all $c'_k$ vanished, all $w_k$ would be leaves; then $c_0$ (ends $w_n,w_0$) and $c_1$
(ends $w_0,w_1$) would be sessions at the leaf $w_0$, hence equal, contradicting $c_0\ne c_1$. So
$\nu(n+1)>0$, and the claim with $N=n+1$ gives $m\le\nu(n+1)\le n+1$.
\end{proof}

%% file: sections/interp.tex

This section proves that the Tanner network $\tann=N(F,m,h)$ of \cref{sec:tanner} certifies $(F,1,1)$
(\cref{prop:tanner-certificate}). The check at a row vertex $r=g\RowG$ asks that the symbols on the
edges at $r$, read as $t\mapsto y(g\Up(t))$, form a polynomial function of degree at most $2h$, and
similarly at column vertices with $\ColG$. Soundness for a session $\delta_0$ is tested against one
function $f\colon\Gam\to F$ that has degree at most $2h$ along every coset of $\RowG$ and of $\ColG$ and
equals the indicator of $\delta_0$ on $\Kr$. By orthogonality its sums against the row symbols and
against the column symbols both vanish; off $\Kr$ a row edge and a column edge are the same edge, so
the difference of the two sums is the input minus the claim of $\delta_0$. Such functions exist by
\cref{thm:interpolation}, the content of the section. A construction on the Lazebnik--Ustimenko graph
that deletes a rectangle of incidences and expands assignments in a Frobenius-twisted mixed basis along
two local polynomial directions, with a degree budget that grows with the dimension, is in
\cite[Sections~1--3]{NetworkGap2026}.

Throughout, $F$ is a finite field with $q$ elements, $m>1$, $h\in\N$, and $P_k=q^k$ for $k\in\N$. We use
$\Gam$, $\lev$, $\Kr$, $\Up$, $\Lo$, $\RowG$, $\ColG$ and $\tann$ as in \cref{sec:tanner}. Let
$A=F[X_0,X_1]$, and write $x$ for the variable of $\Tr mR=R[x]/(x^m)$. For a commutative ring $R$ and
$a\in R$ let $\Up(a)=I+a^hxE_{01}$ and $\Lo(a)=I+axE_{10}$ in $\GL_2(\Tr mR)$, with $E_{ab}$ the matrix
units; for $R=F$ these are the elements $\Up(t),\Lo(t)$ of $\Gam$. We have $\Lo(a)\Lo(b)=\Lo(a+b)$,
$\Lo(0)=I$, $\Up(a)\Up(b)=\Up(a+b)$ whenever $(a+b)^h=a^h+b^h$, and $\Up(0)=I$ if $h>0$; a ring map
$R\to R'$, applied to coefficients and entries, maps $\Up(a)$ and $\Lo(a)$ to $\Up$ and $\Lo$ of the
image of $a$. For $a\in A$ and $u,v\in F$ we write $a(u,v)$ for the value of $a$ at $X_0=u$, $X_1=v$.

For $d\in\N$ the \emph{Reed--Solomon code} $\RS_d(F)$ is the set of functions $\phi\colon F\to F$ for
which there is a polynomial $u\in F[T]$ of degree at most $d$ with $\phi(t)=u(t)$ for all $t\in F$; it
is a linear subspace of $F^F$. We say that $h$ satisfies \emph{$(\mathrm{Frob}_h)$} if $h>0$; $h^2=q$;
$(a+b)^h=a^h+b^h$ for all $a,b\in F$ and for all $a,b\in A$; $(a+b)^{P_k}=a^{P_k}+b^{P_k}$ for all
$a,b\in A$ and $k\in\N$; and $(a^h)^h=a$ for all $a\in F$.

Three facts on these codes are used. If $\phi\in\RS_d(F)$ is given by $u$ and $s\in F$, then
$t\mapsto\phi(s+t)$ is given by $u(s+T)$ and lies in $\RS_d(F)$. If $2d<q-1$ and $\phi,\psi\in\RS_d(F)$
are given by $u,v$, then $\deg(uv)\le2d<q-1$, and $\sum_{t\in F}t^k=0$ for $k<q-1$ gives
$\sum_{t\in F}\phi(t)\psi(t)=\sum_k\coef_k(uv)\sum_{t\in F}t^k=0$. Finally, let $2d<q-1$, let $G$ be a
finite group and $e\colon F\to G$ injective with image a subgroup $H$, and let $\phi,\psi\colon G\to F$
be such that $t\mapsto\phi(g\,e(t))$ and $t\mapsto\psi(g\,e(t))$ lie in $\RS_d(F)$ for every $g\in G$.
Splitting the sum over the cosets $\bar rH=\{\bar r\,e(t):t\in F\}$ of fixed representatives $\bar r$
and applying the second fact to each coset gives $\sum_{g\in G}\phi(g)\psi(g)=0$.

The degree bounds of the construction are kept by a weight. For $d\in\N$, $i\ne j$ in $\{0,1\}$ and
$\beta\in\Z$, an element $a\in A$ is \emph{$(d,i,j,\beta)$-bounded} if $\mu_i\le\beta+d\mu_j$ for every
exponent $\mu$ of a monomial in the support of $a$. An element of $\Tr mA$ is $(d,i,j,\beta)$-bounded
if all its coefficients are, and a $2\times2$ matrix over $\Tr mA$ if all its entries are. Boundedness
is monotone in $\beta$, preserved by sums, negation and multiplication by constants of $F$, and
bounds add under products (so a product of $n$ factors that are $\beta$-bounded is $n\beta$-bounded),
because a monomial of a product is a product of monomials of the factors and $\mu\mapsto\mu_i-d\mu_j$ is
additive; monotonicity, sums and products behave the same way in $\Tr mA$ and for matrices. The
monomial $X_i^aX_j^b$ is $(a-db)$-bounded, constants are $0$-bounded, a matrix with one nonzero entry is as bounded as that entry, $x$ and $I$ are
$0$-bounded, and the images of elements of $\Tr mF$ or of matrices over it under $F\to A$ are
$0$-bounded.

\begin{theorem}\label{thm:interpolation}
Let $F$ be a finite field with $q$ elements, $m>1$, and let $h\in\N$ satisfy $(\mathrm{Frob}_h)$. For
every $\alpha\colon\Kr\to F$ there is $f\colon\Gam\to F$ such that $t\mapsto f(g\Up(t))$ and
$t\mapsto f(g\Lo(t))$ lie in $\RS_{2h}(F)$ for every $g\in\Gam$, and $f(\delta)=\alpha(\delta)$ for
every $\delta\in\Kr$.
\end{theorem}

\begin{proof}
For $P\in\N$ let $\trunc P\colon A\to A$ keep the monomials $X_0^{\mu_0}X_1^{\mu_1}$ with $\mu_0<P$
and $\mu_1<P$. It is $F$-linear, kills $X_k^Pb$ for $k\in\{0,1\}$ and $b\in A$, and hence
$\trunc P(a)=\trunc P(b)$ whenever $a-b$ lies in the ideal $J_P=(X_0^P,X_1^P)$; it fixes every $a$
whose support has both exponents below $P$. For $i\in\{0,1\}$ and $t\in F$ let $\sigma_i^t$ be the
$F$-algebra endomorphism of $A$ with $X_i\mapsto X_i+t$ and $X_j\mapsto X_j$ for $j\ne i$; it acts on
$\Tr mA$ and on matrices coefficientwise and entrywise.

\emph{Step 1 (shift, truncation, evaluation).} Let $i\ne j$, $d,P\in\N$, $\beta\in\Z$ with $P>0$ and
$\beta<P$, assume $t^P=t$ for $t\in F$ and that the $P$-th power is additive on $A$, let $b\in F$, and
let $\Phi\in A$ be $(d,i,j,\beta)$-bounded. Then the function sending $t$ to the value of
$\trunc P(\sigma_i^t\Phi)$ at $X_i=-t$, $X_j=-b$ lies in $\RS_d(F)$.

Consider one monomial $X_i^{\mu_i}X_j^{\mu_j}$ and write $\mu_i=Pl+r$ with $0\le r<P$. By the two
hypotheses $(X_i+t)^P=X_i^P+t$, and $(Y+t)^l=t^l+Ys$ for $Y=X_i^P$ and some $s\in A$, so
\[
 \sigma_i^t\bigl(X_i^{\mu_i}X_j^{\mu_j}\bigr)=t^l(X_i+t)^rX_j^{\mu_j}+X_i^P\,s\,(X_i+t)^rX_j^{\mu_j}.
\]
Truncation kills the second term. If $\mu_j\ge P$ it kills the first as well. If $\mu_j<P$ the first
term has degree at most $r<P$ in $X_i$ and $\mu_j<P$ in $X_j$, so it is fixed, and its value at
$X_i=-t$, $X_j=-b$ is $t^l0^r(-b)^{\mu_j}$. Hence the value of $\trunc P\sigma_i^t(X^\mu)$ is
$t^{\mu_i/P}(-b)^{\mu_j}$ if $\mu_j<P$ and $P\mid\mu_i$, and $0$ otherwise. Since $\sigma_i^t$ fixes
constants and truncation and evaluation are linear, the function of the claim is $t\mapsto u(t)$ with
$u=\sum_\mu\Phi_\mu(-b)^{\mu_j}T^{\mu_i/P}$, the sum over the support of $\Phi$ with $\mu_j<P$ and
$P\mid\mu_i$. For these $\mu$, $\mu_i\le\beta+d\mu_j\le\beta+d(P-1)<(d+1)P$, so $\mu_i/P\le d$ and
$\deg u\le d$.

\emph{Step 2 (two factorisations of a telescoping product).} For $k\in\N$ put
$D^0_k=X_0^{P_k}-X_0^{P_{k+1}}$, $D^1_k=X_1^{P_k}-X_1^{P_{k+1}}$ and, in $\GL_2(\Tr mA)$,
\[
 B_k=\Up(D^0_k)\Lo(D^1_k),\quad
 B^{\mathrm r}_k=\Up(X_0^{P_k})\Lo(D^1_k)\Up(-X_0^{P_k}),\quad
 B^{\mathrm c}_k=\Lo(X_1^{P_{k+1}})\Up(D^0_k)\Lo(-X_1^{P_{k+1}}),
\]
and $Z_K=B_{K-1}\cdots B_0$, $Z^{\mathrm r}_K=B^{\mathrm r}_{K-1}\cdots B^{\mathrm r}_0$,
$Z^{\mathrm c}_K=B^{\mathrm c}_{K-1}\cdots B^{\mathrm c}_0$, all equal to $I$ for $K=0$. The functions
$f_\delta$ of Step 3 are read off from the single matrix $Z_K$. The row form below writes each $B_k$ as
$\Up(-X_0^{P_{k+1}})B^{\mathrm r}_k\Up(X_0^{P_k})$; between adjacent factors the outer shears cancel, so
only $\Up(-X_0^{P_K})$ on the left and $\Up(X_0)$ on the right remain. The conjugated factors are of
weight zero in the row direction, the shift $\sigma_0^t$ acts on $Z^{\mathrm r}_K\Up(X_0)$ by left
multiplication with $\Up(t)$, and the left end differs from $I$ by a multiple of $X_0^{hP_K}$, which
truncation does not see. The column form does the same with the lower shears, the shift $\sigma_1^t$
and the column direction. Along a row coset $f$ is therefore computed from the row form and along a
column coset from the column form.
\begin{enumerate}[label=(\roman*)]
\item If $(a+b)^h=a^h+b^h$ on $A$ and $h>0$, then $Z_K=\Up(-X_0^{P_K})Z^{\mathrm r}_K\Up(X_0)$. In
general $Z_K=\Lo(-X_1^{P_K})Z^{\mathrm c}_K\Lo(X_1)$.
\item Under the hypotheses of the first part of (i), $Z^{\mathrm r}_K$ is $(2h,0,1,0)$-bounded. If
$h^2=q$, then $Z^{\mathrm c}_K$ is $(2h,1,0,0)$-bounded.
\item If $(a+b)^{P_k}=a^{P_k}+b^{P_k}$ on $A$ for all $k$, then
$\sigma_1^t(Z^{\mathrm c}_K\Lo(X_1))=\Lo(t)Z^{\mathrm c}_K\Lo(X_1)$; if moreover $(a+b)^h=a^h+b^h$ on $A$
and $h>0$, then $\sigma_0^t(Z^{\mathrm r}_K\Up(X_0))=\Up(t)Z^{\mathrm r}_K\Up(X_0)$.
\item If $h>0$, the value of $Z_K$ at $X_0=X_1=0$ is $I$.
\item Under the hypotheses of the first part of (i) and $P\le P_Kh$, every coefficient of every entry of
$Z^{\mathrm r}_K\Up(X_0)-Z_K$ lies in $J_P$. If $P\le P_K$, the same holds for
$Z^{\mathrm c}_K\Lo(X_1)-Z_K$.
\end{enumerate}

(i) For the row form, $\Up(-X_0^{P_{K+1}})\Up(X_0^{P_K})=\Up(D^0_K)$ and
$\Up(-X_0^{P_K})\Up(X_0^{P_K})=I$ give $B_K=\Up(-X_0^{P_{K+1}})B^{\mathrm r}_K\Up(X_0^{P_K})$. By
induction on $K$, starting from $\Up(-X_0)\Up(X_0)=I$,
\[
 Z_{K+1}=B_KZ_K=\Up(-X_0^{P_{K+1}})B^{\mathrm r}_K\Up(X_0^{P_K})\Up(-X_0^{P_K})Z^{\mathrm r}_K\Up(X_0)
 =\Up(-X_0^{P_{K+1}})Z^{\mathrm r}_{K+1}\Up(X_0).
\]
For the column form, $\Lo(-X_1^{P_{K+1}})\Lo(X_1^{P_{K+1}})=I$ and
$\Lo(-X_1^{P_{K+1}})\Lo(X_1^{P_K})=\Lo(D^1_K)$ give $B_K=\Lo(-X_1^{P_{K+1}})B^{\mathrm c}_K\Lo(X_1^{P_K})$,
and the same induction applies with no hypothesis.

(ii) Since $\Up(X_0^{P_k})\Up(-X_0^{P_k})=I$,
$B^{\mathrm r}_k=I+\Up(X_0^{P_k})\,E_{10}D^1_kx\,\Up(-X_0^{P_k})$. In direction $(2h,0,1)$ the element
$\pm X_0^{P_k}$ is $P_k$-bounded, so both outer factors are $hP_k$-bounded, and $D^1_k$ is
$-2hP_k$-bounded, since $X_1^{P_{k+1}}$ is $-2hP_{k+1}$-bounded and $P_k\le P_{k+1}$. The product is
$(hP_k-2hP_k+hP_k)$-bounded, that is $0$-bounded. Likewise
$B^{\mathrm c}_k=I+\Lo(X_1^{P_{k+1}})\,E_{01}(D^0_k)^hx\,\Lo(-X_1^{P_{k+1}})$. In direction $(2h,1,0)$
the outer factors are $P_{k+1}$-bounded and $(D^0_k)^h$ is $-2h^2P_k$-bounded, and
$2P_{k+1}-2h^2P_k=0$ because $h^2=q$. A product of $0$-bounded factors is $0$-bounded.

(iii) In $F$ we have $t^{P_k}=t$, so additivity of the $P_k$-th power gives
$\sigma_i^t(X_i^{P_k})=X_i^{P_k}+t$, while $\sigma_i^t$ fixes every power of $X_j$, $j\ne i$. Hence
$\sigma_1^t(B^{\mathrm c}_k)=\Lo(X_1^{P_{k+1}}+t)\Up(D^0_k)\Lo(-X_1^{P_{k+1}}-t)=\Lo(t)B^{\mathrm c}_k\Lo(-t)$.
In the product the inner factors $\Lo(-t)\Lo(t)$ cancel, so
$\sigma_1^t(Z^{\mathrm c}_K)=\Lo(t)Z^{\mathrm c}_K\Lo(-t)$, and $\Lo(-t)\Lo(X_1+t)=\Lo(X_1)$. With
additivity of the $h$-th power the same computation gives
$\sigma_0^t(Z^{\mathrm r}_K)=\Up(t)Z^{\mathrm r}_K\Up(-t)$ and $\Up(-t)\Up(X_0+t)=\Up(X_0)$.

(iv) At $X_0=X_1=0$ every $D^0_k$ and $D^1_k$ becomes $0$, so each $B_k$ becomes $\Up(0)\Lo(0)=I$.

(v) By (i), $Z_K=\Up(-X_0^{P_K})W$ with $W=Z^{\mathrm r}_K\Up(X_0)$, and
$\Up(-X_0^{P_K})=I+E_{01}(-1)^hX_0^{P_Kh}x$. Hence $W-Z_K=-E_{01}(-1)^hX_0^{P_Kh}xW$, every
coefficient of every entry of which is a multiple of $X_0^{P_Kh}\in J_P$. For the column form
$W'-Z_K=E_{10}X_1^{P_K}xW'$ with $W'=Z^{\mathrm c}_K\Lo(X_1)$ and $X_1^{P_K}\in J_P$.

\emph{Step 3 (one indicator).} For every $\delta\in\Gam$ there is $f_\delta\colon\Gam\to F$ such that
$t\mapsto f_\delta(g\Up(t))$ and $t\mapsto f_\delta(g\Lo(t))$ lie in $\RS_{2h}(F)$ for every $g\in\Gam$,
and $f_\delta(\delta')=\ind{\delta'=\delta}$ for every $\delta'\in\Gam$ with $\lev(\delta')=0$.

Let $I_m=\{0,1\}^2\times\nset m$, so $\card{I_m}=4m$. For a matrix $M$ over $\Tr mR$ let
$\gamma(M)\in R^{I_m}$ have entries $\gamma(M)_{(a,b,k)}=\coef_k(M_{ab})$; $\gamma$ is injective on
matrices over $\Tr mF$ and commutes with ring maps. For $g\in\Gam$ let $\tilde g$ be its matrix with
coefficients viewed as constants of $A$; then $\widetilde{gg'}=\tilde g\tilde{g'}$,
$\widetilde{\Up(t)}=\Up(t)$, $\widetilde{\Lo(t)}=\Lo(t)$, $\sigma_i^t(\tilde g)=\tilde g$, and the value of
$\tilde g$ at $0$ is $g$. For $\varepsilon\in F^{I_m}$ and $c\in A^{I_m}$ put
\[
 \chi_\varepsilon(c)=\prod_{\kappa\in I_m}\bigl(1-(c_\kappa-\varepsilon_\kappa)^{q-1}\bigr)\in A .
\]
Since $y^{q-1}=1$ for $y\ne0$ and $0^{q-1}=0$ in $F$, the value of $\chi_\varepsilon(c)$ at $(u,v)$ is
$1$ if $c_\kappa(u,v)=\varepsilon_\kappa$ for all $\kappa$ and $0$ otherwise. Moreover
$\sigma_i^t\chi_\varepsilon(c)=\chi_\varepsilon(\sigma_i^tc)$, $\chi_\varepsilon(c)-\chi_\varepsilon(c')\in J$
whenever all $c_\kappa-c'_\kappa$ lie in an ideal $J$ (reduce modulo $J$), and if all $c_\kappa$ are
$(d,i,j,\beta)$-bounded with $\beta\ge0$, then $\chi_\varepsilon(c)$ is $4m(q-1)\beta$-bounded. Let
$N'=4m(q-1)h$, $K=N'+1$, $P=P_K$ and
\[
 f_\delta(g)=\Bigl(\trunc P\chi_{\gamma(\delta)}\bigl(\gamma(\tilde gZ_K)\bigr)\Bigr)\bigl(-\lev(g)_1,-\lev(g)_2\bigr).
\]
As $q\ge2$, $P>0$ and $N'<P$; also $t^P=t$ on $F$, the $P$-th power is additive on $A$ by
$(\mathrm{Frob}_h)$ with $k=K$, and $P\le P_Kh$.

Values on the kernel: if $\lev(\delta')=0$, the evaluation is at $(0,0)$, which reads the constant
coefficient; as $P>0$, truncation keeps it. So $f_\delta(\delta')$ is $1$ if
$\gamma\bigl((\tilde\delta'Z_K)(0,0)\bigr)=\gamma(\delta)$ and $0$ otherwise. By Step 2(iv),
$(\tilde\delta'Z_K)(0,0)=\delta'$, and $\gamma(\delta')=\gamma(\delta)$ if and only if $\delta'=\delta$.

Rows: suppose first $\lev(g)_1=0$. As $\lev$ is additive and $\lev(\Up(t))=((t^h)^h,0)$
(\cref{sec:tanner}), $\lev(g\Up(t))=(t,\lev(g)_2)$. Let $W=Z^{\mathrm r}_K\Up(X_0)$ and
$\Phi=\chi_{\gamma(\delta)}(\gamma(\tilde gW))$. By Step 2(iii),
$\sigma_0^t(\tilde gW)=\tilde g\Up(t)W=\widetilde{g\Up(t)}W$, so
$\sigma_0^t\Phi=\chi_{\gamma(\delta)}(\gamma(\widetilde{g\Up(t)}W))$. By Step 2(v) every coordinate of
$\widetilde{g\Up(t)}W-\widetilde{g\Up(t)}Z_K$ lies in $J_P$, hence so does the difference of the two
indicators, and truncation does not see it. Therefore $f_\delta(g\Up(t))$ is the value of
$\trunc P(\sigma_0^t\Phi)$ at $X_0=-t$, $X_1=-\lev(g)_2$. In direction $(2h,0,1)$, $\tilde g$ is
$0$-bounded, $Z^{\mathrm r}_K$ is $0$-bounded by Step 2(ii) and $\Up(X_0)$ is $h$-bounded, so $\Phi$ is
$N'$-bounded, and Step 1 with $d=2h$ and $\beta=N'<P$ gives $t\mapsto f_\delta(g\Up(t))$ in
$\RS_{2h}(F)$. For general $g$ let $s=\lev(g)_1$ and $g'=g\Up(-s)$. Then $\lev(g')_1=s+((-s)^h)^h=0$
and $\Up(-s)\Up(s+t)=\Up(t)$, so $t\mapsto f_\delta(g\Up(t))=f_\delta(g'\Up(s+t))$ lies in
$\RS_{2h}(F)$ by translation invariance.

Columns: the same argument with $\lev(g\Lo(t))=(\lev(g)_1,t)$ when $\lev(g)_2=0$,
$W'=Z^{\mathrm c}_K\Lo(X_1)$, $\sigma_1^t$, direction $(2h,1,0)$, in which $\Lo(X_1)$ is $1$-bounded and
$\Phi$ is $4m(q-1)$-bounded with $4m(q-1)\le N'<P$, the evaluation at $X_1=-t$, $X_0=-\lev(g)_1$, and
$g'=g\Lo(-\lev(g)_2)$.

\emph{Step 4 (prescribed values).} Given $\alpha$, put $f=\sum_{\delta\in\Kr}\alpha(\delta)f_\delta$. As
$\RS_{2h}(F)$ is a subspace, $f$ has both degree properties, and $f(\delta)=\alpha(\delta)$ for
$\delta\in\Kr$ by Step 3.
\end{proof}

\begin{proposition}\label{prop:tanner-certificate}
Let $F$ be a finite field with $q$ elements, $m>1$ and $h\in\N$. If $h$ satisfies $(\mathrm{Frob}_h)$
and $4h<q-1$, then the Tanner network $\tann=N(F,m,h)$ certifies $(F,1,1)$.
\end{proposition}

\begin{proof}
For $g\in\Gam$ let $e^{\mathrm r}(g)$ be the source edge of $g$ if $\lev(g)=0$ and the edge $g$
otherwise, and $e^{\mathrm c}(g)$ the sink edge of $g$ if $\lev(g)=0$ and the edge $g$ otherwise; both
carry the element $g$, $e^{\mathrm r}(g)$ is incident with $g\RowG$ and $e^{\mathrm c}(g)$ with
$g\ColG$. Fix a representative $\bar r$ of every coset $r$. There is one slot per edge, and the checks
are: at a row vertex $r$, $\view_r(x,a,c)$ is accepted if
$t\mapsto x_{e^{\mathrm r}(\bar r\Up(t))}\in\RS_{2h}(F)$; at a column vertex $r'$, if
$t\mapsto x_{e^{\mathrm c}(\bar r'\Lo(t))}\in\RS_{2h}(F)$; at the source of $\delta\in\Kr$, if the symbol
of the source edge of $\delta$ equals $a_{\delta,0}$; at the sink of $\delta$, if the symbol of the sink
edge of $\delta$ equals $c_{\delta,0}$. These are linear subspaces of the views.

Completeness: given $a$, let $f$ be the function of \cref{thm:interpolation} with
$\alpha(\delta)=a_{\delta,0}$. The assignment $x_e=f(g_e)$, with $g_e$ the element of $e$, passes the
row and column checks, and both terminal checks of $\delta$ read $f(\delta)=a_{\delta,0}$.

Soundness: let $\view_v(x,a,c)$ be accepted at every $v$, and put $\phi(g)=x_{e^{\mathrm r}(g)}$ and
$\psi(g)=x_{e^{\mathrm c}(g)}$. For $g\in\Gam$, as $\RowG=\{\Up(t):t\in F\}$ (\cref{sec:tanner}), there
is $t_0$ with $\overline{g\RowG}\,\Up(t_0)=g$, so $t\mapsto\phi(g\Up(t))=\phi(\overline{g\RowG}\,\Up(t_0+t))$
lies in $\RS_{2h}(F)$ by the check at $g\RowG$ and translation invariance; likewise
$t\mapsto\psi(g\Lo(t))\in\RS_{2h}(F)$. Fix $\delta_0\in\Kr$ and let $f$ be the function of
\cref{thm:interpolation} with $\alpha(\delta)=\ind{\delta=\delta_0}$. The maps $t\mapsto\Up(t)$ and
$t\mapsto\Lo(t)$ are injective with images $\RowG$ and $\ColG$ (\cref{sec:tanner}), and $2\cdot2h<q-1$,
so the orthogonality of codes on cosets gives
\[
 \sum_{g\in\Gam}\phi(g)f(g)=0=\sum_{g\in\Gam}\psi(g)f(g),\qquad\text{hence}\qquad
 \sum_{g\in\Gam}\bigl(\phi(g)-\psi(g)\bigr)f(g)=0 .
\]
If $\lev(g)\ne0$, then $e^{\mathrm r}(g)=e^{\mathrm c}(g)$ and $\phi(g)=\psi(g)$. If $\lev(g)=0$ and
$g\ne\delta_0$, then $f(g)=0$. The sum is therefore $\phi(\delta_0)-\psi(\delta_0)$, and the terminal
checks give $\phi(\delta_0)=a_{\delta_0,0}$ and $\psi(\delta_0)=c_{\delta_0,0}$. Hence
$c_{\delta_0,0}=a_{\delta_0,0}$ for every session $\delta_0$, that is $c=a$.
\end{proof}

%% file: sections/girth.tex

This section turns a linear certificate into a matrix circulation on $\aug N$ and bounds its rate in
characteristic zero by the cycle lengths of $\aug N$. The functional measuring one wrong output, a
claim minus its input, splits into contributions of the vertices, and a slot, seen by its two ends
only, enters them with opposite signs. \Cref{thm:weighted-girth} and \cref{cor:girth} give the upper
bounds on $\certrate KN$ in \cref{sec:example,sec:rates}.

\begin{definition}\label{def:circulation}
Let $V$ and $A$ be finite sets, $\varepsilon\colon A\to V\times V$, $R$ a commutative ring and $J$ a
finite set.
\begin{enumerate}[label=(\alph*)]
\item For $M\colon A\to R^{J\times J}$ and $v\in V$ the \emph{divergence} is
$\dvg_M(v)=\sum_{a:\varepsilon(a)_2=v}M(a)-\sum_{a:\varepsilon(a)_1=v}M(a)$, and $M$ is a
\emph{circulation} of $\varepsilon$ if $\dvg_M(v)=0$ for every $v$. For a network $N$, a
circulation of $\aug N$ is a circulation of the map $\aug N$ of \cref{def:network}.
\item Let $N$ be a network, $\owner\colon J\to S$, $T\in\N$, $\edge\colon\nset T\to E$,
$\sigma\colon\nset T\to R$ and $Y,X\in R^{\nset T\times J}$. The \emph{flow family}
$m=m_{\owner,\edge,\sigma}(Y,X)\colon E\sqcup S\to R^{J\times J}$ is
\[
m(e)=-Y^{\top}\diag\bigl(t\mapsto\ind{\edge t=e}\,\sigma_t\bigr)X\quad(e\in E),\qquad
m(s)=\diag\bigl(j\mapsto\ind{\owner j=s}\bigr)\quad(s\in S).
\]
For $\varphi\colon\nset T\to\{\mathrm{true},\mathrm{false}\}$ the \emph{orientation sign}
$\sigma^R_\varphi\colon\nset T\to R$ is $1$ where $\varphi$ is true and $-1$ elsewhere.
\end{enumerate}
\end{definition}

The $(j,j')$ entry of the divergence of $m\colon E\sqcup S\to R^{J\times J}$ on $\aug N$ at $v$ is
\begin{equation*}\tag{$\ast$}
\sum_{e\in E}\bigl(\ind{e_2=v}-\ind{e_1=v}\bigr)m(e)_{jj'}
+\sum_{s\in S}\bigl(\ind{\snk s=v}-\ind{\src s=v}\bigr)m(s)_{jj'},
\end{equation*}
and for the flow family with $\sigma\equiv1$ the second sum equals
$\ind{j=j'}\bigl(\ind{\snk(\owner j)=v}-\ind{\src(\owner j)=v}\bigr)$. For $n\in\N$ let
$T_n=\card{\Slot_n}$, let $\mathrm{slot}\colon\nset{T_n}\to\Slot_n$ be the bijection given by a fixed enumeration of
$\Slot_n$ and write $e(t)$ for the
edge of $\mathrm{slot}(t)$.

\begin{proposition}\label{prop:matrix-characterization}
Let $N$ be a network, $K$ a field and $k,n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $N$ certifies $(K,k,n)$ if and only if there is
$M\colon E\to K^{(S\times\nset k)\times(S\times\nset k)}$ with $\rank M(e)\le\cp(e)n$ for every $e\in E$
such that the family on $E\sqcup S$ that is $M$ on $E$ and $s\mapsto\diag(j\mapsto\ind{j_1=s})$ on $S$ is
a circulation of $\aug N$.
\item For every linear certificate over $K$ with parameters $(k,n)$ there are
$Y,X\in K^{\nset{T_n}\times(S\times\nset k)}$ such that the flow family $m_{\owner,\edge,\sigma}(Y,X)$
with $\owner(j)=j_1$, $\edge(t)=e(t)$ and $\sigma=\sigma^K_\varphi$ for $\varphi\equiv\mathrm{true}$ is a
circulation of $\aug N$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Omega=\Slot_n\sqcup(S\times\nset k)\sqcup(S\times\nset k)$, write $\omega^{\mathrm{in}}_j$ and
$\omega^{\mathrm{out}}_j$ for $j\in S\times\nset k$ in the first and the second copy, $\mathbf e_\omega$
for the unit vector at $\omega$, and read $w\in K^\Omega$ as a triple $(x,a,c)$, so that $\view_v(w)$ is
its restriction to the coordinates visible at $v$.

(b) For a certificate $(\Chk_v)$ let $L_v=\{w:\view_v(w)\in\Chk_v\}$. Fix $j$ and let
$\delta_j(w)=w(\omega^{\mathrm{out}}_j)-w(\omega^{\mathrm{in}}_j)$. By soundness $\delta_j$ vanishes on
$\bigcap_vL_v$; in finite dimension its annihilator is the sum of those of the $L_v$, so
$\delta_j=\sum_v\mu^{(j)}_v$ with $\mu^{(j)}_v$ vanishing on $L_v$. A unit vector $\mathbf e_\omega$ with
$\omega$ not visible at $v$ lies in $L_v$, so $\mu^{(j)}_v(\mathbf e_\omega)=0$. For a slot $s$ of $e$
this leaves $v\in\{e_1,e_2\}$, and $\delta_j(\mathbf e_s)=0$ gives (also for a loop)
\begin{equation*}\tag{$\ast\ast$}
\mu^{(j)}_v(\mathbf e_s)=\bigl(\ind{e_1=v}-\ind{e_2=v}\bigr)\mu^{(j)}_{e_1}(\mathbf e_s)\qquad(v\in V);
\end{equation*}
likewise $\mu^{(j)}_v(\mathbf e_{\omega^{\mathrm{in}}_{j'}})=-\ind{\src j'_1=v\text{ and }j'=j}$ and
$\mu^{(j)}_v(\mathbf e_{\omega^{\mathrm{out}}_{j'}})=\ind{\snk j'_1=v\text{ and }j'=j}$. By completeness
choose $x^{(j')}$ with $(x^{(j')},\mathbf e_{j'},\mathbf e_{j'})\in\bigcap_vL_v$, and put
$Y_{tj}=\mu^{(j)}_{e(t)_1}(\mathbf e_{\mathrm{slot}(t)})$ and $X_{tj'}=x^{(j')}_{\mathrm{slot}(t)}$. By
$(\ast)$, $(\ast\ast)$ and the bijection $\mathrm{slot}$, the $(j,j')$ entry of the divergence at $v$ is
$\sum_sx^{(j')}_s\mu^{(j)}_v(\mathbf e_s)+\ind{j=j'}\bigl(\ind{\snk j_1=v}-\ind{\src j_1=v}\bigr)$.
Expanding $0=\mu^{(j)}_v(x^{(j')},\mathbf e_{j'},\mathbf e_{j'})$ in unit vectors shows that the first
term is $\ind{j=j'}\bigl(\ind{\src j_1=v}-\ind{\snk j_1=v}\bigr)$, so the two cancel.

(a) If $N$ certifies $(K,k,n)$, take $Y,X$ from (b) and $M(e)=-Y^\top D_eX$ with
$D_e=\diag(t\mapsto\ind{e(t)=e})$; the family is the flow family, and as exactly $\cp(e)n$ indices $t$
have $e(t)=e$, $\rank M(e)\le\rank D_e=\cp(e)n$. Conversely, a matrix of rank at most $r$ factors
through $K^r$, so $M(e)=B_eA_e$ with $B_e\in K^{(S\times\nset k)\times\nset{\cp(e)n}}$ and
$A_e\in K^{\nset{\cp(e)n}\times(S\times\nset k)}$. With $\iota_v(e)=\ind{e_2=v}-\ind{e_1=v}$ let
\[
\Phi_v(x,a,c)_j=\sum_{e\in E}\sum_{r\in\nset{\cp(e)n}}\iota_v(e)(B_e)_{jr}\,x_{(e,r)}
-\ind{\src j_1=v}\,a_j+\ind{\snk j_1=v}\,c_j ,
\]
a linear map in the coordinates visible at $v$, and let $\Chk_v$ be the image of $\ker\Phi_v$ under
$\view_v$; then $\view_v(w)\in\Chk_v$ exactly when $\Phi_v(w)=0$. Given $a$, the assignment
$x_{(e,r)}=\sum_{j'}(A_e)_{rj'}a_{j'}$ gives
$\Phi_v(x,a,a)_j=\sum_{j'}\bigl(\sum_e\iota_v(e)M(e)_{jj'}+\ind{j=j'}(\ind{\snk j_1=v}-\ind{\src j_1=v})\bigr)a_{j'}=0$
by the circulation condition, which is completeness. If $\Phi_v(x,a,c)=0$ for every $v$, summing over
$v$ cancels the slot terms, as $\sum_v\iota_v(e)=0$ also for a loop, and leaves $c_j-a_j=0$.
\end{proof}

Parts (i), (ii) and the rank bounds of (iii) of the following lemma are Theorem~6.4, Lemma~5.3 and
Theorem~5.2(b) of \cite{Li2026Girth}. In (ii), $Y'$ and $X'$ are the images of $Y$ and $X$ under a ring
homomorphism $B\to\C$, where $B\subseteq K$ is the $\Q$-algebra generated by the entries of $Y$ and
$X$; it comes from a maximal ideal of $B$, whose residue field is a finite extension of $\Q$ by
Zariski's lemma and embeds into $\C$.

\begin{lemma}\label{lem:matrix-facts}
\begin{enumerate}[label=(\roman*)]
\item Let $V$ and $A$ be finite sets, $\varepsilon\colon A\to V\times V$ and $l,\gamma\colon A\to\R$
with $l(a)>0$ and $\gamma(a)>0$ for every $a$, such that $\gamma(c_i)\le\sum_{i'}l(c_{i'})$ for every
cycle $(c,v)$ of $\varepsilon$ of any length and every index $i$. Let $J$ be a finite set,
$M\colon A\to\C^{J\times J}$ a circulation of $\varepsilon$, $A_0\subseteq A$ and $d\colon J\to\R$ with
$d_j>0$ for every $j$ and $\sum_{a\in A_0}l(a)M(a)=\diag(d)$. Then
$\card J\le\sum_{a\in A}\frac{l(a)}{\gamma(a)}\rank M(a)$.
\item Let $N$ be a network, $K$ a field of characteristic zero, $J$ a finite set, $\owner\colon J\to S$,
$T\in\N$, $\edge\colon\nset T\to E$, $\varphi\colon\nset T\to\{\mathrm{true},\mathrm{false}\}$ and
$Y,X\in K^{\nset T\times J}$. If $m_{\owner,\edge,\sigma^K_\varphi}(Y,X)$ is a circulation of $\aug N$,
then there are $Y',X'\in\C^{\nset T\times J}$ such that $m_{\owner,\edge,\sigma^\C_\varphi}(Y',X')$ is a
circulation of $\aug N$.
\item Let $N$, $J$, $\owner$, $T$, $\edge$ be as in (ii), $\sigma\in\C^{\nset T}$ and
$Y,X\in\C^{\nset T\times J}$, and $m=m_{\owner,\edge,\sigma}(Y,X)$. Then
$\rank m(e)\le\card{\{t:\edge t=e\}}$ for $e\in E$ and $\rank m(s)=\card{\{j:\owner j=s\}}$ for
$s\in S$. Moreover, for $k,n\in\N$, $\card{\{t\in\nset{T_n}:e(t)=e\}}=\cp(e)n$ and
$\card{\{j\in S\times\nset k:j_1=s\}}=k$.
\end{enumerate}
\end{lemma}

The weighted girth bound for linear codes \cite[Theorem~1.2]{Li2026Girth} is the direct predecessor
of \cref{thm:weighted-girth}.

\begin{theorem}\label{thm:weighted-girth}
Let $N$ be a network, $K$ a field of characteristic zero and $k,n\in\N$ such that $N$ certifies
$(K,k,n)$. Let $l,\gamma\colon E\sqcup S\to\R$ with $l(a)>0$ and $\gamma(a)>0$ for every $a$, such that
$\gamma(c_i)\le\sum_{i'}l(c_{i'})$ for every cycle $(c,v)$ of $\aug N$ of any length and every index
$i$. Then
\[
k\,\card S\le\sum_{e\in E}\frac{l(e)\,\cp(e)\,n}{\gamma(e)}+\sum_{s\in S}\frac{l(s)\,k}{\gamma(s)}.
\]
\end{theorem}

\begin{proof}
Take $Y,X$ from \cref{prop:matrix-characterization}(b) and $Y',X'$ over $\C$ from
\cref{lem:matrix-facts}(ii) with $\varphi\equiv\mathrm{true}$, so that
$m=m_{\owner,\edge,\sigma^\C_\varphi}(Y',X')$, with $\owner(j)=j_1$ and $\edge(t)=e(t)$, is a circulation
of $\aug N$. With $A_0=S$,
$\sum_{s\in S}l(s)\,m(s)=\diag\bigl(j\mapsto l(j_1)\bigr)$ has positive diagonal, and
\cref{lem:matrix-facts}(i) for $A=E\sqcup S$, $\varepsilon$ the map of $\aug N$ and $J=S\times\nset k$
gives
\[
k\,\card S=\card{S\times\nset k}\le\sum_{e\in E}\frac{l(e)}{\gamma(e)}\rank m(e)+\sum_{s\in S}\frac{l(s)}{\gamma(s)}\rank m(s).
\]
By \cref{lem:matrix-facts}(iii), $\rank m(e)\le\cp(e)n$ and $\rank m(s)=k$.
\end{proof}

\begin{corollary}\label{cor:girth}
Let $N$ be a network, $K$ a field of characteristic zero and $k,n\in\N$ such that $N$ certifies
$(K,k,n)$, and let $g\in\N$ be such that $\aug N$ has girth at least $g$. Then
\[
(g\tm1)\,k\,\card S\le n\sum_{e\in E}\cp(e).
\]
\end{corollary}

\begin{proof}
For $g\le1$ the left-hand side is $0$; for $g\ge2$, \cref{thm:weighted-girth} with $l\equiv1$ and
$\gamma\equiv g$ gives, after multiplication by $g$, $gk\card S\le n\sum_e\cp(e)+k\card S$.
\end{proof}

The bound is attained. For $g\ge2$ let $N$ have $V=\nset g$, the $g-1$ edges $(e,e+1)$ of capacity
one and one session from $0$ to $g-1$. For every field $K$ of characteristic zero, $N$ certifies
$(K,1,1)$ by routing along the path, every cycle of $\aug N$ has length at least $g$, both sides of
\cref{cor:girth} with $k=n=1$ equal $g-1$, and $\certrate KN=1$.

%% file: sections/compare.tex
This section proves \cref{thm:comparison}(a). Two accepted assignments agreeing on the crossing
slots of a vertex set $A$ can be spliced along the cut; in the linear case, subtracting them reduces
this to splicing an assignment whose crossing slots already vanish with the zero assignment, and this
bounds $k\sep(A)$ by $n\cut(A)$ (\cref{lem:cut-bound}).

For realisations of linear codes on connected graphs, Kashyap states an edge-cut bound on the
dimensions of the edge state spaces \cite[Theorem~4.1, p.~9]{Kashyap2009}; he credits the
observation to Wiberg, Loeliger and Koetter and the version he states to Forney's Corollary~4.4.
\Cref{lem:cut-bound} is the bound of this kind for certificates, over arbitrary fields.

\begin{lemma}\label{lem:cut-bound}
Let $N$ be a network, $F$ a field and $k,n\in\N$ such that $N$ certifies $(F,k,n)$. Then
$k\sep(A)\le n\cut(A)$ for every $A\subseteq V$.
\end{lemma}

\begin{proof}
Call $(x,a,c)$ \emph{accepted} if $\view_v(x,a,c)\in\Chk_v$ for every $v$. Let $J\subseteq
S\times\nset k$ be the coordinates of the sessions separated by $A$ and $D\subseteq\Slot_n$ the slots
of the edges crossing $A$, so $\card J=k\sep(A)$ and $\card D=n\cut(A)$. On the space $W$ of pairs
$(x,a)$ with $(x,a,a)$ accepted and $a$ supported on $J$ let $\pi(x,a)=a|_J$ and $\chi(x,a)=x|_D$;
$\pi$ is onto by completeness. If $(x,a)\in\ker\chi$, splice $(x,a,a)$ with the zero assignment along
$A$: keep $x$ on the edges inside $A$, $a_{i,\tau}$ as input if $\src i\in A$ and as output if
$\snk i\in A$, and put $0$ elsewhere. Views at vertices of $A$ are unchanged, since their crossing
slots vanish, and views outside $A$ are zero, so soundness makes inputs equal outputs; for
$(i,\tau)\in J$ one of them is $a_{i,\tau}$ and the other $0$. Hence $\ker\chi\subseteq\ker\pi$, and
rank--nullity gives $\card J=\dim W-\dim\ker\pi\le\dim W-\dim\ker\chi\le\card D$.
\end{proof}

Linial, London and Rabinovich embed a finite metric into $\ell_1$ with distortion $O(\log\card Y)$ on
a designated subset $Y$ \cite[Corollary~3.4]{LinialLondonRabinovich1995} and obtain a cut whose ratio
of capacity to demand is at most $O(\log k)$ times the maximum concurrent flow for $k$ demands
\cite[Theorem~4.1]{LinialLondonRabinovich1995}; Aumann and Rabani \cite{AumannRabani1998} prove the
same $O(\log k)$ bound independently. Cao \cite[Proposition~D.1]{Cao2026} states the bound
$\Phi\le20(1+\cl{\log_2t})R_{\mathrm{flow}}$ on the sparsity for unit demands on a connected graph
with unit capacities and $t$ distinct terminals.

\begin{proposition}\label{prop:flow-cut-gap}
Let $N$ be a network and $r\ge0$ a real number such that no multicommodity flow of rate $r$ exists.
Then some $A\subseteq V$ satisfies $\cut(A)<20\bigl(\fl{\log_2t(N)}+1\bigr)\,r\sep(A)$.
\end{proposition}

\begin{proof}
Write $t=t(N)$. \emph{Step 1 (dual).} A flow of rate $r$ is a nonnegative combination, equal to the
vector $z$ with entries $r(\ind{v=\src i}-\ind{v=\snk i})$ at $(i,v)\in S\times V$ and $\cp(e)$ at
$e\in E$, of the unit vectors at $e$ (slack) and the vectors $g_{i,e,b}$ with entries
$\pm(\ind{e_1=v}-\ind{e_2=v})$ at $(i,v)$ and $1$ at $e$. A finitely generated cone is closed (rewrite
a combination on an independent subfamily), so some linear functional is $\ge0$ on the generators
and $<0$ at $z$. Its values $\ell(e)$ and $\varphi_i(v)$ at unit vectors satisfy $\ell\ge0$,
$\abs{\varphi_i(e_1)-\varphi_i(e_2)}\le\ell(e)$ and
$\sum_e\cp(e)\ell(e)<r\sum_i(\varphi_i(\snk i)-\varphi_i(\src i))$. So $S\ne\emptyset$, and as $r\ge0$
the pseudometric $d(x,y)=\max_i\abs{\varphi_i(x)-\varphi_i(y)}$ has
$D:=\sum_e\cp(e)d(e_1,e_2)<rR$, $R:=\sum_id(\src i,\snk i)$.

\emph{Step 2 (one scale).} Let $T=\term(N)$, $Q=\fl{\log_2t}+1$, $p_k=2^{-(k+2)}$,
$\Ex{p}{g}=\sum_{A\subseteq T}p^{\card A}(1-p)^{t-\card A}g(A)$, and $d(A,v)=\min_{a\in A}d(v,a)$,
$d(\emptyset,v)=0$, which is $1$-Lipschitz in $v$. Let $d(z,z')=2\rho$, $s<r'\le\rho$, and let
$B_1=\{w\in T:d(z,w)<r'\}$ have fewer than $2^{k+1}$ points and $B_2=\{w\in T:d(z',w)\le s\}$ at least
$2^k$. Then $B_1\cap B_2=\emptyset$, as $r'+s<2\rho$. On the event $A\cap B_1=\emptyset\ne A\cap B_2$,
$\abs{d(A,z)-d(A,z')}\ge r'-s$, and its mass is
$(1-p_k)^{\card{B_1}}(1-(1-p_k)^{\card{B_2}})\ge\frac12\cdot\frac15$ by $(1-p_k)^{\card{B_1}}\ge1-2^{k+1}p_k$
and $(1-p_k)^{2^k}(1+2^kp_k)\le1$. So $(r'-s)/10\le\Ex{p_k}{\abs{d(A,z)-d(A,z')}}$.

\emph{Step 3 (telescoping).} Fix $x,y\in T$ and $\rho=d(x,y)/2$. Let $\rad(z,i)$ be the least
$d(z,w)$, $w\in T$, whose closed ball about $z$ contains at least $2^i$ points of $T$, or $\rho$ if there
is none; the open ball of radius $\rad(z,i)$ has fewer than $2^i$ points. Let
$\varrho(i)=\min(\rho,\max(\rad(x,i),\rad(y,i)))$. If $\varrho(k)<\varrho(k+1)$, Step 2 with
$r'=\varrho(k+1)$, $s=\varrho(k)$, $z$ the point of larger radius at level $k+1$ and $z'$ the other
(both radii at level $k$ are below $\rho$, so both closed balls of radius $\varrho(k)$ have at least
$2^k$ points) gives $\varrho(k+1)-\varrho(k)\le10\,\Ex{p_k}{\abs{d(A,x)-d(A,y)}}$, which holds
trivially otherwise. As $\varrho(0)\le0$ and $\varrho(Q)=\rho$ ($t<2^Q$), summing gives
$d(x,y)/20\le\sum_{k<Q}\Ex{p_k}{\abs{d(A,x)-d(A,y)}}$.

\emph{Step 4 (threshold).} Let $X(A)=\sum_e\cp(e)\abs{d(A,e_1)-d(A,e_2)}\le D$,
$Y(A)=\sum_i\abs{d(A,\src i)-d(A,\snk i)}$ and $\kappa=20Q$. Step 3 for each session gives
$\sum_{k<Q}\Ex{p_k}{X-\kappa rY}\le Q(D-rR)<0$, so $X(A)<\kappa rY(A)$ for some $A$. If
$\kappa r\sep(B)\le\cut(B)$ for all $B$, induction on the number of values of $\psi=d(A,\cdot)$ gives
$\kappa rY(A)\le X(A)$: lowering the largest value $m$ to the next one $m'$ lowers the two sums by
$(m-m')\cut(B)$ and $(m-m')\sep(B)$, $B=\{\psi=m\}$, since
$\abs{a-b}=\abs{\min(a,m')-\min(b,m')}+(m-m')\ind{\text{exactly one of }a,b\text{ is }m}$. This
contradicts $X(A)<\kappa rY(A)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:comparison}(a)]
\emph{Step 1 (routing).} An arc is an edge with an orientation, $(e,\mathrm{true})$ from $e_1$ to $e_2$
and $(e,\mathrm{false})$ back. An arc walk from $s$ to $s'$ is a list of arcs, each starting where the
previous one ends, the first at $s$ and the last ending at $s'$ (the empty list is one from $s$ to
$s$), and its multiplicity map $\cnt_L$ satisfies $\out_{\cnt_L}=\ind{s=\cdot}-\ind{s'=\cdot}$ by
induction on $L$. By the standard path decomposition, a map $\varphi\ge0$ on arcs with
$\out_\varphi=r(\ind{s=\cdot}-\ind{s'=\cdot})$ (with $\out$ as in \cref{def:certificate}), $r\ge0$ and $s\ne s'$, dominates $\sum_jw_j\cnt_{L_j}$ for arc walks
$L_j$ from $s$ to $s'$ and weights $w_j>0$ of sum $r$: conservation summed over the vertices reached
from $s$ along arcs with $\varphi>0$ shows that $s'$ is reached, and subtracting $\mu\cnt_L$ along such
a walk $L$, with $\mu$ the largest value at most $r$ that keeps $\varphi$ nonnegative, either equals $r$,
and $(L,r)$ alone suffices, or empties an arc, and induction on the support applies to $\varphi-\mu\cnt_L$ and $r-\mu$. Rational approximation then gives the
first inequality, rate $0$ being trivial. Decompose each nonlocal $f_i$ of a flow of rate $r>0$ into
weighted walks, $P$ in all, and for an integer $M>0$ take $\fl{Mw}$ copies of each walk of weight $w$; a nonlocal session with
$P_i$ walks gets at least $\sum(Mw-1)=Mr-P_i\ge\fl{Mr}-P$ copies, so its $k=\fl{Mr}\tm P$ coordinates
can be routed along distinct copies. By the capacity constraint the routes use
distinct slots for $n=M$. Let $\Chk_v$ ask that consecutive slots of a route meeting at $v$ agree, that
the first slot of a route equal the input at its source and the last the output at its sink, and that
a local session output its input. This certificate is complete and sound, so
$\ofReal(r-(P+1)/M)\le k/M\le\certrate KN$ for every $M$.

\emph{Step 2 (the factor $\kap{t(N)}$).} As $\kap{t(N)}>0$ we may let $\flowrate N<\infty$. Let $N$
certify $(K,k,n)$ with $n>0$ and let $r>\flowrate N$. No flow of rate $r$ exists, and
\cref{prop:flow-cut-gap} gives $B$ with $\cut(B)<\kap{t(N)}r\sep(B)$, so $\sep(B)>0$, and
\cref{lem:cut-bound} gives $k\sep(B)<n\kap{t(N)}r\sep(B)$. Thus $k/n\le\kap{t(N)}\flowrate N$, which is
the second inequality. The third follows from the second and the first for $K'$.
\end{proof}

\paragraph{The cut sandwich.} Let $K$ be a field. If $\src i\ne\snk i$ for some session $i$, then
$\{\src i\}$ separates $i$, so the ratio $\cut(B)/\sep(B)$ over the sets $B\subseteq V$ with
$\sep(B)>0$ attains its minimum $\sigma$ at some $A$, and
\[
\flowrate N\le\certrate KN\le\ofReal(\sigma)\le\ofReal(\kap{t(N)})\,\flowrate N .
\]
The first inequality is \cref{thm:comparison}(a), and \cref{lem:cut-bound} gives $k/n\le\sigma$ for every
certificate with $n>0$; if $\flowrate N<\infty$ and $\sigma>\kap{t(N)}\flowrate N$, no flow of rate
$\sigma/\kap{t(N)}$ exists, and \cref{prop:flow-cut-gap} gives $B$ with $\cut(B)<\sigma\sep(B)$,
against the minimality of $\sigma$. If $N$ has leaf terminals and $\cp\equiv1$, then for every session
$i$ the set $\{\src i\}$ separates only $i$ and is crossed by at most one unit of capacity, so
$\certrate KN\le1$ as soon as $S\ne\emptyset$; if moreover $N$ certifies $(K,1,1)$, then
$\certrate KN=1$. Both hold if $\flowrate N<\infty$, which forces $S\ne\emptyset$.

%% file: sections/rates.tex

This section turns the Tanner networks of \cref{sec:tanner}, which carry the scalar certificate of
\cref{prop:tanner-certificate}, into the networks of \cref{thm:separation,thm:comparison,thm:distortion}.
We pass to one component of the underlying graph, chosen by averaging the number of edges per session;
by \cref{lem:cut-bound} a certificate carrying a positive message lets no session cross between
components. The rates of the component are then bounded through its augmented girth.

A path joining the terminals of a session closes through the session to a cycle of $\aug N$, so in a
network of large augmented girth (\cref{def:network}) sessions are long.

\begin{proposition}\label{prop:girth-rates}
Let $N$ be a network and $g\in\N$ such that $\aug N$ has girth at least $g$.
\begin{enumerate}[label=(\alph*)]
\item \begin{enumerate}[label=(\roman*)]
\item Let $x_0,\dots,x_L$ be a path in $\ug N$ and $z\in E\sqcup S$ with ends $(x_L,x_0)$ or
$(x_0,x_L)$ in $\aug N$ such that, if $z\in E$, $\Ends(z)\notin\{(x_k,x_{k+1}),(x_{k+1},x_k)\}$ for
all $k<L$. Then $g\le L+1$.
\item For $i\in S$ and every walk of length $\ell$ from $\src i$ to $\snk i$ in $\ug N$, $g\le\ell+1$.
\item Every cycle of the simple graph $\ug N$ has length at least $g$.
\item If $\ug N$ is connected, then $g\le\dist(\src i,\snk i)+1$ and $g\le\card V$ for every $i\in S$.
\end{enumerate}
\item If $g\ge2$, $\card S>0$ and $K$ is a field of characteristic zero, then $\flowrate N$ and
$\certrate KN$ are at most $\ofReal\bigl(\sum_{e\in E}\cp(e)/((g-1)\card S)\bigr)$.
\item If $N$ certifies $(K,k,n)$ for a field $K$ and some $k>0$, then $\snk i$ is reachable from
$\src i$ in $\ug N$ for every $i\in S$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) In (i), edges $e_k$ with ends $\{x_k,x_{k+1}\}$ closed by $z$ form a cycle of $\aug N$ of length
$L+1$, as the $x_k$ are distinct and $z\ne e_k$. (ii) is (i) with $z=i$ for the loop erasure of the walk,
(iii) is (i) for a cycle with one edge $\{u,w\}$ removed, closed by an edge of $N$ with ends $\{u,w\}$ (a step of the path with these ends would give the cycle length two),
and (iv) is (ii) for a shortest path, which has fewer than $\card V$ steps.

(b) A certificate with parameters $(k,n)$, $n>0$, satisfies $(g-1)k\card S\le n\sum_e\cp(e)$ by
\cref{cor:girth}; take suprema, and use $\flowrate N\le\certrate{\Q}N$ (\cref{thm:comparison}(a)).

(c) The set $A$ of vertices reachable from $\src i$ has $\cut(A)=0$, so \cref{lem:cut-bound} gives
$k\sep(A)\le0$; as $k>0$, $A$ separates no session, and $\snk i\in A$.
\end{proof}

The family is built from the Tanner networks $\tann=N(F,m,h)$ over one field $F$ chosen before $m$.

\begin{proposition}\label{prop:family}
Let $p$ be a prime and $c=\cl{\log_p5}$. There is a finite field $F$ of characteristic $p$ with
$\card F=p^{2c}$ such that for every $m\ge3$ there is a simple network $N$ with $\ug N$ connected,
$\cp(e)=1$ for every $e$, leaf terminals, $\degr v\le(p^c)^2$ for every $v$, $\card S>0$,
$\card E\le(\card F\cdot\card F+1)\card S$, $\card V\le4\card F^{4m}$ and $\aug N$ of girth at least
$m$, which certifies $(F,1,1)$.
\end{proposition}

\begin{proof}
Put $h=p^c\ge5$ and $F=\GF(p^{2c})$, so $\card F=h^2$. In characteristic $p$ the maps
$x\mapsto x^h$ and $x\mapsto x^{\card F^k}$ are additive and $(a^h)^h=a$ on $F$, which are the
hypotheses $(\mathrm{Frob}_h)$ of \cref{sec:interp}, and $2(2h)<\card F-1$ as $h^2\ge5h$.

Fix $m\ge3$. By \cref{prop:tanner-certificate,prop:tanner-counting}, $\tann$ certifies $(F,1,1)$,
$\card{E(\tann)}\le\lambda\card{S(\tann)}$ for $\lambda=\card F^2+1$, $V(\tann)\ne\emptyset$ and every
vertex lies on an edge. A component $C$ of $\ug\tann$ has $\cut(C)=0$, so by \cref{lem:cut-bound} with
$k=1$ it separates no session, and the edges and sessions of $\tann$ are partitioned among the
restrictions $\tann|_C$ (\cref{sec:defs}). Averaging over the components gives $C$ with
$0<\card{E(\tann|_C)}\le\lambda\card{S(\tann|_C)}$, and $N=\tann|_C$ is connected. Restriction keeps
the certificate, simplicity, leaf terminals and the bounds $\card F=h^2$ on degrees and
$4\card F^{4m}$ on vertices of \cref{prop:tanner-counting}, and a cycle of $\aug N$ is one of
$\aug\tann$, of length at least $m$ by \cref{prop:tanner-girth}.
\end{proof}

\Cref{prop:separation-explicit} prescribes the field $\GF(p^{2c})$, which is the field chosen in the
proof of \cref{prop:family}; its proof runs that proof with the level $m=j+3$. \Cref{thm:comparison}(b) instead
fixes a vertex budget $M$ and takes the largest level that fits into it.

\begin{proposition}\label{prop:separation-explicit}
Let $p$ be a prime, $c$ and $q$ as in the introduction, and $j\in\N$. There is a network $N$ that is simple, has connected underlying graph,
$\cp(e)=1$ for every $e$, leaf terminals, $\degr v\le q$ for every $v\in V$ and $j+3\le\card V$, that
certifies $(\GF(p^{2c}),1,1)$, and that satisfies
\[
\flowrate N\le\ofReal\Bigl(\frac{2(q^2+1)(3+4\log q)}{\log\card V}\Bigr),\qquad
\certrate KN\le\ofReal\Bigl(\frac{2(q^2+1)(3+4\log q)}{\log\card V}\Bigr)
\]
for every field $K$ of characteristic zero.
\end{proposition}

\begin{proof}
The proof of \cref{prop:family} with $F=\GF(p^{2c})$, $\card F=q$, and $m=j+3$ gives $N$. As $\card S>0$,
\cref{prop:girth-rates}(a)(iv) gives $m\le\card V$, and by \cref{prop:girth-rates}(b) with $g=m$ and
$\card E\le\lambda\card S$, $\lambda=q^2+1$, both rates are at most $\ofReal(\lambda/(m-1))$. It remains
that $0<\log\card V\le\log(4q^{4m})\le3+4m\log q\le2(m-1)(3+4\log q)$, the difference of the last two
being $6m-9+4(m-2)\log q\ge0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:separation}]
Take $C=2(q^2+1)(3+4\log q)$ and $N_j$ the network of \cref{prop:separation-explicit} for $j$.
\end{proof}

\begin{proof}[Proof of \cref{thm:comparison}(b)]
Part (a) is proved in \cref{sec:compare}. For $M\ge4q^{16}$ the level $m=\fl{\log_{q^4}\fl{M/4}}$
satisfies $m\ge4$ and $q^{4m}\le\fl{M/4}<q^{4(m+1)}$. The network of \cref{prop:family} at level $m$ has
$\card V\le4q^{4m}\le M$, and by \cref{prop:girth-rates}(b) both rates are at most
$\ofReal((q^2+1)/(m-1))$. It remains that $\log M\le2\log2+4(m+1)\log q\le8(m-1)\log q$, the last step
because $(4m-12)\log q\ge4\log2$ for $m\ge4$.
\end{proof}

By \cref{thm:comparison}(a) a network with a scalar certificate over a field $F$ satisfies
$1\le\certrate FN\le\ofReal(\kap{t(N)})\flowrate N$, so the constructions above need many terminals. The
next corollary compares the rates over all networks with a bounded number of terminals.

\begin{corollary}\label{cor:terminal-budgets}
Let $p$ be a prime, $c=\cl{\log_p5}$, $q=(p^c)^2$, $K$ a field of characteristic zero and $T\in\N$
with $T\ge4q^{16}$; for a network $N$ write $t(N)=\card{\term(N)}$. Let $\rho(N)=\flowrate N$ for every
network $N$, or $\rho(N)=\certrate KN$ for every network $N$. For each of the following classes of
networks, the supremum $\sigma\in\Rext$ of $\certrate{\GF(p^{2c})}N/\rho(N)$ over the networks $N$ of
the class with $0<\rho(N)<\infty$ satisfies
$\ofReal\bigl(\log T/(8(q^2+1)\log q)\bigr)\le\sigma\le\ofReal(\kap T)$:
\begin{enumerate}[label=(\alph*)]
\item the networks $N$ with $t(N)\le T$;
\item the networks $N$ with $t(N)=T$;
\item if $T$ is even, the networks $N$ with leaf terminals and $t(N)=T$.
\end{enumerate}
\end{corollary}

\begin{proof}
The upper bound is \cref{thm:comparison}(a) with $\kap{t(N)}\le\kap T$, divided by $\rho(N)$. For the
lower bound let $B=8(q^2+1)\log q$ and take $N_0$ and $F$ from \cref{thm:comparison}(b) with $M=T$;
transporting the check spaces along a field isomorphism $F\cong\GF(p^{2c})$ gives a scalar certificate
over $\GF(p^{2c})$, $t(N_0)\le\card{V(N_0)}\le T$, and $\rho(N_0)\le\ofReal(B/\log T)$ by
$\flowrate{N_0}\le\certrate{\Q}{N_0}$. A network $N$ of the class with the same two properties has
$1\le\certrate{\GF(p^{2c})}N\le\ofReal(\kap T)\rho(N)$, so $\rho(N)>0$ and
$\certrate{\GF(p^{2c})}N/\rho(N)\ge1/\rho(N)\ge\ofReal(\log T/B)$. For (a) take $N=N_0$.

For (b) add $T-t(N_0)$ new isolated vertices to $N_0$, each carrying one session from itself to
itself, checked by claim equal to input; a certificate of $N$ restricts to $N_0$ by extending inputs and
claims by zero, so $\certrate LN=\certrate L{N_0}$ for every field $L$. For (c), $t(N_0)=2\card{S(N_0)}$
by leaf terminals; add $(T-t(N_0))/2$ disjoint unit edges, each with one session between its ends,
checked by symbol equal to input at the source and symbol equal to claim at the sink; again every
certificate of $N$ restricts to $N_0$, so $\certrate LN\le\certrate L{N_0}$.
\end{proof}

We first read the price inequality on the networks of \cref{prop:family} with their graph distance;
\cref{prop:distortion-explicit} replaces it by the metric of the cone ball over the metric graph of the
same network (\cref{sec:cone,sec:dist}).

\begin{corollary}\label{cor:alphabet-distance}
Let $p$ be a prime and $q=p^{2\cl{\log_p5}}$. There is a finite field $F$ of characteristic $p$
with $\card F=q$ such that for every $m\ge3$ there is a simple network $N$ with $\ug N$ connected,
$\cp(e)=1$ for every $e$, leaf terminals, $\card V\le4q^{4m}$ and $\aug N$ of girth at least $m$, which
certifies $(F,1,1)$, and such that every $d\in\Scone V$ and every $L\in\R$ with
$\dist(x,y)\le d(x,y)\le L\dist(x,y)$ for all $x\ne y$ in $V$ satisfy
\[
\frac{m-1}{q^2+1}\le L\qquad\text{and}\qquad\frac{\log\card V}{2(q^2+1)(3+4\log q)}\le L.
\]
\end{corollary}

\begin{proof}
Take $F$ and $N$ from \cref{prop:family}. The price inequality \cref{thm:cone-inequality}(b) applies
with $k=n=1$ and $\iota=\mathrm{id}_V$, by simplicity and leaf terminals; a session costs at least
$\dist(\src i,\snk i)\ge m-1$ by \cref{prop:girth-rates}(a)(iv) and an edge at most $L$, so
$0<(m-1)\card S\le L\card E\le L(q^2+1)\card S$, the first bound. The second follows from
$m\le\card V$ (\cref{prop:girth-rates}(a)(iv)) and
$\log\card V\le3+4m\log q\le2(m-1)(3+4\log q)$, as in the proof of \cref{prop:separation-explicit}.
\end{proof}

\begin{proposition}\label{prop:distortion-explicit}
Let $p$ be a prime, $q$ as in the introduction, $M\in\N$ with $M\ge4q^{12}$, and $m=\fl{\log_{q^4}\fl{M/4}}$. There are a network
$N$ and a finite field $F$ with $\card F=q$ such that $N$ certifies $(F,1,1)$, $N$ is simple, $\ug N$ is
connected, $\cp(e)=1$ for every $e\in E$, $N$ has leaf terminals, $\card V\le M$,
$\card E\le(q^2+1)\card S$ and every cycle of $\aug N$ has length at least $m$, and there are a compact
metric space $X$ and an injective map $x\colon\nset M\to X$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item $X$ is a unit cone ball of $(\ug N,2\pi/m)$ (\cref{sec:cone}).
\item $X$ is CAT(0), $\dimH X=2$, and $X$ is a finite union of isometric copies of compact convex
planar sets with nonempty interior (\cref{sec:cone}).
\item For every $d\in\Scone{\nset M}$ and every $L\in\R$ with
$d_X(x_i,x_j)\le d(i,j)\le L\,d_X(x_i,x_j)$ for all $i\ne j$ in $\nset M$,
\[
L\ge\frac{\log M}{6\pi(q^2+1)\log q}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Let $F$ be the field of \cref{prop:family} and $\lambda=q^2+1$. As $M\ge4q^{12}$, the level satisfies
$m\ge3$ and $q^{4m}\le\fl{M/4}<q^{4(m+1)}$, and the network $N$ of \cref{prop:family} at level $m$ has
$\card V\le4q^{4m}\le M$; let $\iota\colon V\to\nset M$ be an enumeration. By simplicity and leaf
terminals \cref{thm:cone-inequality}(b) applies with $k=n=1$, and by \cref{prop:girth-rates}(a) cycles of
$\ug N$ have length at least $m$ and session walks at least $m-1$. So \cref{lem:network-distortion} with
$\ell=2\pi/m$ and $r=m-1$, where $0<\ell<\pi$, $\ell m=2\pi$ and $\ell r\ge\pi$ as $m\ge3$, gives $X$ and $x$ with (i), (ii) and $0<2\card S\le L\ell\card E\le
L\ell\lambda\card S$ for $d$ and $L$ as in (iii), that is $m\le\pi\lambda L$. It remains that
$\log M\le2\log2+4(m+1)\log q\le6m\log q$, the last step because $(2m-4)\log q\ge2\log2$.
\end{proof}

By \cref{cor:cone-metric}(c) the price inequality used in the proof holds for every
$d\in\Wcone{\nset M}$. Hence the conclusion of \cref{prop:distortion-explicit} holds
with $\Wcone{\nset M}$, which contains $\Scone{\nset M}$, in place of $\Scone{\nset M}$ in (iii).

On the networks of \cref{prop:family} both rates are also at most one, and the chord form of the
distortion bound (\cref{cor:network-chord}) applies at every level.

\begin{corollary}\label{cor:family-level}
Let $p$ be a prime and $c=\cl{\log_p5}$. There is a finite field $F$ of characteristic $p$ with
$\card F=p^{2c}$ such that for every $m\ge3$ there is a network $N$ with all the properties stated in
\cref{prop:family}, with
\[
\flowrate N\le\min\Bigl\{1,\ofReal\Bigl(\frac{\card F^2+1}{m-1}\Bigr)\Bigr\},\qquad
\certrate KN\le\min\Bigl\{1,\ofReal\Bigl(\frac{\card F^2+1}{m-1}\Bigr)\Bigr\}
\]
for every field $K$ of characteristic zero, and with a compact metric space $X$ and an injective map
$x\colon\nset{\card V}\to X$ such that $X$ is a unit cone ball of $(\ug N,2\pi/m)$, $X$ has the
properties (ii) of \cref{prop:distortion-explicit}, and
$\max\{1,1/((\card F^2+1)\sin(\pi/m))\}\le L$ for every $d\in\Scone{\nset{\card V}}$ and every real $L$
with $d_X(x_i,x_j)\le d(i,j)\le L\,d_X(x_i,x_j)$ for all $i\ne j$.
\end{corollary}

\begin{proof}
Take $F$ and $N$ from \cref{prop:family}. Both rates are at most one by the cut sandwich of
\cref{sec:compare} and $\flowrate N\le\certrate{\Q}N$, and at most $\ofReal((\card F^2+1)/(m-1))$ by
\cref{prop:girth-rates}(b). As in the proof of \cref{prop:distortion-explicit}, \cref{cor:network-chord}(b)
gives $X$ and $x$ with $L\ge\card S/(\card E\sin(\pi/m))\ge1/((\card F^2+1)\sin(\pi/m))$, and $L\ge1$
since $\card V\ge2$ and $0<d_X(x_0,x_1)\le d(0,1)\le L\,d_X(x_0,x_1)$.
\end{proof}

The same arguments give the following constants, and the bound of \cref{thm:comparison}(b) for every
$M\ge2$.

\begin{corollary}\label{cor:coefficients}
Let $p$ be a prime and $\lambda=q^2+1$.
\begin{enumerate}[label=(\alph*)]
\item There is a finite field $F$ of characteristic $p$ with $\card F=q$ such that for every $m\ge3$
there is a simple network $N$ with $\ug N$ connected, $\cp(e)=1$ for every $e$, leaf terminals,
$\degr v\le q$ for every $v$ and $m\le\card V$, which certifies $(F,1,1)$, and whose rates
$\flowrate N$ and $\certrate KN$, for every field $K$ of characteristic zero, are at most
$\min\{1,\ofReal(\lambda(6\log q+\log2)/\log\card V)\}$.
\item For every $M\ge4q^{16}$ the statement of \cref{thm:comparison}(b) holds with the bound
$\min\{1,\ofReal(\lambda(20\log q+\log4)/(3\log M))\}$ in place of $\ofReal(8\lambda\log q/\log M)$.
\item For every $M\ge2$ the statement of \cref{thm:comparison}(b) holds with the bound
$\min\{1,\ofReal(8\lambda\log q/\log M)\}$.
\item For every $M\ge4q^{12}$ there are a compact metric space $X$ with the properties (ii) of
\cref{prop:distortion-explicit} and an injective map $x\colon\nset M\to X$ such that
$\max\{1,3\log M/((16\log q+\log4)\pi\lambda)\}\le L$ for every $d\in\Scone{\nset M}$ and every real
$L$ with $d_X(x_i,x_j)\le d(i,j)\le L\,d_X(x_i,x_j)$ for all $i\ne j$.
\item The statement (d) holds with the bound $\max\{1,\log M/((20\log q+\log4)\sin(\pi/4)\lambda)\}$.
\end{enumerate}
\end{corollary}

\begin{proof}
Here $q\ge25$, so $\log q\ge1.6\ge\log2$. Each part takes the networks of \cref{prop:family} at the
level $m$ of the corresponding proof above, with rates at most $\min\{1,\ofReal(\lambda/(m-1))\}$
(\cref{cor:family-level}), $L\ge1$ and $L\ge m/(\pi\lambda)$ or, by \cref{cor:network-chord}(b),
$L\ge1/(\lambda\sin(\pi/m))$, and $\log\card V\le2\log2+4m\log q$ or $\log M\le2\log2+4(m+1)\log q$.
What remains is one inequality in $m$ for each part: $(m-1)(6\log q+\log2)\ge2\log2+4m\log q$ for
$m\ge3$ in (a), where $\log\card V>0$ as $m\le\card V$ by \cref{prop:girth-rates}(a)(iv); $(m-1)(20\log q+2\log2)\ge3\log M$ for $m\ge4$ in (b);
$m(16\log q+2\log2)\ge3\log M$ for $m\ge3$ in (d); and
$\log M\sin(\pi/m)\le(20\log q+2\log2)\sin(\pi/4)$ in (e), from $4(m+1)\sin(\pi/m)\le20\sin(\pi/4)$ and $\sin(\pi/m)\le\sin(\pi/4)$ for
$m\ge4$ and from $\log q\ge1.6$ for $m=3$. In (c), for $M\ge4q^{16}$ combine \cref{thm:comparison}(b)
with the bound $1$; for $2\le M<4q^{16}$ the simple network with one unit edge and one session between
its two leaf ends certifies $(\GF(p^{2c}),1,1)$ by routing and has rates at most $1$, and
$\log M<2\log2+16\log q\le8\lambda\log q$.
\end{proof}

For $p=2$, $p=3$ and $p\ge5$ the least power of $p$ that is at least $5$ is $8$, $9$ and $p$, so
$q=64$, $q=81$ and $q=p^2$ respectively. For $p=5$, $q=25$ and every
$M\ge4\cdot25^{12}=238418579101562500$, \cref{prop:distortion-explicit} gives a compact metric space $X$
with the properties (ii) and an injective $x\colon\nset M\to X$ with
$L\ge\log M/(6\pi\cdot626\log25)$ for every $d$ and $L$ as in (iii).

\begin{proof}[Proof of \cref{thm:distortion}]
This is the case $p=2$ of \cref{prop:distortion-explicit}, where $q=64$, with $M_0=4q^{12}=2^{74}$ and
$c_0=1/(6\pi\cdot4097\log64)$.
\end{proof}

%% file: sections/cayley.tex
In a Cayley network the physical moves are right multiplications by chosen elements $h_1,\dots,h_s$,
and every vertex $x$ sends one session to $xg$. Our groups are generated by commutators in the
congruence group $\Gam(F,m)$ of \cref{sec:tanner}. With $\Up$, $\Lo$ as there, put
$\comm ab=\Lo(b)\Up(a)\Lo(-b)\Up(-a)$. This commutator has level zero, so the groups it generates lie in
the kernel $\Kr$ that carries the sessions of the Tanner network, and adjacent commutators with the same
first parameter partly cancel:
\[
\comm ab\,\comm a{b'}^{-1}=\Lo(b)\Up(a)\Lo(-b)\Up(-a)\cdot\Up(a)\Lo(b')\Up(-a)\Lo(-b')
=\Lo(b)\Up(a)\Lo(b'-b)\Up(-a)\Lo(-b'),
\]
and for $b'\ne b$ the five remaining factors alternate between the two root subgroups. As polynomial
matrices, an alternating product of $\ell$ nontrivial factors has a nonzero coefficient in degree $\ell$,
which bounds the length of every relation (\cref{prop:level-homomorphism}). The Tanner network then
contracts onto a Cayley network of the kernel $\Kr$ (\cref{prop:relabelling}), soundness at the
identity forces the demand generator into the subgroup generated by the physical moves, and
\cref{prop:girth-rates} turns girth into rate bounds.

\begin{definition}\label{def:translation-network}
Let $Q$ be a finite group, $s\in\N$, $h\colon\nset s\to Q$ and $g\in Q$. The \emph{Cayley network}
$\cay(Q,h,g)$ has vertex set $Q$, edge set $Q\times\nset s$ with $\Ends(x,i)=(x,x\,h(i))$, all
capacities $1$, session set $Q$, and $\src x=x$, $\snk x=xg$. Let $\Fr{s+1}$ be the free group on
$e_0,\dots,e_s$. For a homomorphism $\varphi\colon\Fr{s+1}\to Q$ the \emph{translation network} is
$\trn(\varphi)=\cay\bigl(Q,(\varphi(e_{i+1}))_{i\in\nset s},\varphi(e_0)\bigr)$.
\end{definition}

\subsection*{Words in commutators}

A \emph{word} over a set $A$ is a list of pairs $(a,\varepsilon)\in A\times\{\mathrm{true},\mathrm{false}\}$,
read as $a$ for $\varepsilon=\mathrm{true}$ and $a^{-1}$ otherwise; it is \emph{reduced} if no two
adjacent entries are $(a,\varepsilon),(a,\lnot\varepsilon)$. Write $\overline W$ for the element of the
free group represented by $W$, $\underline v$ for the reduced word of an element $v$, and $\card W$ for
the length. Lists are concatenated by juxtaposition.

Let $F$ be a field and write $\theta(\tau,c)$ for the matrix $\phi(\tau,c)\in\mathrm{Mat}_2(F[X])$ of
\cref{sec:tanner}. A \emph{letter} is a pair $(\tau,c)\in\{\mathrm{true},\mathrm{false}\}\times F$. For a
list $l=((\tau_1,c_1),\dots,(\tau_\ell,c_\ell))$ of letters let
$P(l)=\theta(\tau_1,c_1)\cdots\theta(\tau_\ell,c_\ell)$, with $P$ of the empty list equal to $I$, and let
$\types(l)$ be the list of those $\tau_j$ with $c_j\ne0$, in order. Thus $P(ll')=P(l)P(l')$ and
$\types(ll')=\types(l)\types(l')$. A list of Booleans \emph{alternates} if adjacent entries differ.

Let $\Pairs=\{(a,b)\in F^2:a\ne0\ne b\}$, $u=(1,1)\in\Pairs$, and fix $h\in\N$. Write $\Up(t)$ for the
letter $(\mathrm{true},t^h)$ and $\Lo(t)$ for the letter $(\mathrm{false},t)$. For
$y=((a,b),\varepsilon)\in\Pairs\times\{\mathrm{true},\mathrm{false}\}$ let $\mathrm{hd}(y)$ and
$\mathrm{tl}(y)$ be the lists of the first two and of the last two of the four letters
$\Lo(b),\Up(a),\Lo(-b),\Up(-a)$ if $\varepsilon=\mathrm{true}$, and
$\Up(a),\Lo(b),\Up(-a),\Lo(-b)$ if $\varepsilon=\mathrm{false}$. Put
$\mathrm{lt}(y)=\mathrm{hd}(y)\,\mathrm{tl}(y)$ and $\mathrm{lt}(Y)=\mathrm{lt}(y_1)\cdots\mathrm{lt}(y_r)$
for a word $Y=(y_1,\dots,y_r)$ over $\Pairs$.

Now let $F$ be finite, $m>1$, and $\card\Pairs=n+1$. Fix one bijection $i\mapsto x_i$ from
$\nset{n+1}$ onto $\Pairs$ with $x_0=u$, obtained from one enumeration of $\Pairs$ by exchanging $u$
with the element numbered $0$. Let $\omega\colon\Fr{n+1}\to F(\Pairs)$, into the free group on
$\Pairs$, be the homomorphism with $\omega(e_0)=u$ and $\omega(e_i)=x_iu^{-1}$ for $1\le i\le n$; let
$\pi\colon F(\Pairs)\to\Gam(F,m)$ be the homomorphism with $\pi(x)=c(x)$, where
$c((a,b))=\comm ab$; and let $\Lambda_m=\pi\circ\omega$. So $\Lambda_m(e_0)=c(u)$ and
$\Lambda_m(e_i)=c(x_i)c(u)^{-1}$ for $1\le i\le n$.

\begin{proposition}\label{prop:level-homomorphism}
Let $F$ be a finite field, $m>1$, $h>0$ with $(a+b)^h=a^h+b^h$ for all $a,b\in F$, and
$\card\Pairs=n+1$.
\begin{enumerate}[label=(\alph*)]
\item For $w\in\Fr{n+1}$, $\Lambda_m(w)=1$ if and only if for every $k<m$ and all $a,b\in\{0,1\}$ the
coefficient of $X^k$ in the entry $(a,b)$ of $P\bigl(\mathrm{lt}(\underline{\omega(w)})\bigr)$ equals
that of $I$.
\item If $W$ is a nonempty reduced word over $\{e_0,\dots,e_n\}$ with $\Lambda_m(\overline W)=1$, then
$m\le8\card W$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\rho_m$ reduce entries modulo $X^m$. Under the hypotheses on $h$, $\Up$ and $\Lo$ are
homomorphisms from $(F,+)$, so $c((a,b))=\rho_mP(\mathrm{lt}((a,b),\mathrm{true}))$ and
$c((a,b))^{-1}=\Up(a)\Lo(b)\Up(-a)\Lo(-b)=\rho_mP(\mathrm{lt}((a,b),\mathrm{false}))$, and by induction on words
$\pi(\overline Y)=\rho_mP(\mathrm{lt}(Y))$. As $\overline{\underline v}=v$ and $\Gam(F,m)$ embeds in
$\mathrm{Mat}_2(\Tr mF)$, this is (a). For (b), the homomorphism $\omega'$ with $\omega'(u)=e_0$ and
$\omega'(x_i)=e_ie_0$ is a left inverse of $\omega$, so $\omega$ is injective, and
$\card{\underline{\omega(\overline W)}}\le2\card W$ since each $\omega(e_i)^{\pm1}$ has reduced length at
most $2$.

The type list of $\mathrm{lt}(Y)$ need not alternate: at the junction of $\mathrm{tl}(y)$ and
$\mathrm{hd}(y')$ for $y=((a,b),\varepsilon)$, $y'=((a',b'),\varepsilon')$ with
$\varepsilon\ne\varepsilon'$, two letters of the same type meet, and we merge them by
$\theta(\tau,c)\theta(\tau,c')=\theta(\tau,c+c')$ and $\theta(\tau,0)=I$, which is the cancellation
displayed at the start of this section and the reason for the choice of the commutator. For such $y,y'$ let $J(y,y')$ be
$\mathrm{tl}(y)\,\mathrm{hd}(y')$ with its two middle letters $(\tau,c),(\tau,c')$ replaced by
$(\tau,0),(\tau,c+c')$, and, if $c+c'=0$, also its first and last letters $(\tau',d),(\tau',d')$ replaced
by $(\tau',0),(\tau',d+d')$; for $\varepsilon=\varepsilon'$ let $J(y,y')=\mathrm{tl}(y)\,\mathrm{hd}(y')$.
Here $c+c'=(-a)^h+a'^h=(a'-a)^h$ and $d+d'=b'-b$ if $(\varepsilon,\varepsilon')=(\mathrm{true},\mathrm{false})$,
and $c+c'=b'-b$ and $d+d'=(a'-a)^h$ if $(\varepsilon,\varepsilon')=(\mathrm{false},\mathrm{true})$. Put
$\mathrm{mf}(y,())=\mathrm{tl}(y)$, $\mathrm{mf}(y,(y',y_2,\dots))=J(y,y')\,\mathrm{mf}(y',(y_2,\dots))$,
$\mathrm{mg}(())=()$ and $\mathrm{mg}((y,y_1,\dots))=\mathrm{hd}(y)\,\mathrm{mf}(y,(y_1,\dots))$.
So $P(J(y,y'))=P(\mathrm{tl}(y)\,\mathrm{hd}(y'))$, and by induction $P(\mathrm{mg}(Y))=P(\mathrm{lt}(Y))$
for every word $Y$. Since $a,b\ne0$, $\types(\mathrm{hd}(y))=\types(\mathrm{tl}(y))=(\lnot\varepsilon,\varepsilon)$.
If $y\,y'$ is reduced, $\types(J(y,y'))$ alternates, begins with $\lnot\varepsilon$ and ends with
$\varepsilon'$: for equal signs it is $(\lnot\varepsilon,\varepsilon,\lnot\varepsilon,\varepsilon)$; for
different signs $(a,b)\ne(a',b')$, so it is $(\lnot\varepsilon,\varepsilon,\varepsilon')$ if $c+c'\ne0$
and $(\varepsilon')$ if $c+c'=0$, since then $d+d'\ne0$. By induction, for a nonempty reduced word $Y$ the
types of $\mathrm{mg}(Y)$ alternate and are nonempty, and $\card{\mathrm{mg}(Y)}=4\card Y$.

Let now $W$ be as in (b) and $Y=\underline{\omega(\overline W)}$, a nonempty reduced word with
$\card Y\le2\card W$, as $\omega$ is injective and $\overline W\ne1$. By (a), $P(\mathrm{mg}(Y))=P(\mathrm{lt}(Y))$
agrees with $I$ in all degrees below $m$. With trailing letters $(\mathrm{true},0)$, $P(\mathrm{mg}(Y))$
is the product $\Pi_N$ of the proof of \cref{prop:tanner-girth}, whose alternation hypothesis is that
of the types and whose $\nu(N)$ is their number; its top coefficient argument gives
$m\le\card{\types(\mathrm{mg}(Y))}\le4\card Y\le8\card W$.
\end{proof}

The merging and the top coefficient argument with $m=\card{\types(\mathrm{mg}(Y))}+1$ also show, for every field $F$ and every $h>0$ with
$(a+b)^h=a^h+b^h$ on $F$, that $P(\mathrm{lt}(Y))\ne I$ for every nonempty reduced word $Y$ over $\Pairs$.

\subsection*{The residual chain}

\begin{proof}[Proof of \cref{thm:cayley}]
Throughout, $F$ is a finite field, $m>1$, and $h>0$ satisfies $(a+b)^h=a^h+b^h$ and $(a^h)^h=a$ for all
$a,b\in F$. Then $\lev=\lev_h$ is a homomorphism $\Gam(F,m)\to(F^2,+)$ with $\lev(\Up(t))=(t,0)$ and
$\lev(\Lo(t))=(0,t)$, $\Up$ and $\Lo$ are homomorphisms from $(F,+)$, and $\RowG=\Up(F)$, $\ColG=\Lo(F)$
(\cref{sec:tanner}). So $\Kr=\{g:\lev(g)=0\}$ is a subgroup. Write $\lev(g)=(\lev_1,\lev_2)$.

\emph{Step 1 ($\Gam(F,m)$ is a finite $p$-group).} Let $F$ have characteristic $p$ and $g\in\Gam(F,m)$.
The matrix $D=g-I$ has zero constant coefficient, so $D^m=0$, and as $\Tr mF$ has characteristic $p$,
$g^{p^e}=I+D^{p^e}=I$ for $p^e\ge m$. Since $\Gam(F,m)$ injects into $\mathrm{Mat}_2(\Tr mF)$, it has at
most $\card F^{4m}$ elements.

\emph{Step 2 (normal forms of cosets).} For $g\in\Gam(F,m)$ put
$r(g)=g\,\Up(-\lev_1)\Lo(-\lev_2)$ and $r'(g)=g\,\Lo(-\lev_2)\Up(-\lev_1)$, and
\[
\mathrm{rb}(g)=\begin{cases}r(g)c(u)^{-1}&\text{if }\lev_2=0,\\ r(g)&\text{otherwise,}\end{cases}\qquad
\mathrm{cb}(g)=\begin{cases}r'(g)&\text{if }\lev_1=0,\\ r'(g)c(u)^{-1}&\text{otherwise.}\end{cases}
\]
\begin{enumerate}[label=(\alph*)]
\item $\lev(r(g))=\lev(r'(g))=0$ and $\lev(c(x))=0$ for $x\in\Pairs$; if $\lev(y)=0$ then
$\lev(y\Lo(b)\Up(a))=(a,b)$, by additivity of $\lev$.
\item $\mathrm{rb}(g\Up(t))=\mathrm{rb}(g)$ and $\mathrm{cb}(g\Lo(t))=\mathrm{cb}(g)$, since
$\lev(g\Up(t))=\lev(g)+(t,0)$ gives $r(g\Up(t))=r(g)$, and likewise for columns. Hence
$g\RowG\mapsto\mathrm{rb}(g)$ and $g\ColG\mapsto\mathrm{cb}(g)$ are well defined, with values in $\Kr$.
\item If $\lev(y)=0$, then $r(y\Lo(b)\Up(a))=y$ and
$r'(y\Lo(b)\Up(a))=y\Lo(b)\Up(a)\Lo(-b)\Up(-a)=y\,\comm ab$; for every $g$,
$r(g)\Lo(\lev_2)\Up(\lev_1)=g$.
\item For $\delta\in\Kr$, $\mathrm{rb}(\delta)=\delta c(u)^{-1}$ and $\mathrm{cb}(\delta)=\delta$.
\item For $\gamma\in\Gam(F,m)$,
\[
\text{if }\bigl[\lev(\gamma)\ne0\ \land\ (\lev_1=0\ \lor\ \lev_2=0)\bigr]\ \lor\ \lev(\gamma)=(1,1),
\quad\text{then }\mathrm{rb}(\gamma)=\mathrm{cb}(\gamma).
\]
On the axes both sides are $\gamma\Lo(-b)$ for $\lev(\gamma)=(0,b)$, $b\ne0$, and
$\gamma\Up(-a)c(u)^{-1}$ for $\lev(\gamma)=(a,0)$, $a\ne0$; for $\lev(\gamma)=(1,1)$,
$\mathrm{cb}(\gamma)=\gamma\Lo(-1)\Up(-1)\cdot\Up(1)\Lo(1)\Up(-1)\Lo(-1)=\gamma\Up(-1)\Lo(-1)=\mathrm{rb}(\gamma)$.
\end{enumerate}

\emph{Step 3 (contraction onto a Cayley network of $\Kr$).} Let $\card\Pairs=n+1$, with $x_i$ and
$\Lambda_m$ as in \cref{prop:level-homomorphism}. By Step 2(a), $\Lambda_m$ takes values in $\Kr$. Let
$g_i=\Lambda_m(e_{i+1})=c(x_{i+1})c(u)^{-1}$ for $i\in\nset n$ and
$\mathcal K_m=\cay\bigl(\Kr,(g_i)_{i\in\nset n},c(u)\bigr)$. We show: if $N(F,m,h)$ certifies
$(F,1,1)$, so does $\mathcal K_m$. Apply \cref{prop:relabelling} with $N=N(F,m,h)$, $N'=\mathcal K_m$,
\[
\beta(g\RowG)=\mathrm{rb}(g),\quad\beta(g\ColG)=\mathrm{cb}(g),\quad
\beta(\text{source }\delta)=\delta c(u)^{-1},\quad\beta(\text{sink }\delta)=\delta,
\]
$\iota(y,i)$ the edge of $\gamma=y\Lo(b)\Up(a)\notin\Kr$ for $x_{i+1}=(a,b)$, and
$\sigma(\delta)=\delta c(u)^{-1}$, a bijection of $\Kr$. Since $\lev(\gamma)=x_{i+1}$ and $r(\gamma)=y$, $\iota$ is injective.
For (i), all capacities are $1$ and Step 2(c) with $a,b\ne0$ gives $\mathrm{rb}(\gamma)=y$ and
$\mathrm{cb}(\gamma)=y\,c(x_{i+1})c(u)^{-1}=yg_i$, the ends of $(y,i)$. For (ii), an edge of
$\gamma\notin\Kr$ outside the image has $\lev(\gamma)$ on an axis or equal to $x_0=(1,1)$, since
otherwise $\lev(\gamma)=x_{i+1}$ and $\gamma=\iota(r(\gamma),i)$ by Step 2(c); so Step 2(e) applies; the two edges of $\delta\in\Kr$ join $\delta\RowG$ to source $\delta$ and sink
$\delta$ to $\delta\ColG$, and Step 2(d) applies. Condition (iii) holds by the choice of $\sigma$.

\emph{Step 4 (the subgroup generated by the physical moves).} Assume further that $N(F,m,h)$
certifies $(F,1,1)$, and let $H$ be the subgroup of $\Gam(F,m)$ generated by $g_0,\dots,g_{n-1}$; then
$H\le\Kr$. A vertex $y$ of $\mathcal K_m$ lies in $H$ if and only if $yg_i$ does, so no edge of
$\mathcal K_m$ has exactly one end in $H$ and $\cut(H)=0$. By Step 3 and \cref{lem:cut-bound} with $A=H$
and $k=1$, no session is separated by $H$, that is $\delta\in H$ if and only if $\delta c(u)\in H$; for
$\delta=1$ this gives $c(u)\in H$. Hence $\Lambda_m$ with codomain $H$ is a homomorphism
$\varphi\colon\Fr{n+1}\to H$ with $\varphi(w)=1$ if and only if $\Lambda_m(w)=1$, and
$\varphi(e_1),\dots,\varphi(e_n)$, being the $g_i$, generate $H$; so $\varphi$ is surjective. By
restriction (\cref{sec:defs}) the restriction of $\mathcal K_m$ to $H$ certifies $(F,1,1)$, and so does
the isomorphic network $\trn(\varphi)$, by \cref{prop:relabelling} with nothing contracted.

Let $(\kappa,v)$ be a cycle of $\aug{\trn(\varphi)}$ of length $k+1$. Read $e_{i+1}$ on an edge $(x,i)$ and
$e_0$ on a session, inverted when the object is traversed from its second end to its first; this gives a
word $W$ with $\card W=k+1$ whose letters have images $t_j$ in $H$ with $v_{j+1}=v_jt_j$, so the $t_j$
telescope to $\varphi(\overline W)=1$. Two adjacent inverse letters would give $v_{j+2}=v_j$ for $k\ge2$,
or two equal objects of the cycle for $k=1$; so $W$ is reduced and $m\le8(k+1)$ by
\cref{prop:level-homomorphism}(b).

\emph{Step 5 (the family).} Let $p$ be prime, $h,q,s$ as in the introduction and
$F=\GF(q)$, so $h\ge5$ and $\card F=q$. In characteristic $p$ the maps $a\mapsto a^h$
and $a\mapsto a^{q^k}$ are additive on $F$ and on $F[X_0,X_1]$, $(a^h)^h=a^q=a$ on $F$, and
$4h<q-1$ since $q\ge5h$; so \cref{prop:tanner-certificate} shows that $N(F,m,h)$ certifies
$(F,1,1)$ for every $m>1$. As $\card\Pairs=(q-1)^2=s+1$, take $n=s$, $m_j=8j+24$, and $Q_j=H$,
$\varphi_j=\varphi$ as in Step 4 for $m=m_j$.

Each $\varphi_j$ is surjective, and $Q_j$ has $p$-power order by Step 1. The kernels descend by
\cref{prop:level-homomorphism}(a), as agreement below $8j+32$ implies agreement below $8j+24$; and for
$w\ne1$ with $W=\underline w$, $\varphi_{\card W}(w)=1$ would give $8\card W+24\le8\card W$ by
\cref{prop:level-homomorphism}(b).

Fix $j$ and let $N=\trn(\varphi_j)$. By Step 4 every cycle of $\aug N$ has length $k+1\ge j+3\ge3$, so
$N$ is simple, a loop and two edges with equal or swapped ends being cycles of length one and two, and
$\varphi_j(e_i)\ne1$ for $1\le i\le s$. The edges at $v$ are the $(v,i)$ and the
$(v\varphi_j(e_{i+1})^{-1},i)$, $i\in\nset s$, two disjoint families, so $\degr v=2s$. Left multiplication
preserves adjacency and $\varphi_j(e_1),\dots,\varphi_j(e_s)$ generate $Q_j$, so $\ug N$ is connected. Now \cref{prop:girth-rates}(a)(iv) and Step 1
give $j+3\le\card{Q_j}\le q^{4m_j}=q^{32(j+3)}$, and \cref{prop:girth-rates}(b) with $g=j+3$, $\card{S(N)}=\card{Q_j}>0$ and
$\card{E(N)}=s\card{S(N)}$ bounds $\flowrate N$ and $\certrate KN$, for every field $K$ of characteristic
zero, by $\ofReal(s/(j+2))$. Step 4 gives the certificate of $(F,1,1)$ with $\card F=q$. Finally $\card{Q_j}\ge3$ gives
$0<\log\card{Q_j}\le32(j+3)\log q\le64(j+2)\log q$, hence $s/(j+2)\le64s\log q/\log\card{Q_j}$.
\end{proof}

\subsection*{A single orbit}

\begin{corollary}\label{cor:single-orbit}
Let $p$ be prime and $q$, $s$ as in the introduction. There are finite groups $Q_j$ of $p$-power order and surjective homomorphisms
$\varphi_j\colon\Fr{s+1}\to Q_j$, $j\in\N$, such that for every $j$ there are a compact metric space
$X$ and an injective map $x\colon Q_j\to X$ with the following properties: $X$ is CAT(0),
$\dimH X=2$, $X$ is a finite union of isometric copies of compact convex planar sets with nonempty
interior, $X$ is a unit cone ball over
$(\ug{\trn(\varphi_j)},2\pi/(j+3))$, $d_X(x_{ag},x_{ah})=d_X(x_g,x_h)$ for all $a,g,h\in Q_j$, there are
isometries $\alpha_a\colon X\to X$, $a\in Q_j$, with $\alpha_a(x_g)=x_{ag}$ for all $a,g\in Q_j$,
$\alpha_1=\mathrm{id}_X$ and $\alpha_{ab}=\alpha_a\circ\alpha_b$ for all $a,b\in Q_j$, and
\[
\frac{\log\card{Q_j}}{32\pi s\log q}\le L
\]
for every $d\in\Scone{Q_j}$ and every real $L$ with $d_X(x_g,x_h)\le d(g,h)\le L\,d_X(x_g,x_h)$ for
all $g\ne h$.
\end{corollary}

\begin{proof}
Take $Q_j$ and $\varphi_j$ from \cref{thm:cayley}, fix $j$, and let $N=\trn(\varphi_j)$ and
$\ell=2\pi/(j+3)$, so that $0<\ell<\pi$ and $\ell(j+3)=2\pi$. By \cref{thm:cayley} the network $N$ is
simple and connected, every cycle of $\aug N$ has length at least $j+3$,
$\card{Q_j}\le q^{32(j+3)}$, and $N$ certifies $(F,1,1)$ for a field $F$ with $q$ elements. No session
is a loop, a loop being a cycle of length one of $\aug N$, and by \cref{prop:girth-rates}(a) cycles of
$\ug N$ have length at least $j+3$ and walks from $\src i$ to $\snk i$ length at least $j+2$, with
$\ell(j+2)\ge\pi$. As in the proof of \cref{lem:network-distortion}, with $m=j+3$ and $r=j+2$,
\cref{prop:cone-ball} with the weight $w\equiv\ell$ gives a space $X$ with the first four properties and points
$y(v,a)$, $v\in Q_j$, $0\le a\le1$, with $d_X(y(u,a),y(v,b))=\sqrt{a^2+b^2-2ab\cos\min(\pi,\wdist_\ell(u,v))}$;
for $x_g=y(g,1)$ session pairs are at distance $2$, edge pairs at distance at most $\ell$, and $x$ is
injective.

Left multiplication by $a\in Q_j$ maps the edge $(x,i)$, with ends $(x,x\varphi_j(e_{i+1}))$, to the
edge $(ax,i)$, so it maps darts to darts and walks to walks of the same length. Hence
$\wdist_\ell(au,av)=\wdist_\ell(u,v)$, using $a^{-1}$ for the reverse inequality, and the distance
formula at radius one gives $d_X(x_{ag},x_{ah})=d_X(x_g,x_h)$. Moreover the
distance of the metric graph between two points on darts depends only on their positions on the darts,
on whether the two darts are equal or reverse to each other, and on the weighted distances of their ends
(\cref{sec:cone}); left multiplication is injective on darts, so replacing the dart of a point of the
cone ball by its image under left multiplication by $a$, keeping the radius and the position on the dart,
preserves the distance of the cone ball. It therefore descends to an isometry $\alpha_a$ of $X$, and
$\alpha_a(x_g)=x_{ag}$, since $\alpha_a(x_g)$ and $x_{ag}$ lie at radius one over the same vertex
$ag$. Left multiplication by $1$ fixes every dart and left multiplication by $ab$ is the composite of
those by $b$ and by $a$, so $\alpha_1=\mathrm{id}_X$ and $\alpha_{ab}=\alpha_a\circ\alpha_b$.

Let $d$ and $L$ be as stated. \Cref{thm:cone-inequality}(b) with $k=n=1$ and the identity of $Q_j$ as
placement gives $\sum_{i\in S}d(\src i,\snk i)\le\sum_{e\in E}d(e_1,e_2)$, and the session at the
identity gives $L\ge0$. Since $\card S=\card{Q_j}$ and $\card E=s\card{Q_j}$, the bounds of the
first paragraph give $2\card{Q_j}\le s\card{Q_j}\,L\ell$, that is $j+3\le\pi sL$, so $s>0$, and then
$\log\card{Q_j}\le32(j+3)\log q\le32\pi sL\log q$ with $\log q>0$.
\end{proof}

%% file: sections/example.tex

This section applies \cref{cor:girth} to the network $\Nstar$ of \cref{def:incidence-network}, whose sessions are
the free columns of a system of local quartic relations on the incidences of the projective plane
over $\GF(3^2)$.

\begin{definition}\label{def:incidence-network}
For $x,y\in\N$ let $x\oplus y=\bigl((x+y)\bmod3\bigr)+3\bigl((\fl{x/3}+\fl{y/3})\bmod3\bigr)$ and
$x\otimes y=\bigl((xy+2\fl{x/3}\fl{y/3})\bmod3\bigr)+3\bigl((x\fl{y/3}+y\fl{x/3})\bmod3\bigr)$, and
for triples let $x\cdot y=\bigl((x_1\otimes y_1)\oplus(x_2\otimes y_2)\bigr)\oplus(x_3\otimes y_3)$.
Let $P_0,\dots,P_{90}$ be the list consisting of $(0,0,1)$, then $(0,1,a)$ for $a=0,\dots,8$, then
$(1,a,b)$ for $a,b\in\nset9$ in lexicographic order, and let $L_0,\dots,L_{909}$ be the pairs $(i,91+j)$
with $i,j\in\nset{91}$ and $P_i\cdot P_j=0$, in lexicographic order. Fix $\theta\in\GF(3^2)$ with
$\theta^2=-1$ and put $\gamma(x)=(x\bmod3)+\fl{x/3}\,\theta$, applied to triples entrywise. For
$v\in\nset{182}$ let $D_v(0),\dots,D_v(9)$ be the entries of row $v$ of the table
\texttt{localEdgeTable} of \texttt{B0143/BravermanHe/Table.lean}; they are ten distinct indices $q<910$
with $v$ an entry of $L_q$. Let $u_{v,s}$ be $P_w$ for the other entry $91+w$ or $w$ of $L_{D_v(s)}$,
let $(a,b)\in\nset9^2$ be the pair with the least $9a+b$ such that
$u_{v,s}=(a\otimes u_{v,0})\oplus(b\otimes u_{v,1})$ entrywise (one exists for every $s$), and put
$(\alpha_{v,s},\beta_{v,s})=(\gamma(a),\gamma(b))$ if $v<91$ and $(\gamma(a)^3,\gamma(b)^3)$ otherwise. The
\emph{quartic system} $\mathcal Q\subseteq\GF(3^2)^{\nset{910}}$ consists of the $z$ such that for every $v$ there is $y\in\GF(3^2)^5$ with
$z_{D_v(s)}=\sum_{r<5}\alpha_{v,s}^{4-r}\beta_{v,s}^{\,r}\,y_r$ for all $s\in\nset{10}$. An index
$q\in\nset{910}$ is a \emph{free column} if some $z\in\mathcal Q$ has $z_q=1$ and $z_{q'}=0$ for all
$q'>q$. The network $\Nstar$ has $V=\nset{182}$, the free columns as sessions, the other indices in
$\nset{910}$ as edges and $\cp\equiv1$; with $b(q)=(\ell_1\bmod182,\ell_2\bmod182)$ for
$L_q=(\ell_1,\ell_2)$, $\Ends(q)=b(q)$ for $q\in E$ and $(\src q,\snk q)=b(q)$ for $q\in S$.
\end{definition}

For every $v\in\nset{182}$ the vectors $\gamma(u_{v,0})$ and $\gamma(u_{v,1})$ of $\GF(3^2)^3$ are
linearly independent and span the plane of the $y$ with $\sum_{r=1}^3\gamma(P_{v\bmod91})_r\,y_r=0$,
which contains $\gamma(u_{v,s})$ for every $s\in\nset{10}$: the first two neighbouring triples of $v$
form a basis of the plane perpendicular to $v$.

In the ten-by-five evaluation matrix $(\alpha_{v,s}^{4-r}\beta_{v,s}^{\,r})$ of the homogeneous quartics
at $v$ the first five rows are invertible, and the remaining five rows times their inverse give a matrix
$C_v\in\GF(3^2)^{5\times5}$ with $\mathbf 1_5+C_v^{\mathsf T}C_v=0$, where $\mathbf 1_5$ is the identity matrix, such that $\mathcal Q$ consists of the
$z$ with $z_{D_v(5+r)}=\sum_{s<5}C_v(r,s)\,z_{D_v(s)}$ for all $v$ and $r\in\nset5$. There are exactly
$166$ free columns, $\card E=744$, and for each free column $p$ there is $w_p\in\mathcal Q$ with
$w_p(p')=\ind{p'=p}$ for every free column $p'$.

A self-orthogonal family of local spaces gives a scalar certificate.

\begin{lemma}\label{lem:self-orthogonal}
Let $N$ be a network with $\cp(e)>0$ for every $e$, $F$ a field and
$\sigma\colon V\to\{\mathrm{true},\mathrm{false}\}$ with $\sigma(a_1)=\mathrm{true}$ and
$\sigma(a_2)=\mathrm{false}$ for every $a\in E\sqcup S$ with ends $(a_1,a_2)$ in $\aug N$. For $v\in V$ let
$Q_v\subseteq F^{E\sqcup S}$ be a subspace with $\sum_bu_bu'_b=0$ for all $u,u'\in Q_v$, and let
$h_i\in F^{E\sqcup S}$, $i\in S$, satisfy $h_i(j)=\ind{j=i}$ for $j\in S$ and $h_i^v\in Q_v$ for every
$v$, where $u^v$ agrees with $u$ on the elements of $E\sqcup S$ with an end at $v$ and vanishes
elsewhere. Then $N$ certifies $(F,1,1)$.
\end{lemma}

\begin{proof}
Let $\rho_v\colon F^{\View_{1,1}(v)}\to F^{E\sqcup S}$ read the slot $(e,0)$ at an edge $e$ at $v$, the
input $a_i$ if $\src i=v$, else the claim $c_i$ if $\snk i=v$, and $0$ elsewhere, and put
$\Chk_v=\rho_v^{-1}(Q_v)$. Given $a$, put $\sum_ia_ih_i(e)$ in every slot of $e$; then
$\rho_v(\view_v(x,a,a))=\sum_ia_ih_i^v\in Q_v$. For soundness let $U_v=\rho_v(\view_v(x,a,c))\in Q_v$ for
every $v$ and fix $i_0\in S$. Then $\sum_bU_v(b)h_{i_0}^v(b)=0$ for every $v$. Multiply by $+1$ if
$\sigma(v)=\mathrm{true}$ and by $-1$ otherwise and sum over $v$. An element $b$ of $E\sqcup S$ has
distinct ends, so its contribution is $\bigl(U_{b_1}(b)-U_{b_2}(b)\bigr)h_{i_0}(b)$; for $b\in E$ both
ends read $x_{(b,0)}$, and for $b=j\in S$ the source reads $a_j$ and the sink $c_j$. Hence
$0=\sum_j(a_j-c_j)\ind{j=i_0}=a_{i_0}-c_{i_0}$.
\end{proof}

\begin{theorem}\label{thm:incidence}
The network $\Nstar$ certifies $(\GF(3^2),1,1)$, and $\certrate K{\Nstar}\le372/415$ in $\Rext$ for
every field $K$ of characteristic zero.
\end{theorem}

\begin{proof}
The $910$ pairs $L_q$ are distinct, and every element $b$ of $E\sqcup S$ has ends $b_1<91\le b_2$ in
$\aug{\Nstar}$. A cycle of $\aug{\Nstar}$ therefore alternates between points and lines and has even
length; length two would repeat a pair, and length four would put two distinct points on two common
lines, which a finite check excludes. So $\aug{\Nstar}$ has girth at least $6$. For $v\in\nset{182}$
the elements $\eta_v(s)$ of $E\sqcup S$ with index $D_v(s)$ are exactly those with an end at $v$.
Let $Q_v$ consist of the $u$ that vanish off them and satisfy
$u(\eta_v(5+r))=\sum_{s<5}C_v(r,s)\,u(\eta_v(s))$; for $u,u'\in Q_v$ with $x_s=u(\eta_v(s))$ and
$y_s=u'(\eta_v(s))$,
$\sum_bu_bu'_b=\sum_{s,t}\bigl(\ind{s=t}+\sum_rC_v(r,s)C_v(r,t)\bigr)x_sy_t=0$. For $i\in S$ let
$h_i(b)=w_i(q(b))$, with $q(b)$ the index of $b$; then $h_i(j)=\ind{j=i}$ for $j\in S$, and $h_i^v\in Q_v$
as $w_i\in\mathcal Q$. \Cref{lem:self-orthogonal} with $\sigma(v)=\ind{v<91}$ shows that $\Nstar$
certifies $(\GF(3^2),1,1)$. If $K$ has characteristic zero and $\Nstar$ certifies $(K,k,n)$ with
$n>0$, \cref{cor:girth} with $g=6$, $\card S=166$ and $\sum_e\cp(e)=744$ gives $5\cdot166\,k\le744\,n$,
that is $k/n\le372/415$, and the supremum over $(k,n)$ is at most $372/415$.
\end{proof}

\begin{corollary}\label{cor:incidence-rates}
\begin{enumerate}[label=(\alph*)]
\item $\flowrate{\Nstar}\le372/415$ and $\certrate{\GF(3^2)}{\Nstar}=1$; moreover $k\le n$ whenever
$\Nstar$ certifies $(K,k,n)$ for a field $K$.
\item $\certrate K{\Nstar}=1$ for every field $K$ of characteristic three.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $f$ be a flow of rate $r$ and $i\in S$. No path of fewer than five edges joins $\src i$ and
$\snk i$, since with $i$ it would close a cycle of $\aug{\Nstar}$ of length below six. On the component
of $\snk i$ in $\ug{\Nstar}$ put $\pi(v)=\min\{5,\dist(v,\snk i)\}$, and $\pi=5$ on the other
components; then $\pi(\src i)-\pi(\snk i)=5$ and $\abs{\pi(e_1)-\pi(e_2)}\le1$ for every $e\in E$.
Pairing $\pi$ with the conservation law of $f_i$ gives
$5r\le\sum_e\bigl(f_i(e,\mathrm{true})+f_i(e,\mathrm{false})\bigr)$, and summing over $S$ gives
$830r\le744$. The ten incidences at the vertex $54$ are $540,\dots,549$, of which $540,\dots,544$ are
edges and $545,\dots,549$ sessions, so at $A=\{54\}$ five edges cross and five sessions are separated;
\cref{lem:cut-bound} gives $k\le n$, and \cref{thm:incidence} gives equality over $\GF(3^2)$.

(b) Let $b_0,b_1$ be a basis of $\GF(3^2)$ over $\GF(3)$; expanding every slot and message
coordinate in it turns the checks of \cref{thm:incidence} into a certificate for $(\GF(3),2,2)$. For
$K$ of characteristic three take the $K$-spans of the images of these checks under $\GF(3)\to K$:
images of completions give completeness, and as by soundness over $\GF(3)$ each form $c_j-a_j$ is a
combination of forms that read a view and vanish on its check, the images of these combinations give
soundness over $K$. Thus $\certrate K{\Nstar}\ge1$, and (a) gives equality.
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:distortion}] \path{Statements.DistortionLowerBound}, \path{IsCATZero}, \path{IsFiniteUnionOfPlanarConvexSets}, \path{strassenMetricCone}, \path{R0186}, \path{distortion_lower_bound}, \path{thm_distortion}, in \path{B0082/Statements/Main.lean}, \path{B0082/Verify.lean}, \path{B0082/Main/Distortion.lean}, \path{P0036/Theorems.lean}
\item[\cref{thm:separation}] \path{Statements.LogarithmicCertificateSeparation}, \path{R0185}, \path{logarithmic_certificate_separation}, \path{thm_separation}, in \path{B0082/Statements/Main.lean}, \path{B0082/Verify.lean}, \path{B0082/Main/Separation.lean}, \path{P0036/Theorems.lean}
\item[\cref{thm:cayley}] \path{Statements.CayleyTranslationLogarithmicGap}, \path{cayleyNetwork}, \path{translationNetwork}, \path{certificateFieldSize}, \path{cayleyRank}, \path{R0310}, \path{cayley_translation_certificate_gap}, \path{thm_cayley}, in \path{B0128/Statements/Main.lean}, \path{B0128/Verify.lean}, \path{B0128/Cayley/Main.lean}, \path{P0036Cayley/Theorems.lean}
\item[\cref{thm:comparison}] \path{Statements.CertificateRateLogarithmicBounds}, \path{Network.terminals}, \path{certificateFieldSize}, \path{R0309}, \path{certificate_rate_logarithmic_bounds}, \path{thm_comparison}, in \path{B0128/Statements/Main.lean}, \path{B0128/Verify.lean}, \path{B0128/Main/Optimal.lean}, \path{P0036Cayley/Theorems.lean}
\item[\cref{def:network}] \path{IsCycle}, \path{Network}, \path{Network.augmentedEnds}, \path{Network.underlyingGraph}, \path{Network.IsLeaf}, \path{Network.IsSimple}, \path{Network.HasLeafTerminals}, \path{Network.degree}, \path{Network.terminals}, \path{Network.cutCapacity}, \path{Network.separatedSessions}, in \path{B0073/Statements/Main.lean}, \path{B0082/Statements/Main.lean}, \path{B0128/Statements/Main.lean}
\item[\cref{def:certificate}] \path{Network.netOutflow}, \path{Network.IsMulticommodityFlow}, \path{Network.fractionalFlowRate}, \path{Network.Transmission}, \path{Network.sender}, \path{Network.receiver}, \path{Network.knowledge}, \path{Network.IsLinearCode}, \path{Network.load}, \path{Network.AchievesRate}, \path{Network.linearCodingCapacity}, \path{Network.Slot}, \path{Network.View}, \path{Network.view}, \path{Network.LinearCertificate}, \path{Network.CertifiesRate}, \path{Network.linearCertificateRate}, in \path{B0073/Statements/Main.lean}, \path{B0082/Statements/Main.lean}
\item[\cref{prop:causal}] \path{cor_certifiesRate_of_achievesRate}, \path{cor_capacity_le_certificateRate}, in \path{P0036/Causal.lean}
\item[\cref{prop:relabelling}] \path{Network.certifiesRate_of_relabel}, \path{Network.RelabelCoordinate}, \path{Network.slotEmb}, \path{Network.slotEmb_injective}, \path{Network.exists_slotEmb_eq}, \path{Network.relabelIndex}, \path{Network.relabelIndex'}, in \path{B0128/Certificate/Relabel.lean}
\item[\cref{def:tensor}] \path{Tensor}, \path{Tensor.IsRestriction}, \path{Tensor.directSum}, \path{Tensor.tensorProduct}, \path{Tensor.unit}, \path{Tensor.pairUnit}, \path{Tensor.familyProduct}, in \path{B0082/Statements/Main.lean}, \path{B0082/Tensor/Product.lean}
\item[\cref{def:strassen}] \path{IsSpectralPoint}, \path{strassenDist}, \path{IsStrassenMetric}, \path{strassenMetricCone}, in \path{B0082/Statements/Main.lean}
\item[\cref{lem:unique-completion}] \path{Network.LinearCertificate.exists_unique_certificate}, \path{Network.LinearCertificate.exists_coordinates}, \path{Network.LinearCertificate.RestrictionSurjective}, \path{Network.LinearCertificate.zeroSubmodule}, \path{Network.LinearCertificate.Accepts}, \path{Network.view_add}, \path{Network.view_sub}, \path{Network.view_smul}, \path{Network.view_zero}, \path{Network.LinearCertificate.accepts_zero}, \path{Network.LinearCertificate.Accepts.add}, \path{Network.LinearCertificate.Accepts.sub}, \path{Network.LinearCertificate.Accepts.smul}, in \path{B0082/Certificate/Unique.lean}
\item[\cref{prop:restriction}] \path{Network.sessionTensor}, \path{Network.slotTensor}, \path{Network.sessionTensor_isRestriction_slotTensor}, \path{Tensor.isRestriction_of_relation}, \path{Tensor.val_eq_zero_of_not}, \path{Tensor.val_lt_of}, \path{Tensor.familyProduct_entry_eq_one}, \path{Tensor.familyProduct_entry_eq_zero}, in \path{B0082/Tensor/Certificate.lean}, \path{B0082/Tensor/Relation.lean}, \path{B0082/Tensor/PairUnit.lean}, \path{B0082/Tensor/Product.lean}
\item[\cref{thm:cone-inequality}] \path{cor_alphabet}, \path{cor_alphabet_metric}, \path{cor_block}, \path{blowup}, \path{blowupIndex}, \path{certifiesRate_blowup}, \path{Network.sum_le_sum_of_mem_strassenMetricCone_of_finite}, \path{Network.sum_strassenDist_le_of_finite}, \path{Network.sum_logb_pairUnit_le}, \path{Network.LinearCertificate.exists_unique_certificate}, in \path{P0036Cayley/Tensor.lean}, \path{B0128/Distortion/FiniteFieldCertificate.lean}, \path{B0082/Distortion/Inequality.lean}, \path{B0082/Certificate/Unique.lean}
\item[\cref{cor:cone-metric}] \path{cor_strassen_metric}, \path{strassenMetricCone_triangle}, \path{strassenMetricCone_nonneg}, \path{strassenMetricCone_self}, \path{pathNetwork}, \path{pathNetwork_two_certifiesRate}, \path{pathNetwork_loop}, \path{not_isSpectralPoint_of_subsingleton}, \path{strassenMetricCone_eq_zero_of_card_le_one}, \path{cor_weak_block}, \path{weak_sum_le_sum_of_mem_cone}, in \path{P0036Cayley/Corollaries.lean}, \path{P0036Cayley/Weak.lean}
\item[\cref{prop:cone-ball}] \path{exists_cone_points_ball}, \path{euclidean_cone_cat_zero}, \path{isCATZero_euclideanConeDist}, \path{metricGraphDist_self}, \path{metricGraphDist_comm}, \path{metricGraphDist_triangle}, \path{le_metricGraphDist_of_constraints}, \path{metricGraphDist_vertex}, \path{exists_intermediate}, \path{exists_le_of_eq_dart}, \path{exists_le_of_routeLength}, \path{tripod_of_vertices}, \path{dartWalkLength_eq_sum_edges}, \path{embedPoint_isometry}, \path{embedPoint_inserted}, \path{embedPoint_vertex}, \path{projectPoint_embedPoint}, \path{edgeSubdivision_cycle_length}, \path{edgeSubdivision}, \path{edgeSubdivisionWeight}, \path{edgeSubdivision_weight_pos}, \path{edgeSubdivision_connected}, \path{embedPoint}, \path{projectPoint}, \path{projectPoint_lipschitz}, \path{exists_subdivision_vertex}, \path{exists_subdivision_vertices}, \path{tripod_of_points}, \path{radius_le_one_of_geodesic}, \path{isCATZero_coneUnitBall}, \path{isCATZero_separationQuotient}, \path{circularSector}, \path{metricGraphDist_same_dart}, \path{sectorPoint}, \path{sectorPoint_dist}, \path{coneDist_le_same_dart}, \path{dartChart}, \path{compactSpace_coneUnitBall}, \path{isCompact_circularSector}, \path{convex_circularSector}, \path{exists_open_subset_circularSector}, \path{planar_pieces}, in \path{B0128/Distortion/Explicit.lean}, \path{B0082/Cone/MetricGraph.lean}, \path{B0082/Cone/CATZero.lean}, \path{B0082/Graph/MetricGraph.lean}, \path{B0082/Graph/Maximal.lean}, \path{B0082/Graph/Intermediate.lean}, \path{B0082/Graph/Tree.lean}, \path{B0082/Graph/Subdivision.lean}, \path{B0082/Graph/SubdivisionCycle.lean}, \path{B0082/Graph/SubdivisionGraph.lean}, \path{B0082/Graph/SubdivisionIsometry.lean}, \path{B0082/Graph/TreePoints.lean}, \path{B0082/Distortion/Ball.lean}, \path{B0082/Distortion/Sector.lean}, \path{B0082/Distortion/Space.lean}, \path{B0082/Distortion/Pieces.lean}
\item[\cref{lem:network-distortion}] \path{distortion_of_network_ball}, \path{exists_cone_points_ball}, \path{dartWalkLength_const}, \path{mul_le_weightedDist_const}, \path{le_weightedDist_const}, in \path{B0128/Distortion/Explicit.lean}, \path{B0082/Distortion/Network.lean}
\item[\cref{cor:network-chord}] \path{distortion_of_network_ball_chord}, \path{distortion_of_network_ball_chord_level}, \path{cor_network_distortion_ratio}, in \path{P0036Cayley/Chord.lean}, \path{P0036Cayley/Corollaries.lean}
\item[\cref{prop:tanner-counting}] \path{card_le_of_incident_row}, \path{card_le_of_incident_column}, \path{tannerNetwork_degree_le}, \path{tannerNetwork_exists_incident}, \path{card_congruenceElement_le}, \path{card_tannerEdge_le}, \path{card_truncated_le}, \path{card_tannerVertex_le}, \path{RowVertex}, \path{ColumnVertex}, \path{KernelElement}, \path{OffKernelElement}, \path{TannerVertex}, \path{TannerEdge}, \path{rowOf}, \path{columnOf}, \path{sourceOf}, \path{sinkOf}, \path{tannerEnds}, \path{edgeElement}, \path{tannerNetwork}, \path{incident_row}, \path{incident_column}, \path{incident_source}, \path{incident_sink}, \path{edgeElement_injective_row}, \path{edgeElement_injective_column}, \path{tannerNetwork_isSimple}, \path{tannerNetwork_isLeaf_source}, \path{tannerNetwork_isLeaf_sink}, \path{tannerNetwork_hasLeafTerminals}, \path{rowEdge}, \path{columnEdge}, \path{edgeElement_rowEdge}, \path{tannerEnds_rowEdge}, \path{tannerEnds_columnEdge}, \path{mk_out_mul_row}, \path{mk_out_mul_column}, \path{exists_out_mul_row}, \path{exists_out_mul_column}, in \path{B0082/Network/Counting.lean}, \path{B0082/Network/Construction.lean}, \path{B0082/Certificate/Tanner.lean}
\item[\cref{prop:tanner-girth}] \path{tannerAugmentedEnds}, \path{tannerNetwork_augmentedEnds}, \path{augmentedElement}, \path{IsLeafVertex}, \path{Incident}, \path{augmentedEnds_ne}, \path{incident_row_vertex}, \path{incident_column_vertex}, \path{incident_source_vertex}, \path{incident_sink_vertex}, \path{augmentedElement_injective_row}, \path{augmentedElement_injective_column}, \path{leaf_ends}, \path{session_eq_of_incident}, \path{step_forward}, \path{exists_step}, \path{fin_ne_add_one}, \path{cycle_length_ge}, \path{IsCycle}, \path{factorRow}, \path{factorCol}, \path{factorRow_eq_factorCol}, \path{factor}, \path{partialProduct}, \path{nonzeroCount}, \path{nonzeroCount_succ}, \path{coeff_mul_factor}, \path{factor_zero}, \path{coeff_one_matrix}, \path{partialProduct_coeff}, \path{le_nonzeroCount}, \path{upperAt_eq_map}, \path{lowerAt_eq_map}, in \path{B0082/Network/Girth.lean}, \path{B0073/Statements/Main.lean}, \path{B0082/Group/Transvection.lean}, \path{B0082/Group/Congruence.lean}
\item[\cref{thm:interpolation}] \path{cor_interpolation}, \path{exists_interpolant_of_values}, \path{IsFrobeniusInvolution}, \path{coordinates}, \path{indicatorProduct}, \path{liftMatrix}, \path{interpolant}, \path{eval_indicatorProduct}, \path{indicatorProduct_sub_mem}, \path{shift_indicatorProduct}, \path{coordinates_injective}, \path{coordinates_sub_mem}, \path{map_shift_liftMatrix}, \path{map_eval_liftMatrix}, \path{interpolant_of_levelOneMap_eq_zero}, \path{isBoundedMatrix_productRow}, \path{isBoundedMatrix_productColumn}, \path{isBounded_indicatorProduct}, \path{interpolant_row_mem}, \path{interpolant_column_mem}, \path{liftMatrix_mul}, \path{liftMatrix_unipotentRow}, \path{liftMatrix_unipotentColumn}, \path{coordinates_map}, \path{evalPoint_swap}, \path{exists_interpolant}, \path{telescopeFactor}, \path{factorRowConj}, \path{factorColumnConj}, \path{glMap}, \path{glMap_upperAt}, \path{glMap_lowerAt}, \path{upperAt_neg_mul}, \path{upperAt_mul_neg}, \path{isBoundedMatrix_upperAt}, \path{isBoundedMatrix_lowerAt}, \path{isBounded_sub_X_pow}, \path{glMap_shift_productRow}, \path{glMap_shift_productColumn}, \path{telescopeProduct}, \path{productRow}, \path{productColumn}, \path{telescopeProduct_eq_row}, \path{telescopeProduct_eq_column}, \path{isBoundedMatrix_factorRowConj}, \path{isBoundedMatrix_factorColumnConj}, \path{glMap_shift_rowInterpolant}, \path{glMap_shift_columnInterpolant}, \path{glMap_eval_telescopeProduct}, \path{rowInterpolant_sub_telescopeProduct}, \path{columnInterpolant_sub_telescopeProduct}, \path{evalPoint}, \path{truncation}, \path{shift}, \path{truncation_eq_of_sub_mem}, \path{eval_truncation_shift_monomial}, \path{truncation_shift_mem_reedSolomonCode}, \path{IsBounded}, \path{IsBounded.prod}, \path{IsBounded.pow}, \path{IsBounded.X_pow_mul_X_pow}, \path{IsBoundedTruncated}, \path{IsBoundedMatrix}, \path{upperAt_map}, \path{lowerAt_map}, in \path{P0036/Corollaries.lean}, \path{B0082/Certificate/Tanner.lean}, \path{B0082/Interpolation/Extension.lean}, \path{B0082/Interpolation/Products.lean}, \path{B0082/Interpolation/Truncation.lean}, \path{B0082/Interpolation/Bounded.lean}, \path{B0082/Group/Congruence.lean}
\item[\cref{prop:tanner-certificate}] \path{tannerNetwork_certifiesRate}, \path{tannerCheck}, \path{rowEdge}, \path{columnEdge}, \path{exists_interpolant_of_values}, \path{exists_out_mul_row}, \path{exists_out_mul_column}, \path{rowEdge_of_ne}, \path{columnEdge_of_ne}, \path{sum_mul_eq_zero_of_cosets}, in \path{B0082/Certificate/Tanner.lean}, \path{B0082/Code/ReedSolomon.lean}
\item[\cref{def:circulation}] \path{divergence}, \path{IsCirculation}, \path{Network.orientationSign}, \path{Network.flowFamily}, in \path{B0073/Graph/Basic.lean}, \path{B0073/Code/Duality.lean}
\item[\cref{prop:matrix-characterization}] \path{cor_certifiesRate_iff_circulation}, \path{exists_eq_mul_of_rank_le}, \path{incidenceSign}, \path{sum_incidenceSign}, \path{circulationCheck}, \path{circulationCheck_apply}, \path{rank_flowFamily_le}, \path{sound_circulationCheck}, \path{complete_circulationCheck}, \path{local_circulationCheck}, \path{certifiesRate_of_local}, \path{slot_visible}, \path{input_visible}, \path{claim_visible}, \path{Network.slot}, \path{Network.LinearCertificate.exists_circulation}, \path{Network.Coordinate}, \path{Network.viewIndex}, \path{Network.view_eq}, \path{Network.LinearCertificate.localSpace}, \path{Network.LinearCertificate.single_mem_localSpace}, \path{Network.LinearCertificate.exists_decomposition}, \path{exists_sum_of_mem_iSup}, \path{Network.LinearCertificate.slot_coefficient}, \path{Network.LinearCertificate.apply_source}, \path{Network.LinearCertificate.apply_sink}, \path{divergence_apply}, \path{Network.divergence_augmented}, \path{Network.flowFamily_inl_apply}, \path{Network.flowFamily_inr_apply}, \path{sum_mul_neg_sum_ite}, \path{Network.sum_session}, \path{dual_apply_eq_sum}, \path{sum_single_mul}, in \path{P0036/Matrix.lean}, \path{P0036/Local.lean}, \path{B0082/Certificate/Circulation.lean}
\item[\cref{lem:matrix-facts}] \path{card_le_sum_rank}, \path{Network.exists_complex_circulation}, \path{Network.rank_flowFamily_inl}, \path{Network.rank_flowFamily_inr}, \path{Network.card_slot_edge}, \path{Network.card_filter_fst}, in \path{B0073/Matrix/Normalization.lean}, \path{B0073/Field/Embedding.lean}, \path{B0073/GirthBound.lean}, \path{B0082/Certificate/Circulation.lean}
\item[\cref{thm:weighted-girth}] \path{Statements.CertificateWeightedGirthBound}, \path{R0184}, \path{certificate_weighted_girth_bound}, \path{thm_weighted_girth}, in \path{B0082/Statements/Main.lean}, \path{B0082/Verify.lean}, \path{B0082/Certificate/GirthBound.lean}, \path{P0036/Theorems.lean}
\item[\cref{cor:girth}] \path{certificate_girth_bound}, in \path{B0082/Certificate/GirthBound.lean}
\item[\cref{lem:cut-bound}] \path{Network.certificate_cut_bound}, \path{Network.LinearCertificate.cut_bound}, \path{Network.card_separated_mul}, \path{Network.card_cutSlots}, in \path{B0128/Cut/Bound.lean}
\item[\cref{prop:flow-cut-gap}] \path{Network.exists_cut_of_not_flow}, \path{Network.flow_cut_gap}, \path{subsetMean_sub_mul}, \path{subsetMean_sum}, \path{subsetMean_le_const}, \path{Network.exists_potentials_of_not_flow}, \path{Network.exists_pseudometric_of_not_flow}, \path{exists_dual_of_notMem_conicCombinations}, \path{isClosed_conicCombinations}, \path{abs_setDist_sub_le}, \path{sum_subsetWeight_event}, \path{one_sub_pow_mul_le}, \path{event_mass_ge}, \path{le_card_ball_radius}, \path{card_open_ball_radius_lt}, \path{radius_zero_le}, \path{radius_eq_of_card_lt}, \path{event_bound}, \path{sum_subsetMean_ge}, \path{Network.exists_cut_of_lt}, \path{Network.sum_le_of_forall_cut}, \path{abs_sub_eq_abs_min_sub_add}, in \path{B0128/Cut/Gap.lean}, \path{B0128/Flow/Duality.lean}, \path{B0128/Convex/FiniteCone.lean}, \path{B0128/Metric/Bourgain.lean}, \path{B0128/Cut/Threshold.lean}
\item[\cref{prop:girth-rates}] \path{Network.exists_edge_of_adj}, \path{Network.adj_of_ends}, \path{Network.girth_le_length_of_closing}, \path{Network.girth_le_length_add_one}, \path{Network.girth_le_dist_add_one}, \path{Network.girth_le_card}, \path{Network.girth_le_length_of_isCycle}, \path{Network.girth_le_walk_length_add_one}, \path{rate_le_girth_capacity}, \path{cor_girth_capacity}, \path{cor_session_reachable}, \path{natCast_div_eq_ofReal}, in \path{B0082/Network/Distance.lean}, \path{B0082/Network/Cycle.lean}, \path{P0036Cayley/Girth.lean}, \path{P0036Cayley/Rates.lean}
\item[\cref{prop:family}] \path{exists_component_family}, \path{Network.component_closed}, \path{Network.restrict_connected}, \path{Network.exists_component_card_le}, in \path{B0082/Main/Family.lean}, \path{B0082/Network/Component.lean}
\item[\cref{prop:separation-explicit}] \path{Statements.LogarithmicCertificateSeparationExplicit}, \path{certificateFieldSize}, \path{R0311}, \path{logarithmic_certificate_gap_explicit}, \path{thm_separation}, in \path{B0128/Statements/Main.lean}, \path{B0128/Verify.lean}, \path{B0128/Main/Explicit.lean}, \path{P0036Cayley/Theorems.lean}
\item[\cref{cor:terminal-budgets}] \path{budgetSupremum}, \path{transferSubmodule}, \path{certifiesRate_of_ringEquiv}, \path{rate_le_comparison}, \path{cor_terminal_budget}, \path{padNetwork}, \path{certifiesRate_pad}, \path{certifiesRate_of_pad}, \path{rate_pad}, \path{terminals_pad}, \path{budgetSupremumExact}, \path{cor_terminal_budget_exact}, \path{leafPad}, \path{certifiesRate_leafPad}, \path{certifiesRate_of_leafPad}, \path{rate_leafPad_le}, \path{leafPad_hasLeafTerminals}, \path{terminals_card_of_leaf}, \path{terminals_leafPad}, \path{budgetSupremumLeaf}, \path{cor_terminal_budget_leaf}, \path{one_le_rate_of_certifies}, in \path{P0036Cayley/Budget.lean}, \path{P0036Cayley/Padding.lean}, \path{P0036Cayley/Leaf.lean}, \path{P0036Cayley/Rates.lean}
\item[\cref{cor:alphabet-distance}] \path{cor_graph_distance}, \path{Network.girth_le_dist_add_one}, \path{Network.adj_of_ends}, \path{Network.girth_le_card}, \path{log_estimate}, in \path{P0036Cayley/Family.lean}, \path{B0082/Network/Distance.lean}, \path{B0082/Main/Separation.lean}
\item[\cref{prop:distortion-explicit}] \path{Statements.DistortionLowerBoundExplicit}, \path{IsUnitConeBall}, \path{certificateFieldSize}, \path{R0312}, \path{distortion_lower_bound_explicit}, \path{thm_distortion}, \path{IsCATZero}, \path{IsFiniteUnionOfPlanarConvexSets}, \path{strassenMetricCone}, in \path{B0128/Statements/Main.lean}, \path{B0128/Verify.lean}, \path{B0128/Main/Explicit.lean}, \path{P0036Cayley/Theorems.lean}, \path{B0082/Statements/Main.lean}
\item[\cref{cor:family-level}] \path{cor_family_level}, \path{distortion_of_network_ball_chord_level}, \path{rate_le_one}, \path{rate_le_girth_capacity}, \path{one_le_of_two_sided}, \path{exists_component_family}, in \path{P0036Cayley/Chord.lean}, \path{P0036Cayley/Rates.lean}, \path{P0036Cayley/Girth.lean}, \path{P0036Cayley/Explicit.lean}, \path{B0082/Main/Family.lean}
\item[\cref{cor:coefficients}] \path{cor_separation_coefficient}, \path{cor_comparison_coefficient}, \path{cor_distortion_coefficient}, \path{cor_distortion_coefficient_chord}, \path{chord_factor_le}, \path{chord_core}, \path{log_certificateFieldSize_ge}, \path{level_facts}, \path{log_le_level}, \path{cor_comparison_every}, \path{log_le_comparison_bound}, \path{pathNetwork_one_certifiesRate}, in \path{P0036Cayley/Coefficients.lean}, \path{P0036Cayley/Corollaries.lean}
\item[\cref{def:translation-network}] \path{cayleyNetwork}, \path{translationNetwork}, in \path{B0128/Statements/Main.lean}
\item[\cref{prop:level-homomorphism}] \path{levelHom_eq_one_iff}, \path{le_of_levelHom_eq_one}, \path{commutatorElement}, \path{pairHom}, \path{levelHom}, \path{elementMatrix_mul}, \path{elementMatrix_one}, \path{elementMatrix_injective}, \path{elementMatrix_unipotentRow}, \path{elementMatrix_unipotentColumn}, \path{commutatorElement_inv}, \path{elementMatrix_commutatorElement}, \path{elementMatrix_commutatorElement_inv}, \path{elementMatrix_pairHom_mk}, \path{unitPair}, \path{pairEquiv}, \path{pairEquiv_zero}, \path{pairEquiv_ne}, \path{wordHom}, \path{wordHomInv}, \path{wordHomInv_comp_wordHom}, \path{wordHom_injective}, \path{norm_wordHom_of}, \path{norm_wordHom_mk_le}, \path{NonzeroPair}, \path{headLetters}, \path{tailLetters}, \path{letters}, \path{junctionLetters}, \path{mergedFrom}, \path{mergedLetters}, \path{factorRow_ne_factorCol}, \path{factor_mul_factor}, \path{letterProduct_junction}, \path{letterProduct_mergedFrom}, \path{letterProduct_mergedLetters}, \path{letterTypes_headLetters}, \path{letterTypes_tailLetters}, \path{letterTypes_junction}, \path{letterTypes_mergedFrom}, \path{letterTypes_mergedLetters}, \path{length_mergedFrom}, \path{length_letterTypes_mergedLetters_le}, \path{letterProduct}, \path{letterTypes}, \path{letterProduct_append}, \path{letterProduct_nil}, \path{letterTypes_append}, \path{letterTypes_singleton_zero}, \path{letterTypes_singleton_ne}, \path{letterProduct_coeff}, \path{le_length_letterTypes}, in \path{B0128/Cayley/Level.lean}, \path{B0128/Cayley/Words.lean}, \path{B0128/Group/AlternatingList.lean}
\item[\cref{cor:single-orbit}] \path{cor_one_orbit_action}, \path{leftHom}, \path{leftHom_injective}, \path{mapDart_leftHom_eq_iff}, \path{mapDart_leftHom_eq_symm_iff}, \path{metricGraphDist_leftHom}, \path{weightedDist_translation_mul}, \path{weightedDist_translation_mul_le}, \path{exists_cone_points_ball}, \path{Network.sum_le_sum_of_mem_strassenMetricCone_of_finite}, \path{cayleyNetwork_adj_mul}, \path{Network.girth_le_length_of_isCycle}, \path{Network.girth_le_walk_length_add_one}, \path{dartWalkLength_const}, \path{mul_le_weightedDist_const}, \path{le_weightedDist_const}, in \path{P0036Cayley/Action.lean}, \path{P0036Cayley/Orbit.lean}, \path{B0128/Distortion/Explicit.lean}, \path{B0128/Distortion/FiniteFieldCertificate.lean}, \path{B0128/Cayley/Network.lean}, \path{B0082/Network/Cycle.lean}, \path{B0082/Distortion/Network.lean}
\item[\cref{def:incidence-network}] \path{BravermanHe.mul9}, \path{BravermanHe.add9}, \path{BravermanHe.dot9}, \path{BravermanHe.points}, \path{BravermanHe.incidences}, \path{BravermanHe.vertex}, \path{BravermanHe.sessionIncidences}, \path{BravermanHe.certificateEnds}, \path{BravermanHe.certificateNetwork}, \path{quarticSystem}, \path{quarticEntry}, \path{pencilCoord}, \path{neighborTriple}, \path{lin9}, \path{edgeAt}, \path{BravermanHe.localEdge}, \path{BravermanHe.localEdgeTable}, \path{BravermanHe.localEdgeCheck_range}, \path{BravermanHe.incidences_eq}, \path{pencil_fact}, \path{quarticSystem_eq}, \path{mem_sessionIncidences_iff}, \path{cor_free_columns}, in \path{B0073/Statements/Main.lean}, \path{B0143/Statements/Main.lean}, \path{P0036Incidence/PivotCheck.lean}, \path{B0143/BravermanHe/Check.lean}, \path{B0143/BravermanHe/Table.lean}, \path{B0143/BravermanHe/Facts.lean}, \path{B0073/BravermanHe/Facts.lean}, \path{P0036Incidence/Pivot.lean}
\item[\cref{lem:self-orthogonal}] \path{Network.IsIncident}, \path{Network.localRead}, \path{Network.localRead_view_complete}, \path{Network.certifiesRate_of_selfOrthogonal}, in \path{B0143/Certificate/SelfOrthogonal.lean}
\item[\cref{thm:incidence}] \path{Statements.BravermanHeCertificateRate}, \path{R0351}, \path{BravermanHe.braverman_he_certificate_rate}, \path{BravermanHe.certificateRate_le}, \path{BravermanHe.relationCheck_all}, \path{BravermanHe.unitCheck_range}, \path{BravermanHe.localEdgeCheck_range}, \path{BravermanHe.incidenceCheck_range}, \path{BravermanHe.certificateArc_injective}, \path{BravermanHe.certificateEnds_val}, \path{BravermanHe.certificateIncidence_injective}, \path{BravermanHe.adjacent_of_joins_certificate}, \path{BravermanHe.certificate_cycle_length_ge_six}, \path{BravermanHe.galoisElement_sum9_five}, \path{BravermanHe.relation}, \path{BravermanHe.isIncident_iff}, \path{BravermanHe.sum_incident}, \path{BravermanHe.sum_add_sum_mul_eq_zero}, \path{BravermanHe.localCode}, \path{BravermanHe.localCode_orthogonal}, \path{BravermanHe.sessionIndex_lt}, \path{BravermanHe.witnessVector}, \path{BravermanHe.witnessVector_session}, \path{BravermanHe.witnessVector_mem}, \path{BravermanHe.certificate_side}, \path{BravermanHe.certificate_certifiesRate}, \path{BravermanHe.galoisElement_add9}, \path{BravermanHe.galoisElement_mul9}, \path{BravermanHe.galoisElement_zero}, \path{BravermanHe.galoisElement_one}, \path{BravermanHe.incidences_eq}, \path{BravermanHe.mem_incidences}, \path{BravermanHe.length_incidences}, \path{BravermanHe.nodup_incidences}, \path{BravermanHe.no_four_cycle}, \path{BravermanHe.even_of_alternating}, \path{certificate_girth_bound}, \path{thm_incidence}, \path{thm_incidence_scalar}, \path{thm_incidence_char_zero}, in \path{B0143/Statements/Main.lean}, \path{B0143/Verify.lean}, \path{B0143/BravermanHe/Main.lean}, \path{B0143/BravermanHe/Facts.lean}, \path{B0143/BravermanHe/Girth.lean}, \path{B0143/BravermanHe/Certificate.lean}, \path{B0073/BravermanHe/Field.lean}, \path{B0073/BravermanHe/Facts.lean}, \path{B0073/BravermanHe/Girth.lean}, \path{B0082/Certificate/GirthBound.lean}, \path{P0036Incidence/Theorems.lean}
\item[\cref{cor:incidence-rates}] \path{cor_example}, \path{flowRate_le}, \path{sum_cap_certificate}, \path{card_separated_side}, \path{card_crossing_side}, \path{certificate_cut}, \path{one_le_linearCertificateRate}, \path{certificateRate_le_one}, \path{cor_char_three}, \path{certifiesRate_zmod_three}, \path{cut_bound}, \path{session_flow_le}, \path{flow_mul_card_le}, \path{certifiesRate_restrict}, \path{mem_of_forall_dot}, \path{extend_complete}, \path{extend_sound}, \path{certifiesRate_extend}, \path{exists_potential}, in \path{P0036Incidence/Example.lean}, \path{P0036Incidence/Cut.lean}, \path{P0036Incidence/Flow.lean}, \path{P0036Incidence/Restrict.lean}, \path{P0036Incidence/Extend.lean}, \path{B0073/Graph/Potential.lean}
\end{itemize}
\end{small}